\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage{enumitem,booktabs,tikz}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Hilbert embeddings of finite orthomodular lattices and posets},
            pdfauthor={Zhenyu Sun}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{defn}[thm]{Definition}
\newtheorem{example}[thm]{Example}
\newcommand{\HH}{\mathcal H}
\newcommand{\CL}{\mathcal C}
\newcommand{\CC}{\mathbb C}
\newcommand{\NN}{\mathbb N}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\clsp}{\overline{\operatorname{span}}}
\newcommand{\Faces}{\mathcal F}
\newcommand{\Edges}{\mathcal E}
\newcommand{\Atoms}{\mathcal A}
\newcommand{\Span}{\mathcal M}
\newcommand{\pol}{^{\#}}
\newcommand{\dbl}{^{\#\#}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\coRE}{\Pi^0_1}
\newcommand{\RE}{\Sigma^0_1}
\newcommand{\wmod}{\mathsf{Mod}}
\newcommand{\wemb}{\mathsf{Weak}}
\newcommand{\semb}{\mathsf{Strong}}
\newcommand{\phead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\title{Hilbert embeddings of finite\\orthomodular lattices and posets}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\begin{abstract}
It is undecidable whether a finite orthomodular lattice embeds as a
bounded ortholattice into the lattice of closed subspaces of a
Hilbert space. Three is the least height at which this occurs. The problem is
\mbox{$\Pi^0_1$-complete} on a decidable class of simple lattices of
this height. Every member admits an order embedding preserving
orthocomplements and all binary joins and meets except possibly
one specified join and its dual meet.

To preserve the last join, the two atomic subspaces must have dense
proper sum. Nine pentagons at each site turn almost coincident
vectors in the two subspaces into a joint approximate kernel for
a system of projections. Conversely, a Gram matrix estimate lets
us prescribe the direction of the difference of the vectors.

For orthomodular posets, injective preservation of orthocomplements
and orthogonal sums is also undecidable at height three. Existence
of such an embedding in some finite dimension is $\Sigma^0_1$-complete.
A finite orthomodular lattice embeds as a bounded ortholattice in
finite dimension if and only if it is modular.

On a class of height-four lattices the existence of a projection
model implies strong embeddability. Given a total computable
function $f$ and $0<\alpha<3/230$, we construct arbitrarily large
$n$-element lattices of height four that have no model yet admit rational tracial
moments truncated at order $\max\{2,f(n)\}$. On every subset of size at most
$\alpha n$ these moments agree through degree three with a Boolean
representation.
\end{abstract}

\begingroup
\linespread{.95}\footnotesize
\let\tocspace\addvspace
\renewcommand{\addvspace}[1]{\tocspace{.54em}}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

Put a coordinate axis at each square of a three-by-three array. The
three rows give an orthogonal decomposition of $\CC^9$, and so do the
three columns. Consider the finite lattice obtained from two Boolean
algebras on three atoms by identifying their zeros and their units,
leaving all other elements of the two blocks incomparable. Assign the
rows to the atoms of one block and the columns to those of the other.
This represents the order faithfully and preserves orthogonal sums.

An atom $p$ of the first block and an atom $q$ of the second satisfy
\[
                   p\wedge q=0,\qquad p\vee q=1 .
\]
The row and the column meet in one axis and span only five dimensions.
One can correct all the intersections of such pairs at once by using
the coordinate and Fourier bases of $\CC^3$. Now each pair spans only
a plane. Can one change the space and the two decompositions so that
every required join holds as well?

Write $\CL(H)$ for the lattice of closed subspaces of a nonzero complex
Hilbert space $H$. The second equality asks that the algebraic sum of
the two subspaces be dense in $H$. A finite table can even force this
sum to be proper in every embedding preserving all lattice operations. We will
use this failure of
closedness to recover a system of operator equations from the table.

Harding and Wang ask which orthomodular lattices and posets embed in
$\CL(H)$ \cite[\S5, Problems~7 and~8]{HW}. They raise decidability for
finite lattices just after their Definition~5.1. For countable input tables the
representation problem is complete analytic even on modular lattices
of height three \cite{Sun}. The reduction there encodes a tree on the
natural numbers. Here the input is the entire table of a finite structure. For a list of
partitions of unity, existence of a projection model is undecidable by
Fritz \cite[Corollary~11 and Theorem~14]{Fritz}, using Slofstra's
embedding theorem \cite{SloEmb}. Such a list need not be the block
structure of a finite orthomodular poset. Even when it is, a model may
identify elements \cite[Remark~5.11]{HW}. The array shows what remains
to be done even after all elements have been distinguished.

\subsection{The two embedding problems}
An orthomodular poset (OMP) is a bounded poset with an order-reversing
involution $a\mapsto a^\perp$ such that $a\vee a^\perp=1$, orthogonal pairs have
joins, and the orthomodular law holds. We write $a\perp b$ for $a\le b^\perp$
and $a\oplus b$ for the join of such a pair. In this notation the law reads
\[
 a\le b\quad\Longrightarrow\quad b=a\oplus (a\vee b^\perp)^\perp.
\]
An orthomodular lattice (OML) is an OMP with all binary meets and joins. We
assume $0\ne1$. Height counts strict steps in a longest chain. A finite input
gives the bounds and the involution, together with the order table for a poset
or the meet and join tables for a lattice. Either format determines the other on
lattices.

\begin{defn}\label{d:model}
A \emph{model} of an OMP assigns to each element $a$ an orthogonal projection
$P_a$ on the same nonzero Hilbert space, subject to
\begin{equation}\label{eq:model}
 P_0=0,\quad P_1=I,\quad P_{a^\perp}=I-P_a,\qquad
 P_aP_b=0,\quad P_{a\oplus b}=P_a+P_b\quad(a\perp b).
\end{equation}
A \emph{weak embedding} is an injective model. A \emph{strong embedding} of a
lattice is a weak embedding for which $a\mapsto\ran P_a$ preserves all binary
meets and joins. A model is \emph{unit separated} if $\|P_a-P_b\|=1$ whenever
$a\ne b$.
\end{defn}

These are the poset and lattice embedding conventions of \cite[\S5]{HW}. Every
model preserves order by the orthomodular law. We specify order reflection
separately when it is needed. Write $\wmod$, $\wemb$ and $\semb$ for the
existence of a model, a weak embedding and a strong embedding, respectively.
Unless stated otherwise the dimension is unrestricted.

We use computable many-one reductions. The classes $\RE$ and $\coRE$ consist of
the computably enumerable sets and their complements, respectively. A
$\Sigma^0_2$ predicate has the form $\exists j\,\forall r\,R(x,j,r)$ with $R$
decidable.

Call a model on a one-dimensional space \emph{scalar}. A finite family
of scalar models represents each element by the set of indices where
it has value one. Disjoint union realizes orthogonal sums. Equivalently
one can use diagonal projections on a finite-dimensional space.

\begin{thm}[Strong embeddings at height three]\label{main}
There is a decidable isomorphism-closed class $\mathcal S_3$ of finite
simple nonmodular OMLs of height three with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The incidence graph of atoms and three-atom partitions of unity is
connected and has girth at least ten.
\item On every input one can compute a finite family of scalar models
separating all elements. In particular there is a unit-separated weak
embedding in finite dimension.
\item From the table one can compute two atoms $A,B$ with $A\vee B=1$
such that there is a weak embedding on $\ell^2(\NN)$ reflecting order
and preserving every binary join and meet except possibly
$A\vee B$ and $A^\perp\wedge B^\perp$.
\item Strong embeddability is $\coRE$-complete on $\mathcal S_3$.
In every strong embedding the ranges of these same $A,B$ have
dense proper sum.
\end{enumerate}
The same decision problem on this class results if the target is fixed
to be $\CL(\ell^2(\NN))$.
\end{thm}

Thus strong embeddability is undecidable for finite OMLs of height
three, even with a finite set representation of the orthogonal sums
supplied as part of the input. Three is the least possible height
(Corollary~\ref{minimum}). The upper bound in the theorem concerns
$\mathcal S_3$. Section~\ref{sec:scope} gives the bounds for general inputs.

The two embeddings in \textup{(ii)} and \textup{(iii)} serve different
purposes. In every scalar model the two atoms $A,B$ are disjoint,
although $A\not\le B^\perp$. Thus the finite set representation
cannot reflect order. In \textup{(iii)} even the meet $A\wedge B=0$
is preserved. On a negative instance, the sum of their ranges in
any such embedding is closed and has infinite codimension
(Corollary~\ref{c:angle}).

There is a second way to detect a positive instance. It suffices to
find \emph{some} model in which the two ranges have a common unit
vector. This can be tested by prescribing just two first moments at
each order (Corollary~\ref{c:contact}). The model witnessing this
condition necessarily fails to preserve $A\wedge B$.

\subsection{How a join can impose an approximate kernel}

We start with a finite system of equations $P_x+P_y+P_z=I$ for
projections. We use the system twice, with different purposes. In the
first construction every table will have a weak embedding. The answer
to the input problem will be recorded in a single join.

After reducing the join tests to pairs of atoms in Section~\ref{s:join},
we build a diagram with distinguished projections $s_i$. Its lattice
always embeds strongly. The question that remembers the input is
whether one can arrange, in such an embedding, that
\[
                         \inf\sigma\Big(\sum_i s_i\Big)=0 .
\]
A vector killed by all the $s_i$ allows different occurrences of the
same letter to be identified on a common reducing space. Passing to a
cyclic representation turns an approximate kernel into an actual one.
Sections~\ref{sec:columns} and~\ref{sec:unanchored} establish this
equivalence and the density of the required embeddings.

How can a table express the infimum? We introduce two atoms $A,B$ with
join $1$ and a coatom strictly above $A$ meeting $B$ in zero. In an
embedding, $A+B$ must be dense, yet it cannot contain that coatom.
Hence there are unit vectors of $A$ arbitrarily close to $B$. For each
$i$ we build nine leaves $r$ with $\sum_r r\ge I+s_i$ in projection
notation. The pentagon at a leaf implies, for $a\in A$, $b\in B$ and
$\|a\|=1$,
\[
                     \|ra\|\le \frac{1+2\|a-b\|}{3}.
\]
The number nine is decisive. Squaring and summing uses up exactly the
unit contribution on the left as $\|a-b\|\to0$. The remaining term
$\|s_i a\|^2$ must tend to zero for every $i$.

For the converse fix a vector $h$ that we want to approximate in
$A+B$. We arrange for two new directions to differ by
$\delta h+O(t)$. Division by $\delta$ requires $t=o(\delta)$.
The cost of the change in the Gram matrix is $O(\delta^2)$, while its
least eigenvalue is bounded below by a constant times $t$. Thus
$t=\delta^{3/2}$ meets both requirements. The old subspaces stay fixed.
The other pairs can be treated for every input. Their perturbations
use vectors approximating scalar assignments, one assignment at a
time. Sections~\ref{sec:attach}--\ref{sec:alljoins} prove density
for each required join in a single space of representations. Baire's
theorem then gives all the required joins at once.

\subsection{When the projection equations decide the answer}

For the second use of the same input system, we require that the table
admit a model precisely when the system has a solution. This gives a
different family at the same height.

\begin{thm}[Orthogonal sums]\label{t:three}
For finite OMPs, weak embeddability is $\coRE$-hard and belongs to $\Sigma^0_2$.
There is a decidable isomorphism-closed class $\mathcal D_3$ of height-three
OMLs on which model existence, weak embeddability and unit-separated weak
embeddability coincide and are $\coRE$-complete. On this class the incidence
graph of atoms and three-atom partitions of unity is connected and has girth at
least ten.

If the target must have some finite dimension, all three problems are
$\RE$-complete for finite OMPs, already on $\mathcal D_3$.
\end{thm}

The distinction between the two families is visible on negative
instances. On $\mathcal S_3$ even diagonal projections suffice for a
weak embedding. On $\mathcal D_3$ a negative instance has no model at
all in the specified dimension regime. A strong embedding in some
finite dimension is a different question for an OML. It is equivalent
to modularity (Proposition~\ref{p:modular}).

We can also arrange for model existence to decide the strong question.
Allowing four outcomes in a block gives control over the angles of the
subspaces as well.

\begin{thm}[Strong embeddings with prescribed norms]\label{t:main}
There is a decidable isomorphism-closed class $\mathcal D_4$ of finite simple
nonmodular OMLs of height four on which
\[
           \semb\quad\Longleftrightarrow\quad\wemb
                      \quad\Longleftrightarrow\quad\wmod .
\]
The common decision problem is $\coRE$-complete. For every positive instance
there is a strong embedding on $\ell^2(\NN)$ such that
\begin{equation}\label{eq:directed}
       \|P_a(I-P_b)\|=
          \begin{cases}0&\text{if } a\le b,\\ 1&\text{if } a\not\le b.\end{cases}
\end{equation}
Each atom is orthogonal to at most eleven other atoms. On every input in
$\mathcal D_4$ one can compute an injective rational state and a finite strongly
order-determining family of rational states.
\end{thm}

Even on the negative instances these scalar states distinguish the elements.
On a positive instance \eqref{eq:directed} gives unit separation since
$P_a(I-P_b)=(P_a-P_b)(I-P_b)$ and $-I\le P_a-P_b\le I$.

The two constructions use the same disks made of triangles
(Section~\ref{s:disk}). On each triangle three commuting symmetries have
prescribed product, leaving four possible sign patterns.
Section~\ref{sec:three} excludes one pattern by equations on closed walks.
Section~\ref{s:lattice} keeps all four as atoms and determines their
joins by common orthogonal neighbours. To realize these joins we need
only approximate the operators on two faces at a time. A tensor in a
finite-dimensional space and its conjugate provides the two close
vectors whose difference we can prescribe
(Sections~\ref{s:prepare} and~\ref{s:inflate}).

\subsection{How much of the table can be tested at once?}

For a fixed finite poset one can test whether the projection relations admit
positive moments on successively longer words. A second test asks whether a few
named elements at a time can be represented by ordinary events. Higuchi
\cite[Theorems~1.1 and~14.1]{Higuchi} gives an all-orders criterion for a fixed
poset and constructs counterexamples for any prescribed moment order, number of
visible elements and block girth. His examples have commutative moments. We ask
how far the two tests can be taken \emph{as functions of the size of the input},
with their answers required to agree.

An order-$r$ moment functional assigns numbers to words of length at most $2r$
in formal projections $p_a$, with positivity and relations as in
Section~\ref{sec:source}. On a subset of the table, an operation is visible if
its arguments and value all belong to the subset. A local Boolean representation
assigns events in a finite probability space. It preserves visible bounds,
complements and orthogonal sums, and preserves and reflects order and
orthogonality, interpreted as inclusion and disjointness. We impose no condition
on other joins.

\begin{thm}[Finite tests]\label{t:cutoff}
Let $f\colon\NN\to\NN$ be a total computable function. Fix $0<\beta<1/46$ and
$0<\alpha<3/230$. There are arbitrarily large finite simple OMLs $L$ of height
four with no model for which the following hold, with $n=|L|$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At order $r=\max\{2,f(n)\}$ there is a normalized positive tracial moment
functional $m$ for \eqref{eq:model} such that
\[
    m(w)\in 4^{-|w|}\mathbb Z\quad(|w|\le2r),\qquad
    m\big((p_a-p_b)^2\big)\ge\tfrac14\quad(a\ne b).
\]
The common lower bound $1/4$ is optimal on these tables.
\item Every subset of size at most $\lfloor\beta n\rfloor$ has a local Boolean
representation agreeing with $m$ on all words in that subset of length at most
two. For subsets of size at most $\lfloor\alpha n\rfloor$ one can require
agreement through length three.
\end{enumerate}
\end{thm}

The probability spaces may vary with the subset. Agreement refers to the
probabilities of intersections, including repeated events. Already for two
elements there is a limit to this agreement. At order $r\ge\max\{2,n/2\}$,
agreement through length four on every pair would imply the existence of a
global $\{0,1\}$-valued model (Proposition~\ref{p:fourth}). Thus we cannot in
general require the full joint laws to agree with the tracial data. Gluing two
given operator models over a common finite-dimensional algebra is a different
question \cite[Theorem~17.1]{Higuchi}. Section~\ref{sec:signs} proves the
finite-test theorem by averaging over changes of signs at graph vertices.

\section{Projection equations and binary systems}\label{sec:source}

\subsection{Moments and separation}

There are two distinct uniformity questions in the moment test. How long must
the words be? Can one keep the same positive gap between distinct elements as
the length increases? We first fix the table and allow the word length to
increase without bound.

Use the free real unital $*$-algebra on self-adjoint letters $p_a$, one for each
element of a finite OMP. The empty word $1$ and the letter $p_1$ are distinct.
Take as relations $p_a^2-p_a=0$ and the equations \eqref{eq:model} with $P_a,I$
replaced by $p_a,1$. Write each relation as $R=0$ and include its adjoint.

An \emph{order-$r$ moment functional}, $r\ge2$, is real linear on the span of
words of length at most $2r$. We require
\[
 m(1)=1,\qquad m(w^*)=m(w),\qquad
             [m(u^*v)]_{|u|,|v|\le r}\succeq0,
\]
and $m(uRv)=0$ whenever $|u|+\deg R+|v|\le2r$. We call $m$ \emph{tracial} if
$m(uv)=m(vu)$ for $|u|+|v|\le2r$. Its \emph{squared gap} is the minimum of
$m((p_a-p_b)^2)$ over $a\ne b$.

\begin{prop}\label{p:moment}
For a finite OMP the following tests characterize the indicated representations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A model exists if and only if every order is feasible.
\item A weak embedding exists if and only if
\begin{equation}\label{eq:gap}
  \exists j\ge1\ \ \forall r\ge2\ \ \exists m\text{ of order }r\text{ with squared gap at least }1/j.
\end{equation}
\item A unit-separated weak embedding exists if and only if for each $a\ne b$
and each $r\ge2$ there is an order-$r$ functional with $m((p_a-p_b)^2)=1$ for
that pair.
\end{enumerate}
These predicates belong to $\coRE$, $\Sigma^0_2$ and $\coRE$, respectively.
\end{prop}

\begin{proof}
We give the compactness argument of \cite[Theorem~1.1]{Higuchi} to make clear
which choices can depend on the order. Write $\|u\|_m^2=m(u^*u)$ for the Gram
seminorm on polynomials of degree at most $r$. For $\deg u<r$, idempotence gives
\begin{equation}\label{eq:split}
        \|p_a u\|_m^2+\|(1-p_a)u\|_m^2=\|u\|_m^2 .
\end{equation}
Removing first letters shows that every word of length at most $r$ has seminorm
at most one. Every word of length at most $2r$ can be written as $u^*v$ with
$|u|,|v|\le r$. Cauchy--Schwarz therefore bounds its moment in absolute value by
one.

Choose feasible functionals at orders tending to infinity. A diagonal
subsequence converges on every word. The limit defines a positive form on all
polynomials and kills every two-sided multiple of each relation. Divide out the
null space and complete. By \eqref{eq:split}, left multiplication by each letter
descends to a contraction. It is symmetric and idempotent, hence an orthogonal
projection. Each relation has zero matrix elements between all word vectors and
so holds as an operator identity. Complexifying gives a model with a unit vector
represented by $1$. Conversely, the real part of any vector state at a unit
vector gives feasible moments at every order.

For an injective model choose, for each unequal pair, a unit vector on which the
projections differ. The average of the corresponding functionals has strictly
positive squared gap because the table is finite. In the other direction the
fixed lower bound in \eqref{eq:gap} survives passage to the limit and separates
the projections on the vector $1$.

If $\|P_a-P_b\|=1$, take unit vectors along which this norm is approached. At
each fixed order a subsequential limit gives the equality in~\textup{(iii)}.
Conversely take the limiting model separately for each pair and form their
direct sum. Each pair has a witness of norm one in its own summand, and a
difference of projections is always a contraction.

At fixed order the tests use only polynomial equalities and inequalities with
rational coefficients, including the principal minors of the Gram matrix.
Quantifier elimination over the reals decides them. This proves the three upper
bounds.
\end{proof}

\phead{Intersections}
What does the moment test miss for a lattice? The spectral theorem gives
\[
       (P_aP_bP_a)^k\xrightarrow[k\to\infty]{\rm strong}
       P_{\ran P_a\cap\ran P_b},
\]
since a unit vector is fixed by the compression precisely when both projections
fix it. It suffices to require a zero limit for every pair with $a\wedge b=0$.
Indeed, for $c=a\wedge b$, split off $P_c$ from both projections. The remainders
correspond by orthomodularity to $a\wedge c^\perp$ and $b\wedge c^\perp$, whose
meet is zero. This gives all meets, and complementation gives all joins.

Thus for a strong embedding we may seek one full functional with positive gap satisfying
\begin{equation}\label{eq:decay}
 \lim_{k\to\infty}m\big(w^*(p_ap_bp_a)^k w\big)=0
       \qquad(a\wedge b=0,\ w\text{ any word}).
\end{equation}
Necessity follows by using the average of vector states above. For sufficiency,
the limiting intersection projection kills every word vector by
\eqref{eq:decay}, and those vectors span a dense subspace. Coding each moment by
a fast rational Cauchy sequence leaves only arithmetical conditions on a single
real code. This gives the effective analytic upper bound $\Sigma^1_1$ for finite
tables \cite[Theorem~2.2 and \S8]{Sun}.

\subsection{The source of undecidability}

A binary linear system $S$ has finitely many variables and a list of rows
$(R,b)$ with $R$ a set of variable indices and $b\in\{0,1\}$. A solution assigns
to the variables self-adjoint unitaries $X_i$, also called symmetries, on a
common nonzero Hilbert space. In each row they satisfy
\begin{equation}\label{eq:lcs}
 X_iX_j=X_jX_i\quad(i,j\in R),\qquad
                  \prod_{i\in R}X_i=(-1)^b I .
\end{equation}
We normalize systems to have at least one row, no empty rows, and consecutively
numbered variables all of which occur. Delete unused variables and positive
empty rows, replace a negative empty row by two contradictory unary rows, and
add a fresh positive unary row if no rows remain.

\begin{lem}\label{l:source}
Solvability of normalized binary systems in unrestricted dimension is $\coRE$-complete.
\end{lem}
\begin{proof}
The solution group $\Gamma(S)$ has generators $x_i,J$ of square one, with $J$
central, and relations \eqref{eq:lcs} with $x_i$ in place of $X_i$ and $J^b$ on
the right. A solution represents $J$ by $-I$. Conversely, if $J\ne1$, the
negative eigenspace of $J$ in the left regular representation contains
$\delta_1-\delta_J$ and reduces every generator. Restriction gives a solution.
Thus failure is witnessed by a derivation of $J=1$ in a finite presentation and
is computably enumerable.

For completeness we specify the input to Slofstra's reduction \cite[Theorem~3.1
and Corollary~3.3]{SloEmb}. Fix a computably enumerable complete set $U$ of
positive integers and form
\[
         G=\langle a,t\mid [a,t^nat^{-n}]=1\ (n\in U)\rangle ,
         \qquad [u,v]=uvu^{-1}v^{-1}.
\]
Let $B_0$ have generators $a_i$ for $i\in\mathbb Z$, with only the relations
$[a_i,a_{i+n}]=1$ for $n\in U$. The shift $a_i\mapsto a_{i+1}$ acts on $B_0$.
Sending $a$ to $a_0$ and $t$ to the shift generator identifies $G$ with
$B_0\rtimes\mathbb Z$, with inverse given by $a_i\mapsto t^iat^{-i}$ and the
shift generator mapping to $t$. If $n\notin U$, sending all base generators
except $a_0,a_n$ to $1$ retracts $B_0$ onto the free group on those two letters.
Hence $w_n=[a_0,a_n]$ has infinite order for $n\notin U$, while $w_n=1$ for
$n\in U$.

By Higman's embedding theorem \cite{Higman}, fix a finitely presented group
containing $G$, together with words for $a,t$. Take its direct product $B$ with
a cyclic group of order two generated by $J$. To this presentation adjoin $z$
with
\[
                        zJz^{-1}=J,\qquad zw_nz^{-1}=w_nJ .
\]
When $n\in U$ the second relation kills $J$. Otherwise these conjugations
specify an automorphism $\varphi$ of $D=\langle w_n,J\rangle\simeq\mathbb
Z\times C_2$. To see that $J$ survives, let $B$ act on itself by left
translation. Choose representatives $t'$ for the right cosets $Dt'$ and set
$z(dt')=\varphi(d)t'$. This permutation implements $\varphi$ on the translations
by $D$ and leaves the action of $B$ faithful.

The designated central element still has square one in either case. Slofstra's
construction embeds this group into a solution group and carries $J$ to its sign
generator. The algorithm works without knowing whether $J=1$ \cite[preprint,
pp.~11--12]{SloEmb}. If a row of the resulting system has repeated letters,
retain its required commutations by adding a positive row $xyz$ with a fresh
product letter $z$ for each pair $x,y$ of distinct letters in it. Such a row is
solvable precisely when $x,y$ commute, with $z=xy$. Now cancel repetitions
modulo two and normalize. The resulting system is solvable exactly when $n\notin
U$.
\end{proof}

\subsection{Three projections at a time}

Let $\mathcal S$ be a nonempty finite list of triples of distinct letters.
Number the letters consecutively and use only letters that occur. Rows
may repeat. We seek projections, possibly zero, on a common nonzero
space with
\begin{equation}\label{eq:triple}
             P_x+P_y+P_z=I\qquad ((x,y,z)\in\mathcal S).
\end{equation}
Compression to any one range shows that the three projections are
pairwise orthogonal. The input triples can overlap arbitrarily.

\begin{prop}\label{source}
Solvability of \eqref{eq:triple} is $\coRE$-complete in unrestricted
dimension and $\RE$-complete in finite dimension.
\end{prop}
\begin{proof}
First we give a common translation from partitions of unity and
orthogonality constraints. Express each required orthogonality by
adjoining a fresh third letter to the pair. For the partitions we need
two distinct letters forced to be zero. Introduce five fresh letters
with the relations
\begin{equation}\label{eq:zeros}
              (x,a,b),\qquad (y,a,b),\qquad (x,y,c).
\end{equation}
The first two give $P_x=P_y$, and the third makes these two
projections orthogonal. Thus $P_x=P_y=0$ and $P_c=I$.
Taking $P_a=I$ and $P_b=0$ completes this assignment on any space.

To express a nonempty partition $u_1,\ldots,u_k$, set $s_0=x$ and
introduce fresh letters $s_j,\bar s_j$ for $1\le j\le k$. Impose
\[
  (s_j,\bar s_j,x),\qquad (s_{j-1},u_j,\bar s_j)
          \quad(1\le j\le k),\qquad (s_k,x,y).
\]
Each triple has distinct letters, including at $j=1$.
The equations force
$P_{s_j}=P_{s_{j-1}}+P_{u_j}$ with $P_{s_0}=0$ and $P_{s_k}=I$.
Conversely the partial sums of an orthogonal partition, together
with their complements, solve these equations. An empty partition
is impossible and can be encoded by adjoining $(c,a,b)$ to
\eqref{eq:zeros}. The translation preserves the underlying space.

\phead{Unrestricted dimension}
In each row of \eqref{eq:lcs} introduce a partition indexed by the
assignments of signs with the required product. For different rows
make any two outcomes orthogonal if they disagree on a shared
variable. Joint spectral projections of a solution do this, since
disagreeing outcomes lie in opposite eigenspaces of one symmetry.
Conversely the sum of all outcomes with a given variable positive
is independent of the row. In fact this sum in one row is orthogonal
to the negative sum in another, giving an inclusion of ranges, and
interchanging the rows gives equality. Twice the common positive
projection minus $I$ defines the variable. Within a row these
symmetries are functions of one partition with the required product.
Lemma~\ref{l:source} proves hardness. The compactness argument of
Proposition~\ref{p:moment}\textup{(i)} applies verbatim with the
relations \eqref{eq:triple} and idempotence, giving the upper bound.

\phead{Finite dimension}
Here we use the quantum independence number of a graph.
By Bhattacharyya, Mehta and Zhao \cite[p.~17 and Theorem~2.8]{BMZ},
the following problem is $\RE$-hard. Given a finite graph $(V,E)$
and $t\ge1$, decide whether on some nonzero finite-dimensional
space there exist $t$ partitions of the identity into projections
$(P_v^i)_{v\in V}$, $1\le i\le t$, with
\[
  P_v^iP_w^j=0
  \quad\text{if } i\ne j \text{ and }
            (v=w\text{ or }\{v,w\}\in E).
\]
These are exactly the two kinds of constraints just translated. For
the upper bound, enumerate the dimensions and decide the polynomial
conditions on real and imaginary matrix entries by real quantifier
elimination.
\end{proof}

The translation also applies directly to the models of
Definition~\ref{d:model}. Use the letters of \eqref{eq:zeros} and
a symbol $u_d$ for each $d\ne0,1$. Impose $(u_d,u_{d^\perp},x)$ for
complements. For nonzero orthogonal $d,e$ with $s=d\oplus e<1$ impose
$(u_d,u_e,u_{s^\perp})$. These three symbols are distinct by
orthogonality. If $s=1$, then $e=d^\perp$ by orthomodularity. Thus
each model extends on its original space and every solution restricts
to a model. There is no reason for that restriction to be injective.
We next examine when the equations of triples already describe all
the orthogonal sums of a lattice.

\section{Which joins have to be tested?}\label{s:join}

A diagram consists of finitely many points and three-point lines, with
every point on a line. Its incidence graph has a vertex for each point
and each line and an edge for each incidence. We require girth at least
ten. Distance between points counts lines on a shortest path,
with distance $+\infty$ between components. Write
$x\perp y$ for distinct collinear points, and call them neighbours.

\subsection{From a diagram to a table}

To form the lattice $L(G)$ of a diagram $G$, introduce for each point $p$
an atom $p$ and a distinct formal coatom $p^\perp$. Adjoin $0,1$
and declare $p<q^\perp$ exactly when $p,q$ are distinct points
on a line. The incidence girth condition makes the line through
two collinear points unique. Its third point is their only common
collinear neighbour, since another would give a six-cycle.
For noncollinear points each common neighbour gives a simple
incidence path of length four between them. Two such paths would
give a cycle of length at most eight.

Thus $p\vee q$ for distinct atoms is the coatom of their common
neighbour if there is one, and $1$ otherwise. This determines all
joins and, by duality, all meets. Interchanging $p$ and $p^\perp$
and swapping the bounds reverses the order, since collinearity is
symmetric. Each $p$ is incomparable with $p^\perp$, so their meet
is $0$ and their join is $1$. For $p<q^\perp$, the third point $r$
on the line satisfies
\[
 p^\perp\wedge q^\perp=r,\qquad p\vee r=q^\perp.
\]
This verifies the only nontrivial case of the orthomodular law.
The lines are exactly the partitions of $1$ into three atoms.
Apart from sums with $0$ and sums of complements, the orthogonal
sums are those of two points on a line. Hence a model is determined
by projections at the points summing to $I$ on each line.

For subspaces we use $+$ for algebraic sum and $\vee$ for closed
span. Often a point, its range and its orthogonal projection have the
same name. In particular $x\perp y$ in the diagram implies $X\perp Y$
in any model, where $X=P_xH$ and $Y=P_yH$. The reverse implication
requires care. We take inner products linear in the second variable,
so that $v^*w$ denotes the inner product of column vectors $v,w$.

\begin{lem}[Atom joins suffice]\label{l:joins}
Suppose every point projection is nonzero. A model gives a strong
embedding if and only if for each pair of distinct noncollinear
points $x,y$ we have
\begin{equation}\label{eq:atomjoin}
                    X\vee Y=R^\perp ,
\end{equation}
where $R$ is the range at their common neighbour, or $0$ if there
is none.

More generally, we may omit the test for one unordered pair $A,B$
at distance at least four. The remaining tests imply that the map
preserves and reflects order and gives the correct value of every
binary join and meet except possibly
\[
                    A\vee B,\qquad A^\perp\wedge B^\perp .
\]
\end{lem}
\begin{proof}
The table gives necessity, and on a line the partition equation
already gives \eqref{eq:atomjoin}. Assume the remaining tests,
allowing one omission.

\phead{Intersections of atoms}
Collinear points have orthogonal ranges. If $x,y$ are noncollinear
with a common neighbour $r$, let $x',y'$ complete their two lines
with $r$. The pair $x',y'$ shares $r$ and hence is not the omitted
pair. Thus $X'\vee Y'=R^\perp$. A vector in $X\cap Y$ is
perpendicular to $X',Y'$ and $R$, hence zero.

If $x,y$ have no common neighbour, choose $a\perp x$ and $b\perp y$
outside the omitted pair. This is possible on any line through each
point, since no line contains both $A$ and $B$. Then $a\ne b$.
A vector in $X\cap Y$ is perpendicular to the join of the ranges at
$a,b$. It therefore vanishes or lies in the range at a common
neighbour $u$ of $a,b$. We have $u\ne x$, for otherwise $b$ would
be a common neighbour of $x,y$. As $u,x$ share $a$, the preceding
case gives zero intersection again.

\phead{Mixed joins}
For distinct noncollinear $x,y$, take a line $(y,c,d)$.
We need $X\vee Y^\perp=H$, where $Y^\perp=C\oplus D$.
If the test for $x,c$ was omitted, $x$ is at distance at least
three from $d$. Consequently $X\vee D=H$ by a test that was kept.
The same argument works with $c,d$ exchanged.

In the remaining cases both joins $X\vee C$ and $X\vee D$ are
known. If $x\perp c$ then $X\vee D=C^\perp$, which together with
$C$ spans $H$. Interchange $c,d$ if necessary. Otherwise each
join is $H$ or the complement of an atom. If both are complements,
the two atoms must be distinct, since the only common neighbour of
$c,d$ is $y$, which is noncollinear with $x$. Writing $U,V$
for the two atomic ranges, we have
\[
      U^\perp\vee V^\perp=(U\cap V)^\perp=H
\]
by the result on intersections of atoms. Only the closed linear
span is needed here.

Comparisons and complementation handle the remaining mixed joins.
Duality gives all mixed meets and all joins of coatoms. It gives
every meet of coatoms for which we tested the dual join.

\phead{Reflection of order}
Every element of a finite OML is a join of atoms, by successively
splitting off nonzero orthogonal differences. Thus if $u\not\le v$
there is an atom $p\le u$ with $p\not\le v$. The meet $p\wedge v=0$
is among those just verified. Its image is the intersection of the
two ranges, and $P_p\ne0$. Hence $\ran P_u\not\subseteq\ran P_v$.
This proves order reflection and injectivity, with or without the
omission.
\end{proof}

We shall also use a criterion for simplicity. An OML is simple if
its only congruences are equality and the universal relation.

\begin{lem}\label{l:simple}
A finite OML with two nonorthogonal atoms whose join is $1$ is simple.
Every bounded ortholattice homomorphism from it to a nontrivial
ortholattice is injective.
\end{lem}
\begin{proof}
A nontrivial identification gives congruent elements $a,b$ with
$a\not\le b$. Then $a\wedge(a\wedge b)^\perp$ is congruent to zero
and is nonzero by orthomodularity. Any atom $p$ below this difference
is congruent to zero as well. If $q$ is an atom nonorthogonal to $p$,
then $q=q\wedge 1$ is congruent to $q\wedge p^\perp=0$. In the graph
joining distinct nonorthogonal atoms, the two given atoms are adjacent
and every other atom is adjacent to at least one of them. Indeed, an
atom orthogonal to both would be orthogonal to $1$. Hence every atom
is congruent to zero. Their join is $1$ by finite orthomodularity.
The kernel of a bounded homomorphism to a nontrivial target cannot be
universal.
\end{proof}

\phead{Finite-dimensional targets}
The obstruction in this case can be read from the table alone. We
recall the criterion of \cite[Proposition~8.1]{Sun} and give a direct
proof to explain the special role of height two.

\begin{prop}\label{p:modular}
A finite OML embeds strongly in finite dimension if and only if it
is modular. Its least target dimension is then its height.
\end{prop}
\begin{proof}
Finite-dimensional subspace lattices are modular, and every strict
step of a chain costs at least one dimension.

Conversely, suppose the lattice is modular. Its rank function satisfies
\[
       r(x)+r(y)=r(x\wedge y)+r(x\vee y).
\]
Indeed, joining with $y$ and meeting with $x$ give inverse isomorphisms
between $[x\wedge y,x]$ and $[y,x\vee y]$. In any interval two distinct
coatoms therefore cover their meet. Induction on the size of the
interval, comparing chains through these coatoms with chains through
their meet, shows that all maximal chains have the same length. The
interval isomorphism now gives the formula.

Call atoms points and rank-two elements lines. We claim that two
distinct lines containing at least three points each cannot share
a point. Otherwise their join $z$ has rank three. In $[0,z]$ any
two distinct lines meet in one point, and two distinct points lie
on exactly one line. On each of our two lines take two points other
than their intersection. No three of the four are collinear.

For any two distinct lines in $[0,z]$ there is a point outside their
union. If the four chosen points all lie in the union, two lie on
each line. Join them in disjoint pairs across the two lines. The
intersection of the two new lines is outside the union. Projection
from an exterior point bijects the original two lines, so all lines
have the same number $h+1$ of points, where $h\ge2$.

Relative complementation $x\mapsto z\wedge x^\perp$ is an
order-reversing involution on $[0,z]$ by orthomodularity. It pairs
each point with a line missing that point. Thus the matrix on points
given by $C_{pq}=\mathbf 1_{\{p\le q^\perp\}}$ is symmetric, has zero
diagonal and has row sums $h+1$. The lines assigned to distinct points
meet in exactly one point, so $C^2=hI+J$, with $J$ the all-ones
matrix. On the orthogonal complement of the constants the eigenvalues
are $\pm\sqrt h$. Thus $0=\operatorname{tr}C=h+1+m\sqrt h$ for some
integer $m$. This would make $\sqrt h$ an integer dividing $h+1$
and $h$, an impossibility.

Now take as $z_i$ all lines with at least three points and all atoms
on none of them. Any two distinct nonorthogonal atoms lie on such a
line, since the relative complement of the first in their join gives
a third point. Hence the $z_i$ are pairwise orthogonal and their join
is $1$. The maps
\[
       x\longmapsto (x\wedge z_i)_i,\qquad
       (y_i)_i\longmapsto\bigvee_i y_i\quad(y_i\le z_i)
\]
identify the lattice with the product of the intervals $[0,z_i]$.
Indeed every element is a join of atoms, and by modularity
$(\bigvee_i y_i)\wedge z_j=y_j$ since $\bigvee_{i\ne j}y_i\le z_j^\perp$.
The same orthogonality and De Morgan's law give componentwise relative
complementation.

A rank-one factor uses one coordinate. In a rank-two factor assign
the complementary pairs of atoms to distinct pairs of perpendicular
rays in $\CC^2$. Distinct rays meet in zero and span the plane. The
orthogonal sum of these representations uses the sum of the ranks
of the factors, which is the height of the product.
\end{proof}

\subsection{Open tests for closed sums}\label{s:open}

Fix a separable infinite-dimensional space $H$ with orthonormal basis
$(u_j)_{j\ge1}$. On the operator unit ball the metric
\[
                   d(T,S)=\sum_{j\ge1}2^{-j}\|(T-S)u_j\|
\]
is complete and induces the strong operator topology. A Cauchy
sequence converges on each $u_j$, and the uniform bound extends the
limit and the convergence to all vectors. Self-adjointness is closed
by matrix coefficients, and multiplication is jointly continuous on
bounded sets. Thus the models of a finite diagram, including those
with zero projections, form a complete metric space.

We always have $X+Y\subseteq R^\perp$ in \eqref{eq:atomjoin}. For the
opposite inclusion after closure it suffices to impose
\begin{equation}\label{disttest}
                 \dist((I-P_R)h,X+Y)<\epsilon
\end{equation}
for $h$ in a countable dense set and positive rational $\epsilon$.
Each test is open. If $P_x\xi+P_y\eta$ witnesses the inequality,
keep $\xi,\eta$ fixed as the projections vary. Nonvanishing of a
projection is also open. On any nonempty closed family in which all
these tests are dense, Baire's theorem gives a dense set of strong
embeddings. We may make a different perturbation for each test.

In proving density we often add a separable orthogonal summand.
To return to $H$, take a unitary $U$ from the enlarged space onto
$H$ fixing the probes of the neighbourhood, the vector $h$ in
\eqref{disttest} and all their images under the original projections.
Such a unitary exists by extending the identity on a finite-dimensional
space. For every listed vector $v$, original projection $P$ and
perturbed projection $P'$ we then have
\[
      \|(UP'U^*-P)v\|=\|P'v-Pv\|.
\]
The distance test is unchanged because $Uh=h$. When we need to
keep an entire subdiagram fixed, we will choose its embedding on a
countable direct sum in advance.

\begin{example}\label{ex:array}
The lattice of the array in the introduction does embed strongly in
$\CL(\ell^2(\NN))$. Its diagram consists of two disjoint lines. To
test one cross pair $X,Y$, add a fresh unit vector $n$ assigned to
both, and rotate the second decomposition alone, taking $n$ to the
direction of $n+\delta h$ for an old test vector $h$. The new sum
contains $h$ by subtraction, and the rotation tends to the identity
in norm. Nonvanishing is dense by adding scalar summands. This proves
the assertion by \eqref{disttest}. The same subtraction will reappear
when several other lines constrain both subspaces.
\end{example}

\section{A common kernel for all the letters}\label{sec:columns}

A letter in the system $\mathcal S$ of Proposition~\ref{source} may occur
in many rows. Identifying its occurrences can create short incidence
cycles. We give each occurrence a separate place in the diagram
and ask that the copies agree on a subspace. One positive operator
will determine this subspace for all the letters at once.

\subsection{Choosing the sites}

Each letter will visit every site in a cyclic order. We first
choose the orders so that the resulting graph has large girth.

\begin{lem}\label{lem:shared-cycles}
Fix integers $g\ge5$ and $m\ge1$. For all sufficiently large even
$N$, a set of $N$ sites in two equal parts admits $m$ alternating
Hamilton cycles whose union is simple and has girth at least $g$.
Such orders can be found effectively.
\end{lem}

\begin{proof}
Choose the cycles independently by putting uniform random
permutations of the two parts in alternate positions. Give each
cycle its own colour. In the union count cycles of length less
than $g$, counting parallel edges as a cycle of length two.

A prescribed coloured cycle of length $\ell<g$ occurs with
probability $O_g(N^{-\ell})$. Indeed, a single colour cannot
contain a shorter cycle than its Hamilton cycle. If a colour
prescribes $r$ edges forming $k$ disjoint paths, these paths
have at most $(2N)^k$ placements in the cyclic order, allowing
both orientations. Each placement specifies $r+k$ positions
and has probability $O_g(N^{-r-k})$. Multiply over the colours.
Summing over the vertices and colours now bounds the expected
number of short cycles by a constant depending only on $g,m$.
Start with a realization satisfying this bound.

Choose an edge $ab$ on a short cycle, directed as in the Hamilton
cycle of its colour. On that Hamilton cycle take a second directed
edge $cd$ with $a,c$ in opposite parts. Require both $c,d$ to be at
distance at least $g$ from $\{a,b\}$ in the union and $cd$ to lie on
no short cycle. Half the edges have the required direction. The
degree bound $2m$ and the bound on the number of short cycles
exclude only a bounded number of them.

Replace $ab,cd$ by $ac,bd$, reversing the segment from $b$ to $c$.
This gives a single alternating Hamilton cycle again. A new short
cycle using only one new edge would violate the distance bound.
If it used both, the old paths between them would have to join
$a$ to $b$ and $c$ to $d$, by the same bound. The latter path
together with $cd$ would have been a short cycle. Thus every
switch decreases the number of short cycles. This proves existence,
and finite search over the orders finds a choice whenever one exists.
\end{proof}

Write $\Delta$ for the union. For any fixed number of reservations
we may also choose that many sites at pairwise distance at least
$g$ in $\Delta$, even with their parts prescribed in advance.
Each earlier choice excludes a ball of bounded size, independently
of $N$.

\subsection{The initial diagram}

A \emph{link} between two points completes them to a line with a
new private point. In a model this imposes orthogonality and
determines the private projection by subtraction from $I$.

Number the letters $1,\ldots,m$. Use Lemma~\ref{lem:shared-cycles}
with $g=10$ and write $\tau_v$
for the successor permutation of the cycle for $v$. At each site
$i$ introduce a point $s_i$ shared by all the letters. For each
letter $v$ use the lines
\begin{equation}\label{eq:shared-columns}
       (X_{vi},Y_{vi},s_i),\qquad
       (X_{vi},Y_{v,\tau_v(i)},r_{vi}).
\end{equation}
We call the $X$'s and $Y$'s column points. The second line is a
link. For each source triple $(v_1,v_2,v_3)$ add a row
$(C_1,C_2,C_3)$ of new points and the following links.
\begin{itemize}
\item For $a<b$ link an $X_{v_a i}$ to an $X_{v_b j}$.
\item For each $a$ link $C_a$ to a $Y_{v_a i}$.
\end{itemize}
Use a separate reserved site for each of the nine column occurrences
per row, with all reservations across all rows at mutual distance
at least ten in $\Delta$. Search over even $N$, cyclic orders and
reservations in a fixed order until the first success. Denote the
resulting diagram by $G_0$.

The graph $\Gamma$ of direct links between sites consists of
$\Delta$ and a matching of additional $X$--$X$ links. It is simple
and has girth at least five. In fact, between successive matching
edges of a cycle, read cyclically, one must travel in $\Delta$
between distinct reserved sites. The sites linked to row entries
will be called terminal sites. They have pairwise distance at least
three in $\Gamma$. From any such site it takes at least ten steps
in $\Delta$ to reach an endpoint of the matching.

The diagram is connected and its incidence girth is at least ten.
Omit the rows and their links for the moment. Contracting the tree
of first lines in \eqref{eq:shared-columns} at each site sends
an incidence cycle to a closed trail of distinct edges of $\Gamma$.
Hence the cycle uses at least five lines. A cycle visiting a row
must pass through the site part between distinct terminal sites.
That passage uses at least three direct links in addition to the
two links at its ends.

\subsection{Reading the equations on a subspace}

In a model put $D=\sum_i s_i$, in projection notation. For a unit
vector $\xi$ we have
\[
                   \langle \xi,D\xi\rangle=\sum_i\|s_i\xi\|^2 .
\]
Thus $0\in\sigma(D)$ asks for unit vectors on which all the $s_i$
are simultaneously small.

\begin{prop}\label{kernel}
The source has a solution if and only if $G_0$ has a projection
model with $0\in\sigma(D)$. In that case $G_0$ even has a model
with every $s_i=0$.
\end{prop}

\begin{proof}
Subtract the equations of the two lines in
\eqref{eq:shared-columns}, then sum around the cycle for $v$.
This gives
\begin{equation}\label{eq:shared-defect}
 Y_{v,\tau_v(i)}-Y_{vi}=s_i-r_{vi},\qquad
                  \sum_i r_{vi}=D .
\end{equation}
The second equality has the same right hand side for every $v$.

Suppose $0\in\sigma(D)$. Take unit vectors with expectations of
$D$ tending to zero. A weak-star cluster point of their vector
states on the unital $C^*$-algebra of the projections is a state
annihilating $D$. In its cyclic representation all line equations
persist and positivity puts the cyclic unit vector in the kernel
of $D$. Hence in this representation
\[
                      E=\ker D=\bigcap_i\ker s_i\ne0 .
\]
In finite dimension the original model already has this property.

By \eqref{eq:shared-defect} each $r_{vi}$ annihilates $E$. Going
once around the cycle shows that all $Y_{vi}$ for a fixed $v$
agree on $E$, and the first lines give the same conclusion for
the $X_{vi}$. For $\xi\in E$ the common value $X_{vi}\xi$ lies
in every $\ker s_j$, since we can write it as $X_{vj}\xi$ for
any $j$. Thus $E$ reduces all the column projections. Write their
restrictions as $T_v$ and $I_E-T_v$.

For a source triple, the three $X$--$X$ links make the $T_{v_a}$
pairwise orthogonal. At the terminal site for $C_a$ we have
$C_a\le I-Y_{v_a i}$. Compressing the row equation to $E$ gives
\[
       I_E=\sum_{a=1}^3 P_E C_a|_E
             \ \le\ \sum_{a=1}^3 T_{v_a}\ \le\ I_E .
\]
The middle sum is therefore $I_E$, as required in \eqref{eq:triple}.
This argument requires $E$ to reduce only the column projections.

Conversely, from a solution $(T_v)$ take $s_i=0$,
$X_{vi}=T_v$, $Y_{vi}=I-T_v$ and $C_a=T_{v_a}$ in each row.
All linked pairs are orthogonal, so all private points are determined.
\end{proof}

The spectral condition carries information that the individual
points of $G_0$ cannot detect. In fact we can separate any ordered
pair of points by scalar models, for every source system.

\begin{lem}\label{scalar}
Each point of $G_0$ takes value one in some scalar model. For
any two distinct points $x,y$ there is a scalar model with
$x=1$ and $y=0$.
\end{lem}

\begin{proof}
Prescribe value one at a single point or at two noncollinear
points. Activate precisely the sites of prescribed column points.
Set $s_i=0$ there and $s_i=1$ elsewhere. At each active site choose
one point of each splitting $(X_{vi},Y_{vi})$ to be one, respecting
the prescriptions. Two prescribed columns at the same site must
be in different splittings. Elsewhere all column points are zero. A private
point takes value one exactly when both ends of its link are zero.

With two active sites both prescriptions are used. There is at most
one direct link between the sites, and at least one of its ends
can be left unchosen by noncollinearity. Each row has an entry
whose terminal site is inactive. Choose such an entry in each row.

With one active site a prescribed private point on a direct link
can forbid at most one choice there. A prescribed row entry or
the private point of its link forbids the corresponding $Y$.
These restrictions are compatible with the prescribed column points
by noncollinearity. Use any prescribed row entry. In every other row
choose an entry with inactive terminal site, avoiding the entry of
any prescribed private link point. There are at least two inactive
terminal sites per row.

With no active sites all direct links have private value one.
In each row there is at most one prescribed entry, and the
prescriptions at private points forbid at most two entries and
leave any prescribed entry available.

Now prescribe $x=1$. If $y$ is collinear with $x$ this forces
$y=0$. Otherwise, of the two other points on a line through $y$,
at least one is noncollinear with $x$ by the girth condition.
Prescribing that point as well gives $y=0$.
\end{proof}

\section{Strong embeddings of the initial diagram}\label{sec:unanchored}

A solution in Proposition~\ref{kernel} makes every $s_i$ vanish.
An embedding must keep every $s_i$ nonzero. We shall approximate
the vanishing condition on prescribed vectors while imposing
all the lattice joins. Only the local arrangement of the links
matters for this approximation.

At each of finitely many sites allow a nonempty finite family
of splittings
\[
            (X_{vi},Y_{vi},s_i),\qquad
            X_{vi}\oplus Y_{vi}=T_i=s_i^\perp .
\]
Here $T_i$ denotes a site subspace. Each side of a splitting is
a column point, and the two sides are called partners. Direct
links join column points at distinct sites. Assume that their
site graph $\Gamma$ is simple, with one link per edge, and has
girth at least five. We also allow auxiliary rows $(R_1,R_2,R_3)$,
writing $R_a$ for the $C_a$ of the preceding section. Each entry
$R_a$, called a port, is linked to a column point $U_a$ at its
terminal site. All terminal sites across all rows are distinct
and at pairwise distance at least three in $\Gamma$. Each link
has its own private point. Assume incidence girth at least ten.
In particular $G_0$ has these properties.

\begin{prop}\label{prop:all-unanchored}
For any such diagram the projection models on a fixed separable
infinite-dimensional Hilbert space form a nonempty space in which
the strong embeddings are comeagre for the strong operator topology.
\end{prop}

As in Example~\ref{ex:array}, adjoining $n+\delta h_i$ and
$n+\delta h_j$ to the two spaces puts $h_i-h_j$ in their sum.
We can take $n$ perpendicular to all the vectors on which we
test the perturbation. To see which
$h_i,h_j$ are allowed, we first arrange that linear relations among
the sites and ports are easy to read.

\subsection{Regular models}

Let $\mathcal K=\bigoplus_i T_i$ be the abstract orthogonal sum of
the sites, and let $W:\mathcal K\to H$ add their inclusions.
A hat on a column space denotes its copy in $\mathcal K$, so that
$W\widehat U=U$. Call a model \emph{regular} if the following hold.
\begin{enumerate}
\item All column spaces are infinite dimensional. The synthesis
map $W$ is bounded below. Write $F$ for its closed range.
\item Any two sides from distinct splittings at the same site
have zero intersection and algebraic sum $T_i$.
\item In each row the forms $E_r=W^*P_{R_r}W$ have kernels
$\widehat U_r$ and are bounded below by positive constants on
$\widehat U_r^\perp$.
\end{enumerate}

For a regular model take mutually orthogonal sites. At each site
choose a distinct orthogonal decomposition of a plane into rays for
each splitting. Repeat this same finite list on countably many
copies of the plane. Any two rays from different splittings span
the plane with the same angle on every copy, so their sums over
the copies span the site algebraically. For a row the operators on
$\mathcal K$
\[
         E_r^0=\tfrac12\sum_{k\ne r}P_{\widehat U_k}
            +\tfrac13\left(I-\sum_k P_{\widehat U_k}\right)
\]
sum to $I$, and $E_r^0\ge (I-P_{\widehat U_r})/3$ with kernel
$\widehat U_r$. Indeed the three terminals occupy different
coordinates. To realize the row, identify $\mathcal K$ with its
image under the isometry
\[
           u\longmapsto\big((E_1^0)^{1/2}u,
                            (E_2^0)^{1/2}u,(E_3^0)^{1/2}u\big)
\]
and use the three coordinate projections. Give each row its own
extra orthogonal summand for this dilation and extend it arbitrarily
as a partition on the other extra summands. This constructs a
regular model. The formula for $E_r^0$ works for arbitrary
splittings when the sites are mutually orthogonal.

\begin{lem}[Regularization]\label{lem:clifford-regularization}
On a fixed separable infinite-dimensional space regular models are
strongly dense in all projection models, including those with zero
entries. More precisely, given a model
on a separable $H$ and $\varepsilon>0$, there is a regular model
on a larger separable $H'$ such that, for the inclusion $J:H\to H'$,
\[
                   \|P'_qJ-JP_q\|<\varepsilon
                       \qquad\text{for every point }q .
\]
\end{lem}

\begin{proof}
We first give the synthesis and the row forms positive lower
bounds on the required subspaces. This will allow us to correct
all link equations after a small change of the splittings.

\phead{Enlarging the sites}
Add a regular model as an orthogonal summand so that every site
is infinite dimensional. Number the splittings at a site locally
from $1$ to $k$. Let $S_v$ equal $1$ on $X_{vi}$ and $-1$ on
$Y_{vi}$. Put
\[
 Z_0=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 C_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Z=Z_0^{\otimes k},
\]
\[
 C_v=Z_0^{\otimes(v-1)}\otimes C_0\otimes I^{\otimes(k-v)}
                      \qquad (1\le v\le k) .
\]
The $k+1$ symmetries $Z,C_1,\ldots,C_k$ anticommute pairwise,
since $Z_0C_0=-C_0Z_0$.
Enlarge this site to $T_i\otimes(\mathbb C^2)^{\otimes k}$,
using $S_v\otimes Z$ for its splittings. The coordinate indexed
by $e_1^{\otimes k}$ retains the original site. Put each other coordinate
copy in a separate orthogonal summand where all the other sites
are zero. On that summand each row can put the identity at a port
whose terminal lies at another site. Do this for every site.
The original model is still a direct summand.

\phead{Lower bounds}
Use $\mathcal K,W$ for the enlarged sites and their synthesis.
Realize the same abstract splittings with mutually orthogonal
sites as above, obtaining an isometry $W_0$ and the forms $E_r^0$.
On the orthogonal sum of the two ambient spaces use the direct
sums of the row projections, but embed the sites by
\[
       W_\eta u=\sqrt{1-\eta^2}\,Wu\oplus\eta W_0u,\qquad 0<\eta<1 .
\]
This map is isometric on each site and preserves all link
orthogonalities. Its Gram operator $G=W_\eta^*W_\eta$ satisfies
$G\ge\eta^2 I$. For each row the new forms satisfy
\[
      E_r=W_\eta^*P_{R_r}W_\eta\ge
        \tfrac{\eta^2}{3}(I-P_{\widehat U_r}),\qquad
      E_r\widehat U_r=0,\qquad \sum_r E_r=G .
\]
Fix $\eta$ for the next steps.

\phead{Separating the splittings}
On the abstract sites replace the enlarged symmetries by
\[
        \widetilde S_v=\sqrt{1-\rho^2}\,S_v\otimes Z
                         +\rho I\otimes C_v,\qquad 0<\rho<1 .
\]
Anticommutation gives $\widetilde S_v^2=I$ and, for $v\ne w$,
\[
 \|\widetilde S_v\widetilde S_w+\widetilde S_w\widetilde S_v\|
     =(1-\rho^2)\|S_vS_w+S_wS_v\|\le 2(1-\rho^2).
\]
Thus the sum of any two signed symmetries from distinct splittings
has norm at most $\sqrt{4-2\rho^2}<2$, by squaring. The sum of
their positive spectral projections is invertible and has norm
less than two. Invertibility gives algebraic spanning, and a
nonzero intersection would give eigenvalue two. Each side remains
infinite dimensional for small $\rho$, since the projections
converge in norm to the enlarged ones.

\phead{Correcting the direct links}
For a direct link with newly oriented sides $P\subset T_i$ and
$Q\subset T_j$ in the abstract sum, replace the Gram block
$G_{ji}:T_i\to T_j$ by
\[
                        G_{ji}-P_QG_{ji}P_P
\]
and the opposite block by its adjoint. Each unordered pair of
sites occurs at most once. The subtracted terms tend to zero in
norm with $\rho$ by the original orthogonalities. The resulting
$G'$ has identity diagonal blocks and stays bounded below for
small $\rho$. Hence
\[
                      W'=W_\eta G^{-1/2}(G')^{1/2}
\]
is close to $W_\eta$, isometric on each site, and realizes the
corrected Gram operator.

\phead{Correcting a row}
We need forms with the new kernels that sum to $G'$. In
$\mathcal K$ choose a unitary $V$ near $I$ carrying the three
old kernels to the three new ones. They lie in separate site
coordinates. For nearby projections $P,Q$ the polar unitary
of $QP+(I-Q)(I-P)$ carries the range of $P$ onto that of $Q$.

Split $\mathcal K$ into the three new kernels and their common
orthogonal complement. Distribute the blocks of $G'-VGV^*$
among the forms $VE_rV^*$. Assign each diagonal block or pair
of adjoint off-diagonal blocks to an index $r$ whose kernel
occurs in neither block coordinate. There is always such an
index among the three. The corrections annihilate the respective
kernels and tend to zero in norm. The resulting forms $E'_r$
therefore retain a positive lower bound on the kernel complements
and sum to $G'$.

To realize these forms with a small change of the row, use the
polar decompositions $P_{R_r}W_\eta=J_r E_r^{1/2}$. The final
spaces of the $J_r$ are mutually orthogonal. Put
\[
                 W_*=\sum_r J_rV^*(E'_r)^{1/2}.
\]
Then $W_*\to W_\eta$ in norm and $W_*^*P_{R_r}W_*=E'_r$,
since $V^*$ carries the support of $E'_r$ onto the initial space
of $J_r$. In particular $W_*^*W_*=G'$. The two nearby isometries
$L=W_*(G')^{-1/2}$ and $M=W'(G')^{-1/2}$ satisfy
\[
        BL=M,\qquad B^*M=L,\qquad
        B=ML^*+(I-MM^*)(I-LL^*) .
\]
As $B$ is close to $I$ and $B^*BL=L$, its polar unitary carries
$L$ to $M$ and hence $W_*$ to $W'$. Conjugate the row by this
unitary. The same construction applies independently to each row.

Finally, at the $W_\eta$ step each site isometry differs in norm
by $O(\eta)$ from its former inclusion into the first summand.
The same holds for every column inclusion and hence for the range
projections. The row projections at that step are direct sums.
For fixed $\eta$ all subsequent changes tend to zero in norm with
$\rho$. The $s_i$ and the private points are recovered by
subtraction. Choosing first $\eta$, then $\rho$, gives the estimate
on the entire original summand. For infinite-dimensional $H$,
identify the enlarged space unitarily with $H$ while fixing any
prescribed finite list of old vectors and their projection images.
This gives the asserted strong density.
\end{proof}

\subsection{How a row meets the sites}

In a regular model the three conditions give
\[
     F\cap R_r^\perp=U_r,\qquad
     F\cap(R_s\oplus R_t)=U_r,\qquad \{r,s,t\}=\{1,2,3\}.
\]
Indeed $Wu\perp R_r$ exactly when $u\in\ker E_r$. Also the
restriction of $P_{F^\perp}$ to $R_r$ is bounded below. To see
this, the kernels of $E_s,E_t$ are orthogonal in $\mathcal K$,
so $E_s+E_t\ge cI$ for some $c>0$. Thus
\[
        \|(I-P_{R_r})Wu\|^2\ge c\|u\|^2
              \ge c\|Wu\|^2/\|W\|^2 .
\]
It follows that $\|P_{R_r}|_F\|<1$ and the same holds for its
adjoint $P_F|_{R_r}$. In particular $R_r\cap F=0$, and the sum
of $R_r$ with any closed subspace of $F$ is closed.

For two different rows we can arrange a further condition in
any strong neighbourhood. Choose from each row one space of the
form $R_r$, $R_r^\perp$ or $R_r\oplus U_r$, and denote the choices
by $V,V'$. We can achieve
\begin{equation}\label{eq:projected-transversal}
                 P_{F^\perp}V\cap P_{F^\perp}V'=0 .
\end{equation}
Add an infinite-dimensional orthogonal summand on which all
$T_i=0$ and all $s_i=I$. In each of the two rows put this
summand at a port making the chosen space zero there. Such a port
exists for each of the three types. Both projected spaces are
now perpendicular to the new summand. Rotate the closure of the
second projected space through a small nonzero angle towards an
isometric copy in that summand, fixing $F$. Apply the rotation
to the second row alone. Every nonzero vector of the rotated
projected space has a nonzero component in the new summand.
This proves \eqref{eq:projected-transversal}. The terminal columns
are fixed and the row forms on $\mathcal K$ are unchanged.
Recompute private points by complementation. As in the preceding
lemma, the identification of the enlarged space may fix all the
vectors used to specify a neighbourhood and their projection
images.

\subsection{Joins of column points}

At a site $i$ select one side of each splitting. Let $N_i^0$
be the sum of $T_i$ and the opposite ends of all direct links
from selected sides. Let $N_i$ also include the port linked to
a selected side, if there is one. The sum $N_i^0$ is closed by
the lower bound on $W$ and simplicity of $\Gamma$, since each
neighbouring site contributes at most one column space. The
preceding estimates make $N_i$ closed as well. The choice of
$N_i$ has a direct meaning. A vector perpendicular to $N_i$ can
be added to all selected sides without violating orthogonality
to their old partners or to the old ends of their links.

\begin{lem}\label{lem:unanchored}
In the space of all projection models, a comeagre set satisfies
the prescribed joins of all pairs of column points.
\end{lem}

\begin{proof}
For one open test \eqref{disttest} start with a regular model in
the given neighbourhood, using Lemma~\ref{lem:clifford-regularization}.
Two points at the same site already span $T_i$ by their splitting
or by regularity, as required by the common neighbour $s_i$.
Take noncollinear column points $P,Q$ at different sites $i,j$,
and write $R$ for their common neighbour space, or zero in its
absence.

\phead{Selecting the sides}
Select $P$ and $Q$ at their respective sites. If $i,j$ are
adjacent, leave each end of their link unselected unless already
prescribed. At most one end is prescribed. At distance two there
is a unique common neighbouring site $k$. Leave the ends at $i,j$
of the links to $k$ unselected unless prescribed. At greater
distance avoid selecting a terminal column unless prescribed.
Complete the selections arbitrarily. We claim that, after the
allowed perturbation \eqref{eq:projected-transversal} if needed,
\begin{equation}\label{eq:cover-column}
               \overline{P+Q+N_i^\perp+N_j^\perp}=R^\perp .
\end{equation}

First $N_i\cap N_j=N_i^0\cap N_j^0$. A single port term drops
out since it meets $F$ trivially. For ports of different rows
use \eqref{eq:projected-transversal}. For two ports $R_r,R_s$
of the same row, the difference of the two port components must
belong to
\[
                (R_r+R_s)\cap F=U_t
\]
for the third index $t$. Its site lies outside both closed
neighbourhoods of $i,j$ in $\Gamma$, by separation of the
terminals. Independence of the sites makes the difference zero.
Orthogonality then makes both port components zero.

The orthogonal complement on the left of \eqref{eq:cover-column}
is now $P^\perp\cap Q^\perp\cap N_i^0\cap N_j^0$. For nonadjacent
sites the only possible common coordinate is at $k$ when the
distance is two. Both links there must have been forced by $P,Q$.
The opposite ends at $k$ have zero intersection unless they are
the same point, in which case it is the common neighbour of $P,Q$.

For adjacent sites there is no third common coordinate. If neither
end of the link was prescribed the intersection is zero. Otherwise
suppose $P$ forced the link to $U$ at $j$. Then
$N_i^0\cap N_j^0=U$ and $P\perp U$. Inside $T_j$, the orthogonal
complement of $Q$ is its partner. Its intersection with $U$ is
zero unless that partner is $U$ itself. In this last case $U$
is the common neighbour. This proves \eqref{eq:cover-column}.

\phead{Adding two planes}
Approximate the vector $(I-P_R)h$ of the test within half its
tolerance by
\[
                p+q+h_i-h_j,\qquad
          p\in P,\quad q\in Q,\quad h_l\in N_l^\perp .
\]
Add three orthonormal vectors $n,m_i,m_j$ in a fresh summand,
initially with all sites zero there. In each row assign $n$ to
a port avoiding all ports linked to selected sides at $i,j$.
There are at most two forbidden ports. Assign $m_l$ to a port
avoiding the possible link to an unselected side at $l$.

For $l=i,j$ adjoin $n+\delta h_l$ to every selected side at $l$
and $m_l$ to every unselected side. These two directions are
perpendicular to one another and to $T_l$. Old link ends remain
orthogonal to the new directions by the choices of $N_l$ and of
the ports. On the link between $i,j$, if present, at least one
end gains only $m_l$, perpendicular to either direction at the
other end. Thus all equations hold after recomputing the $s_l$
and private points.

On every fixed old vector the projections converge to their
original values as $\delta\downarrow0$. This includes the projection
defining the target of the test. The new sum contains the chosen
approximant exactly, since
\[
             \frac{(n+\delta h_i)-(n+\delta h_j)}{\delta}=h_i-h_j .
\]
Fixing $h$, the neighbourhood probes and their original projection
images under the unitary of Section~\ref{s:open} preserves both the
test and the required approximation. The enlarged model
need only satisfy the equations, since we work in the full model
space. Baire's theorem gives the lemma.
\end{proof}

\subsection{Joins involving the other points}

\begin{proof}[Proof of Proposition~\ref{prop:all-unanchored}]
All remaining tests also start at a regular model. Write $D_{PQ}$
for the private point of a direct link and $L_\alpha$ for that
of the link from $R_\alpha$ to $U_\alpha$. Here the row is
understood in the index $\alpha$. For each point $Z$ outside
the columns put $B_Z=Z^\perp$ and $M_Z=B_Z\cap F$. The
intersection formulas for a row give
\[
\begin{array}{c|cc}
 Z&B_Z&M_Z\\ \hline
 s_j&T_j&T_j\\
 D_{PQ}&P\oplus Q&P\oplus Q\\
 R_\alpha&R_\alpha^\perp&U_\alpha\\
 L_\alpha&R_\alpha\oplus U_\alpha&U_\alpha .
\end{array}
\]
Each such $Z$ can be made nonzero on a fresh scalar summand with
all $T_i=0$, by choosing the port in each row appropriately.
The columns are already nonzero. This proves density of the
nonvanishing tests.

\phead{Two points outside the columns}
For a noncollinear pair $Z,Z'$ we compute $B_Z\cap B_{Z'}$.
If either space lies in $F$, the answer is $M_Z\cap M_{Z'}$.
The same holds for distinct rows after
\eqref{eq:projected-transversal}. Two distinct site spaces have
zero intersection. In every other case the lists of contributing
sites have at most one site in common, since direct links have
distinct unordered site pairs. At a common site a whole site
space retains the other column, and two columns intersect only
if identical. The surviving column is precisely the common
neighbour, with zero intersection when there is none.

In one row the ports are collinear, as are $R_\alpha,L_\alpha$.
For different indices $\alpha,\beta$ in this row,
\[
       R_\alpha^\perp\cap(R_\beta\oplus U_\beta)=R_\beta
\]
since $U_\beta\cap R_\alpha^\perp=U_\beta\cap U_\alpha=0$.
For $L_\alpha,L_\beta$ the difference of the port components
in an intersection vector lies in both $U_\alpha+U_\beta$ and
$(R_\alpha+R_\beta)\cap F=U_\gamma$, with $\gamma$ the third
index. Independence makes this difference zero, so both port
components and then both column components vanish.

\phead{One column point}
Let $P$ at $i$ be noncollinear with $Z$ outside the columns.
Select $P$ and one side of each other splitting at $i$. To
specify the choices, call the sites occurring in the last column
of the table the support of $M_Z$. If $i$ belongs to this
support then $Z\ne s_i$ by noncollinearity. Leave the indicated
column at $i$ unselected, as it differs from $P$.

If $i$ is outside the support it is adjacent to at most one
site of the support. Indeed a support of size two is an edge,
and $\Gamma$ has no triangles. Avoid selecting the end at $i$
of a link to the support unless forced by $P$. If $Z$ belongs
to a row or is a private point of that row, also avoid selecting
any terminal of that row at $i$ unless forced. The two requirements
are compatible, since in the latter case the support consists of
one terminal site and distinct terminals have distance at least
three.

With $N_i$ defined by this selection and $R$ the common neighbour
space or zero, we claim
\begin{equation}\label{eq:kernel-mixed}
                  P^\perp\cap N_i\cap B_Z=R .
\end{equation}
Consider a possible port term $R_\beta$ of $N_i$. It drops out
when $B_Z\subset F$, and for a different row we may use
\eqref{eq:projected-transversal} on $R_\beta,B_Z$. In the same
row the selection was forced by $P=U_\beta$, and the index
$\alpha$ of $Z$ differs from $\beta$. For $Z=R_\alpha$ the
entire $R_\beta$ survives, since it is perpendicular to $P$ and
$R_\alpha$. The site part $N_i^0$ misses $U_\alpha$ by terminal
separation. For $Z=L_\alpha$ the difference of the port components
must lie in
\[
                 (N_i^0+U_\alpha)\cap U_\gamma=0,
\]
where again $\gamma$ is the third index. The two orthogonal port
components vanish and $N_i^0\cap U_\alpha=0$. This proves the
claim in the two cases involving the same row.

In all other cases it remains to intersect $N_i^0$ with $M_Z$.
If $i$ belongs to the support, the intersection is exactly the
indicated column at $i$. For a direct link the other end is
absent from $N_i^0$ because we left the end at $i$ unselected.
Intersecting with $P^\perp$ retains this column precisely when
it is the partner of $P$. If $i$ lies outside the support, the
only possible contribution comes from a link forced by $P$.
Its opposite end survives precisely when $M_Z$ contains it, by
the intersection rule for two columns at a site. In either case
the surviving point is exactly the common neighbour. This proves
\eqref{eq:kernel-mixed}.

\phead{Keeping a direction in the second point}
By \eqref{eq:kernel-mixed}, $P+Z+N_i^\perp$ is dense in $R^\perp$.
Approximate the target of a test by $p+z+h_i$ with $p\in P$,
$z\in Z$ and $h_i\in N_i^\perp$. Add fresh orthonormal vectors
$n,m_i$, starting with all sites zero on them. Put $n$ in $Z$
and keep it perpendicular to any port linked to a selected side.
For $Z=R_\alpha$ this is possible because $U_\alpha$ was not
selected. For $Z=L_\alpha$ at most two ports are forbidden.
Assign $m_i$ as in the two-column construction.

Adjoin $n+\delta h_i$ to the selected sides and $m_i$ to the
others. The same orthogonality checks apply. Crucially, $n$ still
lies in the new space $Z'$. For a private point incident at $i$
the end at $i$ was unselected and gains only $m_i$. Other private
points, ports and all possible $s_j$ with $j\ne i$ retain $n$
directly. Thus the new sum contains
\[
               p+P_{Z'}z+\frac{(n+\delta h_i)-n}{\delta}
                    \ \longrightarrow\ p+z+h_i .
\]
All projections converge on the old vectors, so this proves
density of the last distance tests. Lemma~\ref{lem:unanchored},
Baire's theorem and Lemma~\ref{l:joins} now give the proposition.
\end{proof}

\subsection{A spectral condition on a lattice that always embeds}

\begin{cor}\label{c:spectral}
On the class of tables $L(G_0)$ with the set of atoms $\{s_i\}$ marked,
it is $\coRE$-complete to decide whether there is a strong embedding
such that
\[
                         0\in\sigma\Big(\sum_i s_i\Big).
\]
Every table in the class embeds strongly when no spectral condition
is imposed. The class is decidable up to isomorphism preserving the marked set.
\end{cor}
\begin{proof}
By Proposition~\ref{kernel} the spectral condition in any model gives a
source solution. Conversely take a model with all $s_i=0$ and work on a
separable infinite-dimensional space, restricting to the cyclic subspace
of a unit vector and amplifying if necessary. Fix a unit vector $\xi$.
By Proposition~\ref{prop:all-unanchored}, for each $k\ge1$ there is a
strong embedding with $\sum_i\|s_i\xi\|^2<1/k$. Their orthogonal sum
is a strong embedding since intersections and orthogonal complements
are computed summand by summand. Testing in successive summands proves
the spectral condition. Proposition~\ref{prop:all-unanchored} also gives
the assertion without it.

The numbers of source letters and triples are both bounded by the
number of output points, by the columns and rows respectively. Enumerate
all lists within these bounds and compare the computed marked tables up
to isomorphism. This decides membership and supplies a preimage.
Proposition~\ref{source} now gives both complexity bounds.
\end{proof}

\section{Replacing the spectral condition by a join}\label{sec:attach}

We will remove the marks. The first step distributes the equation at
$s_i$ among nine points in such a way that strong embeddings remain
dense. The second step connects these points to a pair of atoms shared
by the entire diagram.

\subsection{Adding trees}

\begin{lem}\label{trees}
Suppose strong embeddings of a diagram are dense in its projection
models on $\ell^2(\NN)$ in the strong operator topology. Suppose also
that the scalar models have the properties in Lemma~\ref{scalar}. Both
assertions persist on adjoining a line $(p,x,y)$ with $p$ old and
$x,y$ new.
\end{lem}
\begin{proof}
Any two old points can simultaneously be zero. For distinct points
choose a neighbour of the first different from the second, give it
value one and give the second value zero. For a single point choose
any neighbour. Consequently we can take $x=1$ while making any given
old point zero. Conversely any old assignment extends with $x=0$.
The same holds for $y$, and both ordered patterns occur on $x,y$.

We can approximate the old part of any model by strong embeddings and
still approximate the prescribed splitting of $p^\perp$. Indeed let
$p_n\to p$ strongly. On a finite list of test vectors take orthonormal
bases of the spans of their $x$ components and their $y$ components.
Project the two lists into $(I-p_n)H$ and orthonormalize jointly.
They converge to the original lists. Assign each new list to the
corresponding side and divide the remaining complement arbitrarily.
This gives the required approximation, since the $p_n$ components
also converge. No old pair gains a common neighbour.

Consider $x$ and an old point $D\ne p$. Start with a model whose old
part embeds strongly. The required join is $\overline{D+p^\perp}$,
because $D^\perp\cap p$ is $p$ for $D\perp p$ and zero otherwise.
Add a scalar summand with $D=1$, $p=0$ and $x=1$. For $h\in p^\perp$
in the original space rotate the new unit vector $n$ inside the
enlarged $p^\perp$ to the direction of $n+\delta h$, carrying the
splitting with it. As in Example~\ref{ex:array}, $h$ belongs to the
new $x+D$ by subtraction. One approximant $d+h$ suffices for each
strict distance test. The case of $y$ is identical. The scalar
models give density of nonvanishing by adding summands, so Baire's
theorem applies as in Section~\ref{s:open}.
\end{proof}

For each site attach a tree with roots on one line $(U,V,W)$.
A split replaces a point $P$ in the list of leaves by two children
$R,S$, using two lines
\[
                  (P,s,Z),\qquad (R,S,Z).
\]
The point $s$ is the slack of the split. The projection equations give
$R+S=P+s$. Split each root once, then one child of each root once
more. Use the old $s_i$ as slack in the first split of $U$. All
other points, including the five remaining slacks, are new.
There are nine terminal leaves, and cancellation gives
\begin{equation}\label{eq:nine}
            \sum_{\text{leaves }r}r=I+\sum_{\text{slacks }s}s
                                      \ \ge\ I+s_i
\end{equation}
on this tree. Starting with the line containing $s_i$, one can add
each successive line at a single existing point. Write $O$ for the
result over all sites. By Lemma~\ref{trees}, strong embeddings of
$O$ are dense in all its models, and the ordered scalar patterns and
simultaneous zeros are available. We call the points of $O$ old points.

\subsection{The pentagon at a leaf}

Add two points $A,B$, called anchors. For each terminal leaf $r$ use
a new pair of branch indices $i,j$, with $A_i=A$ and $A_j=B$.
Branch indices are independent of the earlier site indices. In
addition to the points of $O$ and the anchors we use eleven new
points per leaf. The seven lines are
\begin{equation}\label{lines}
\begin{gathered}
 (p_i,X_i,u_i),\qquad(A_i,K_i,u_i),\qquad(r,p_i,l_i),\\
 (p_j,X_j,u_j),\qquad(A_j,K_j,u_j),\qquad(r,p_j,l_j),\\
                       (X_i,X_j,M_r).
\end{gathered}
\end{equation}
We call this configuration the pentagon at $r$. Its five sides are
the lines left on removing the two lines through the anchors
(Figure~\ref{figpent}). Denote the resulting diagram by $G$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.05cm,y=.84cm,
 point/.style={circle,draw,fill=white,inner sep=2.15pt,line width=.8pt},
 shared/.style={point,fill=black},
 every label/.style={font=\small,inner sep=3pt}]
\draw[line width=.85pt] (0,2.9)--(-2.5,1.4)--(-2.5,-1.4)--(2.5,-1.4)--(2.5,1.4)--cycle;
\draw[line width=.85pt] (-5.8,0)--(-2.5,0) (5.8,0)--(2.5,0);
\node[shared,label=above:$r$] at (0,2.9) {};
\node[point,label=above left:$l_i$] at (-1.25,2.15) {};
\node[point,label=above right:$l_j$] at (1.25,2.15) {};
\node[point,label=left:$p_i$] at (-2.5,1.4) {};
\node[point,label=right:$p_j$] at (2.5,1.4) {};
\node[point,label=right:$u_i$] at (-2.5,0) {};
\node[point,label=left:$u_j$] at (2.5,0) {};
\node[point,label=below:$X_i$] at (-2.5,-1.4) {};
\node[point,label=below:$X_j$] at (2.5,-1.4) {};
\node[point,label=below:$M_r$] at (0,-1.4) {};
\node[point,label=above:$K_i$] at (-4.15,0) {};
\node[point,label=above:$K_j$] at (4.15,0) {};
\node[shared,label=above:$A$] at (-5.8,0) {};
\node[shared,label=above:$B$] at (5.8,0) {};
\end{tikzpicture}
\caption{Each drawn segment through three points is one line. Only
the filled points meet the rest of the diagram. The same anchors occur
at all nine leaves of every tree.}
\label{figpent}
\end{figure}

The diagram is connected. Within a pentagon a path from an anchor to
the leaf uses at least three lines, and a path between anchors uses
at least five. A cycle through an anchor and several pentagons has
at least two passages between distinct attachment points. A cycle
avoiding both anchors lies in one pentagon or in $O$. Thus the
incidence girth is ten. The distance from $A$ to $B$ is exactly five,
along $A,u_i,X_i,X_j,u_j,B$. A path through $O$ would have to reach
a leaf from each end and so use at least six lines. No old pair gains
a common neighbour, since a new point is adjacent to at most one
old point.

Two features of $L(G)$ will be used repeatedly. The anchors are
noncollinear and have no common neighbour. For any branch on the
$A$ side we have
\begin{equation}\label{eq:pent-order}
           A\vee B=1,\qquad A<u_i^\perp,\qquad
                               B\wedge u_i^\perp=0 .
\end{equation}
Indeed $B$ is noncollinear with $u_i$. The first equality gives
simplicity by Lemma~\ref{l:simple}. The three relations violate
modularity, since $(A\vee B)\wedge u_i^\perp=u_i^\perp$ whereas
$A\vee(B\wedge u_i^\perp)=A$.

\subsection{What scalar models see}

\begin{prop}\label{p:separate}
Every table $L(G)$ has a finite separating family of scalar models.
In every scalar model $P_A\le I-P_B$ even though $A\not\le B^\perp$
in the table.
\end{prop}
\begin{proof}
Every scalar assignment on $O$ extends with either anchor one and the
other zero, or both zero. Take $p_i=p_j=0$, $X_i=A$, $X_j=B$ at
each leaf and complete the lines. Both anchors cannot be one.
By \eqref{eq:nine} each tree has a leaf with $r=1$. There
$p_i=p_j=0$, so two unit anchors would force $X_i=X_j=1$,
contrary to the last line of \eqref{lines}.

It suffices to show that on all scalar models the point functions
are nonconstant and no two are identical or complementary. Indeed
complements give the coatoms and the two constants give the bounds.
For the old points this follows from the ordered patterns and the
simultaneous zeros in Lemma~\ref{trees}. The three extensions just
given take care of the anchors.

Fix a leaf, an old assignment with $r=0$, and $A=B=0$. Holding every
other pentagon fixed, take $(p_i,X_i,p_j,X_j)$ to be zero and then
each of the four coordinate vectors in turn. All five choices are
allowed. For each internal point record the set of coordinates for
which its value changes from the value at zero. The line equations
give
\[
\begin{array}{c|ccccccc}
 \text{points} & p_i,l_i & X_i & K_i,u_i & p_j,l_j & X_j & K_j,u_j & M_r\\ \hline
 \text{coordinates} & \{1\}&\{2\}&\{1,2\}&\{3\}&\{4\}&\{3,4\}&\{2,4\}.
\end{array}
\]
Every support is nonempty. This excludes equality or complementarity
with any point outside the pentagon, and distinct supports exclude
both within it. In a column with two entries the values are opposite
on these five assignments. Taking $r=1$ makes $p_i=l_i=0$, and
taking $A_i=1$ makes $K_i=u_i=0$. The same applies to $j$.
This proves separation. Enumerating the scalar assignments and
keeping one witness for each unequal pair is effective.
\end{proof}

\subsection{What a strong embedding forces}

\begin{thm}\label{thm:holder}
In any model of $G$, let $a\in A$, $b\in B$, $\|a\|=1$ and
$\delta=\|a-b\|$. Then at every original site
\begin{equation}\label{eq:holder}
                     \|s_i a\|^2\le 4\delta+4\delta^2.
\end{equation}
In a strong embedding $A+B$ is dense and proper, and the source
system $\mathcal S$ has a solution.
\end{thm}
\begin{proof}
At one leaf abbreviate $X_i,X_j$ to $X,Y$. Since $A\subset p_i\oplus X$
and $p_i\perp r$, we have $r(I-X)a=0$. Similarly $r(I-Y)b=0$.
Now $X+Y$ is a projection, so $2X+2Y-I$ is a symmetry. Hence
\[
 \begin{aligned}
      3ra&=r(2X+2Y-I)a+2r(I-Y)(a-b),\\
      \|ra\|&\le (1+2\delta)/3 .
 \end{aligned}
\]
By \eqref{eq:nine} the nine inequalities at a site yield
\[
       1+\sum_s\|sa\|^2=\sum_r\|ra\|^2\le(1+2\delta)^2 .
\]
One of the six slacks is $s_i$, giving \eqref{eq:holder}.

In a strong embedding \eqref{eq:pent-order} makes $A+B$ dense.
A vector of $u_i^\perp$ in $A+B$ must belong to $A$, since its
$B$ component also lies in $u_i^\perp$. Thus the sum is proper.
If $\|P_AP_B\|<1$, the estimate
\[
  \|u+v\|^2\ge (1-\|P_AP_B\|)(\|u\|^2+\|v\|^2)
                 \qquad(u\in A,\ v\in B)
\]
would make it closed. Hence $\|P_BP_A\|=\|P_AP_B\|=1$. Choose
unit vectors $a$ of $A$ with $\|P_Ba\|\to1$ and take $b=P_Ba$.
Now $\delta\to0$, and \eqref{eq:holder} holds simultaneously at the
finitely many sites. Proposition~\ref{kernel} recovers the solution.
\end{proof}

For the converse we must put every prescribed vector near $A+B$
while keeping all nine inequalities compatible with the line
equations. We first fix the representation of $O$, then study how
much freedom remains at a single pentagon.

\section{Finite extensions of a fixed embedding}\label{sec:fixed}

We now construct the space in which we will realize the joins. The
old diagram $O$ will stay fixed. Every pair except the anchors can
be treated using vectors that approximate scalar models of $O$. The
anchors require one more kind of vector, on which \emph{all} leaf
projections are small at once.

Choose a strong embedding of $O$ on a countable orthogonal sum $H$
of separable Hilbert spaces. We require property~1 for every input.
When $\mathcal S$ has a solution we require property~2 of the same
embedding as well. In each case the vector can be taken in one
summand outside any prescribed finite set of summands.
\begin{enumerate}
\item For every scalar model $\chi$ of $O$ and every $\eta>0$ there is
a unit vector $n$ with $\|Dn-\chi(D)n\|<\eta$ for all old points $D$.
\item For every $\eta>0$ there is a unit vector $e$ with
$\|re\|\le 1/3+\eta$ for all terminal leaves $r$.
\end{enumerate}
For the first property, apply strong density on a single vector in an
infinite amplification of $\chi$. For the second property suppose
$\mathcal S$ has a solution and take the model of
Proposition~\ref{kernel} with all $s_i=0$. We may first restrict it
to the closed span of the images of a nonzero vector under all words
in the projections, and amplify it to infinite dimension if necessary.
Tensor with $\CC^9$. At each tree set the other five slacks equal to
zero and partition the nine coordinates into three groups of three
for the roots. Split each group into a singleton and a pair, then split
the pair. The tensor product of a unit vector with
$\frac13(1,\ldots,1)$ now has leaf projection norms exactly $1/3$.
Apply strong density to this vector.

Take the orthogonal sum of the embeddings obtained for the required
properties with errors tending to zero. Repeat each embedding
infinitely often.
There are only finitely many scalar models. Meets and orthocomplements
are computed summand by summand, so this gives a strong embedding.
Each old point has infinite rank and corank. Unit vectors in
successively distinct summands tend weakly to zero. By allowing
finite sums of such vectors we can also impose orthogonality to any
given finite-dimensional space $F$. Indeed, choose $\dim F+1$ of
them in distinct summands for the same data. Every unit vector in
their span satisfies the same estimates because the summands reduce
all the old projections. Thus no finite support assumption
on $F$ is needed.

\phead{The space of extensions}
Call a projection model of $G$ extending this embedding \emph{finite}
if the two anchors and all the spaces
\[
                T_i=p_i\oplus X_i=A_i\oplus K_i
\]
are finite dimensional. At the leaf $r$ with branches $i,j$ the
conditions on the splittings are $A_i\subseteq T_i$, $p_i\perp r$,
the corresponding conditions at $j$, and $X_i\perp X_j$. The other
points are determined by
\begin{equation}\label{large}
       u_i^\perp=T_i,\qquad l_i^\perp=r\oplus p_i,\qquad
       M_r^\perp=X_i\oplus X_j .
\end{equation}
We refer to $A,B,p_i,X_i,K_i$ as the finite points. Finiteness is
required only of the approximants. Our space for the Baire argument
is the strong closure of the finite extensions. It is nonempty, since
we can take every finite point to be zero.

Nonvanishing is dense for each point. The points in \eqref{large}
are already nonzero in every finite extension. To enlarge $p_i$ or
$X_i$, adjoin a unit vector perpendicular to all finite points and
to a given finite list of test vectors, taking it in $r^\perp$ for
$p_i$. This also enlarges $K_i$. To enlarge $A$, adjoin the same
new direction to $A$ and to all $X_i$ with $A_i=A$. The construction
for $B$ is identical. Here and below we always recompute
$K_i=T_i\ominus A_i$ and the points in \eqref{large} after a change.
Their projections are sums and differences of those already specified.

\subsection{General position for the finite points}\label{sec:finiterestore}

The condition $p_i\perp r$ forces two subspaces into $r^\perp$, one
from each branch. We can arrange that these account for the entire
intersection of $r^\perp$ with the span of the finite points. We also
need to exclude certain relations involving two old subspaces. The
distinction between a sum and its closure is essential here.

\begin{lem}[Finite positions]\label{lem:finite-positions}
Every finite extension is a strong limit of finite extensions of the
same old embedding with the following properties.
\begin{enumerate}
\item At each leaf $r$, in either ordering $i,j$ of its branches,
the projections from $A_i$ to $p_i$ and to $X_i$ are injective, as is
the projection from $X_j$ to $p_i$.
\item The sum $W=A+B+\sum_i K_i$ is algebraically direct. For every
old point $D$,
\[
 W\cap D=0,\qquad
 W\cap D^\perp=
 \begin{cases}
 p_i+p_j &\text{if $D$ is a terminal leaf with branches $i,j$},\\
 0       &\text{otherwise}.
 \end{cases}
\]
\item Put $W_r=A+B+K_i+K_j$ at the leaf $r$. For an old point
$D\ne r$ and a terminal leaf $s\ne r$,
\[
 W_r\cap(r+D^\perp)=0,\qquad
 (W_r+W_s)\cap(r+s)=0 .
\]
Both sums of old subspaces are algebraic.
\end{enumerate}
\end{lem}

\begin{proof}
Fix a finite list of test vectors. We first move the two anchors once
for the whole diagram. We can then treat the pentagons in succession,
keeping both anchors fixed. Ranks may increase in this construction.

\phead{Avoiding algebraic sums}
Fix $r$ and write $P=I-r$. For any finite-dimensional $F$ we claim
that $r^\perp$ is not contained in $C+F$ for any of the spaces
\[
              C=D,\qquad C=r+D^\perp\ (D\ne r),\qquad
              C=r+s\ (s\ne r).
\]
Here $D$ in the first case is arbitrary. To see this, write
$C=\sum_\nu C_\nu$ using the indicated closed summands. Containment
would give
\[
 \|Pv\|\le c\left(\sum_\nu\|P_{C_\nu}v\|^2+\|P_Fv\|^2\right)^{1/2}
                    \qquad(v\in H).
\]
Indeed, lift the inclusion of $r^\perp$ into $H$ through the addition
map on $(\bigoplus_\nu C_\nu)\oplus F$ by taking the preimage
perpendicular to its kernel. This linear lift has closed graph, hence
is bounded. Taking adjoints gives the estimate.

By Lemma~\ref{trees} two specified old points can both be zero in
a scalar model, and two distinct points admit the ordered values
$0,1$. Use the first property of the fixed embedding in distinct
summands, with errors tending to zero. The patterns $(r,D)=(0,0)$,
$(r,D)=(0,1)$ and $(r,s)=(0,0)$ respectively give weakly null unit
vectors on which the left side tends to one and the right side to
zero. This proves the claim. It also covers $C=D^\perp$ for $D\ne r$
by inclusion.

Imposing finitely many orthogonality conditions on $r^\perp$ leaves
the claim valid, since the discarded directions can be added to $F$.
Thus we may choose arbitrarily many orthonormal vectors in this
restricted space, finitely many at a time, independent modulo each
of the listed spaces simultaneously. At each choice impose orthogonality
to the preceding vectors, add them to $F$, and avoid a finite union
of proper linear subspaces.
This uses only that the scalar field is infinite. In $H$ itself we
can use the lists for all leaves at once and also include every
$r^\perp$, since $r$ has infinite rank.

\phead{Moving the two anchors}
For each leaf choose a finite-dimensional $r$-invariant space $H_r$
containing all test vectors and all current finite points. It suffices
to add their $r$-images to their span. Set $F=\sum_r H_r$. Choose
an isometry
\[
                L=[\alpha,\beta]\colon A\oplus B\longrightarrow F^\perp
\]
whose columns are independent modulo each of the preceding spaces
enlarged by $F$. The domain is an abstract orthogonal sum, even if
the initial anchors intersect.

At a given leaf take $A_i=A$, $A_j=B$ and put
$\alpha_i=\alpha$, $\alpha_j=\beta$. Independence modulo $r$ gives
$L^*PL\ge 2\rho I$ for some $0<\rho<1$. Choose maps $b_i^0,b_j^0$
on the respective anchor spaces into $r^\perp\cap H_r^\perp$ with
\[
 \operatorname{Gram}(P\alpha,P\beta,b_i^0,b_j^0)
        =\begin{pmatrix} L^*PL&\rho I\\ \rho I&\rho I\end{pmatrix}.
\]
The matrix is positive definite by the Schur complement. Its first
two lists already lie in the indicated space by invariance of $H_r$.
The remaining columns can be realized there with these lists fixed,
since the space is infinite dimensional. Put $x_i^0=\alpha_i-b_i^0$
and $x_j^0=\alpha_j-b_j^0$. The Gram matrix gives
$(b_i^0)^*x_i^0=(b_j^0)^*x_j^0=0$. Its mixed entries and
$\alpha^*\beta=0$ give $(x_i^0)^*x_j^0=0$. All four maps
$b_i^0,b_j^0,x_i^0,x_j^0$ are injective.

With a common $\epsilon>0$ replace each anchor by the range of
$a\mapsto a+\epsilon\alpha_i a$ on $A_i$. In the original splitting
write $L_i=p_i\ominus p_i A_i$ and $V_i=X_i\ominus X_i A_i$.
Use the new splitting
\begin{align*}
 p_i'&=L_i\oplus\{p_i a+\epsilon b_i^0a:a\in A_i\},\\
 X_i'&=V_i\oplus\{X_i a+\epsilon x_i^0a:a\in A_i\}.
\end{align*}
The two displayed vectors add to the new anchor vector. The
orthogonalities just proved give $p_i'\perp X_i'$ and
$X_i'\perp X_j'$, and $p_i'\perp r$ by construction. Both projections
of the new anchor are injective.

Even if the ranks increase, these projections approximate the old
ones on the test vectors. For $v\in H_r$ the projection of $v$ onto
$p_i'$ equals that of $p_i v$, since the $H_r$ components of $p_i'$
lie in $p_i$. Write $p_i v=l+p_i a$ with $l\in L_i$ and $a\in A_i$
of least norm. A fixed right inverse onto $p_i A_i$ gives
$\|a\|\le C\|v\|$. Hence
\[
        \|(p_i'-p_i)v\|=\dist(p_i v,p_i')
           \le \epsilon C\|b_i^0\|\,\|v\|.
\]
This estimate allows $p_i$ to have a kernel on $A_i$. The same
argument applies to $X_i'$, and convergence of the anchors follows
directly. Finally, the new
anchors are independent modulo each space required of $L$, since
their original components lie in $F$.

\phead{Adjusting one pentagon}
Drop the primes and process the leaves in any order. At the current
leaf the two anchors and the two displayed graph parts of the $p$
spaces are independent modulo $r$. Indeed, projection onto
$r^\perp\cap H_r^\perp$ gives precisely the four lists of the
positive definite Gram matrix, scaled by $\epsilon$.

On each of $L_i,L_j,V_i,V_j$ replace $v$ by $v+\tau e(v)$, with
a separate isometry $e$ into $r^\perp$. On each $V$ space also add
$\tau f(v)$ with a separate isometry $f$ into $r$. Take all these
ranges mutually orthogonal and perpendicular to the current finite
points throughout the diagram. This is possible since $r$ has
infinite rank and corank. The required orthogonalities and the
decompositions of the anchor vectors persist. The changes tend to
zero in norm on the corresponding projections as $\tau\to0$.

For $\tau\ne0$, testing first against the new $e$ directions shows
that the six spaces
\[
                       A,\ B,\ p_i,\ p_j,\ V_i,\ V_j
\]
are independent modulo $r$. Testing against the $f$ directions gives independence
of the images of the two $V$ spaces under $r$ modulo the $r$-image
of the span of the anchors and all previously treated finite points.
Here and below we use the updated names for the spaces. Since each
graph vector in $X_i$ is an anchor vector minus its $p_i$ component,
$T_i=A_i+p_i+V_i$ directly. Thus the six spaces displayed above
sum to $W_r$, and changing coordinates in $T_i$ and $T_j$ gives
the direct sum $A+B+K_i+K_j$.

Fix the preceding nonzero $\tau$ before enlarging $p_i$ to make
the projection $X_j\to p_i$ injective.
The restriction of $P_{X_j}$ to $r^\perp\cap T_i^\perp$ is
surjective. Indeed its range has
orthogonal complement $X_j\cap(r+T_i)=0$ in $X_j$ by the independence
just proved, and $X_j$ is finite dimensional. Here $r+T_i$ is closed
because $T_i$ is finite dimensional. Choose preimages $d_\nu$ of a
basis of $X_j$. Keeping these preimages fixed, adjoin to $p_i$
the vectors $e_\nu+\sigma d_\nu$ with a new parameter $\sigma>0$,
where the $e_\nu$ are orthonormal in $r^\perp$ and perpendicular to
all current finite points, the $d_\nu$ and the test vectors. For
every $\sigma>0$ the enlarged $p_i$ projects onto $X_j$,
so the adjoint is injective. The $e_\nu$ components preserve local
independence modulo $r$. If $D$ has columns $d_\nu$, the new
columns are perpendicular to the old $p_i$ and have Gram matrix
$I+\sigma^2D^*D$. Thus the projection of a test vector $v$ onto
their span has norm at most $\sigma\|D\|\,\|v\|$. Fix $\sigma$ and
repeat with $i,j$ exchanged,
using a separately chosen parameter. Both additions are in $\ker r$.

\phead{Separating the pentagons}
A final rotation of just this pentagon will preserve the local
conditions. In
\[
                    D_0=r^\perp\ominus P(A+B)
\]
the projections of bases of $p_i,p_j,V_i,V_j$ are independent.
Indeed a relation would place a linear combination of these basis
vectors in $r+A+B$, contrary to local independence modulo $r$. Let $S$ be their
projected span. Choose an isometric copy $S'$ of $S$ in $D_0$,
perpendicular to $S$ and all current finite points. By the first
step its basis can be chosen independent modulo every $D$,
$r+D^\perp$ for $D\ne r$, and $r+s$ for $s\ne r$, even after adding
$S$ and all current finite points to each of these spaces. Rotate
$S$ towards $S'$ through an arbitrarily small nonzero angle, acting
as the identity off $S\oplus S'$. The unitary fixes $r,A,B$
pointwise. Apply it only to the new points of the current pentagon.

The components in $S'$ make the rotated columns independent modulo
each listed space together with all preceding columns. Modulo
$r^\perp$ the rotation has no effect. There the $f$ components
already separate the $V_i,V_j$ columns from the preceding ones,
and $p_i,p_j$ vanish. For every old point $D\ne r$ the rotation separates
the columns modulo $D^\perp$ since $D^\perp\subseteq r+D^\perp$.
Consequently, after all leaves have been treated, the only relations
modulo any $D^\perp$ are those forced by the two $p$ spaces at $D$
when $D$ is a leaf. Independence modulo every $D$ gives directness
and $W\cap D=0$. For the sum $r+s$ it suffices to consider the
anchors, the columns at the earlier of these two leaves, and then
the columns at the later one. This proves the two assertions in
part~3. There are only finitely many steps, each possible within
an arbitrarily small error on the original list of test vectors.
\end{proof}

\section{Two nearly equal directions}\label{sec:gram}

The anchors have no common neighbour. To make their sum approximate
a given vector $h$, we shall adjoin a vector $a$ to $A$ and a vector
$b$ to $B$ with
\[
                      a-b=\delta h+2td,\qquad \|d\|=1.
\]
We need $t=o(\delta)$ to recover $h$ after division by $\delta$. How small
can we take $t$ and still satisfy the seven equations at each leaf?
We first solve them away from the existing finite subspaces. The
resulting Gram matrix has least eigenvalue at least a constant
times $t$. We then arrange that the contribution of the existing
subspaces to this matrix is only of order $\delta^2$.

Fix a pentagon \eqref{lines} and abbreviate $p_i,X_i,p_j,X_j$ to
$p,X,q,Y$, respectively. We use $v^*w$ for the inner product,
linear in $w$, and the same notation for the matrix of inner products
of two lists of columns. An effect is a positive contraction.

\begin{lem}[Three effects for a pentagon]\label{lem:pentagon-gram}
Let $e,d:U\to H_0$ be isometries with orthogonal ranges and
$R:V\to H_0$ an isometry, allowing $V=0$. For $0<t\le 1/100$, put
\[
                c=\sqrt{1-t^2},\qquad a=ce+td,\qquad b=ce-td .
\]
Suppose
\[
     L=R^*e,\qquad M=R^*d,\qquad
     \|L\|\le 1/3+t/10,\qquad \|M\|\le 3/4 .
\]
There are effects $E_X,E_Y,E_N$ on $H_0$ with sum $I$ such that
\begin{equation}\label{eq:pentagon-gram}
                 R^*E_Xa=R^*a,\qquad R^*E_Yb=R^*b .
\end{equation}
They can be chosen norm continuously in the data, with
$E_J\ge ktI$ for an absolute constant $k>0$ and $J=X,Y,N$.
Their dilation to an orthogonal partition gives a model of
\eqref{lines} with anchors $\ran a,\ran b$ and leaf $\ran R$.
\end{lem}

\begin{proof}
Write $S=[R,e,d]$ for the map $(v,u,w)\mapsto Rv+eu+dw$ on
$V\oplus(U\oplus U)$. We shall split
\[
    S^*S=\begin{pmatrix} I &[L,M]\\ [L,M]^*& I\end{pmatrix}
\]
into three positive forms. Since
$\|[L,M]\|^2\le\|L\|^2+\|M\|^2<0.68$, the map $S$ is bounded
below and its range is closed.

Give each form the upper left block $I/3$ and write its upper
right block as $Z_J=[x_J,y_J]$. For $\theta=t/c$, the two
conditions in \eqref{eq:pentagon-gram} become
\[
         x_X+\theta y_X=L+\theta M,\qquad
         x_Y-\theta y_Y=L-\theta M .
\]
By the Schur complement, the lower right block of form $J$ must
dominate $3Z_J^*Z_J$. To make these blocks sum to $I$, we must
therefore distribute $Q=I-3\sum_J Z_J^*Z_J$ among them.
At $\theta=0$ we would have $(x_X,x_Y,x_N)=(L,L,-L)$,
so that $Q_{11}=I-9L^*L$ could vanish. Taking
$y_X+y_Y=y_N=M/2$ cancels $Q_{12}$ at $\theta=0$.
We choose $y_X-y_Y=L$ to gain a term linear in $\theta$ in
$Q_{11}$. These choices give
\[
\begin{array}{c|cc}
 J & x_J & y_J\\ \hline
 X &(1-\theta/2)L+3\theta M/4 & L/2+M/4\\
 Y &(1-\theta/2)L-3\theta M/4 &-L/2+M/4\\
 N &-(1-\theta)L             & M/2 .
\end{array}
\]
The columns sum to $L,M$, respectively, and multiplication gives
\begin{align*}
 Q_{11}&=I-(9-12\theta+9\theta^2/2)L^*L-(27\theta^2/8)M^*M,\\
 Q_{22}&=I-(3/2)L^*L-(9/8)M^*M,\\
 Q_{12}&=-(3\theta/4)L^*M-(9\theta/4)M^*L .
\end{align*}
Here $t\le\theta\le 1.001t$. The coefficient of $L^*L$ subtracted
in $Q_{11}$ decreases with $\theta$ in this interval, and
\[
 (9-12t+9t^2/2)(1/3+t/10)^2
 =1-\tfrac{11}{15}t-t^2(0.21-0.18t-0.045t^2)
 \le 1-\tfrac{11}{15}t .
\]
The term in $M^*M$ has norm at most $1.91t^2$. Thus
\[
        Q_{11}\ge 0.60tI,\qquad Q_{22}\ge 0.18I,\qquad
        \|Q_{12}\|\le 0.80t ,
\]
where the last two bounds follow by direct substitution.
Since $0.20t(0.18-0.40t)>(0.80t)^2$, we have $Q\ge0.40tI$.

Distribute $Q$ equally. The three forms
\[
 F_J=\begin{pmatrix}
           I/3&Z_J\\ Z_J^*&3Z_J^*Z_J+Q/3
       \end{pmatrix}
\]
sum to $S^*S$. On $(v,w)\in V\oplus(U\oplus U)$ their values are
\[
                   \tfrac13\|v+3Z_Jw\|^2+\tfrac13 w^*Qw .
\]
The triangular maps $(v,w)\mapsto(v+3Z_Jw,w)$ have uniformly bounded
inverses. Hence $F_J\ge k_0tI$ for an absolute $k_0>0$. With
$D=(S^*S)^{-1}S^*$, put
\[
                     E_J=D^*F_JD+(I-SD)/3 .
\]
Indeed $DS=I$ and $SD$ projects onto $\ran S$. The effects sum
to $I$, satisfy $S^*E_JS=F_J$, and depend continuously in norm
on the data. The bound on $\|S\|$ gives $E_J\ge ktI$ as claimed.

Identify $H_0$ with its image under the isometry
$h\mapsto(E_X^{1/2}h,E_Y^{1/2}h,E_N^{1/2}h)$.
Write $X,Y,N$ for the coordinate projections. By
\eqref{eq:pentagon-gram}, $(I-X)\ran a$ is perpendicular to
$\ran R$. Take its closure for $p$ and the complement of $p$
in $\ker X$ for $u_i$. Then $\ran a\subseteq p\oplus X$
and $p\perp\ran R$. Using $b,Y$ gives $q,u_j$ in the same way.
Take $N$ for $M_r$ and complete the remaining lines by
orthogonal complementation.
\end{proof}

We now work inside the fixed Hilbert space. In the next two lemmas
$R$ denotes the leaf projection, $P=I-R$, and $W$ is a local
finite-dimensional $R$-invariant subspace. In particular $P$ and
$R$ preserve $W^\perp$.

\begin{lem}[A uniform Gram bound]\label{lem:fresh-gram}
Suppose $\ker R$ is infinite dimensional. Let $e,d\in W^\perp$
be orthonormal vectors with
\[
    \|Re\|\le 1/3+t/10,\qquad \|Rd\|\le 3/4,\qquad 0<t\le1/100 .
\]
Set $c=\sqrt{1-t^2}$, $a_0=ce+td$, $b_0=ce-td$.
There are $x_0,y_0\in\ker R\cap W^\perp$ such that
\begin{gather*}
 a_0^*x_0=\|x_0\|^2,\qquad b_0^*y_0=\|y_0\|^2,\qquad
 (a_0-x_0)^*(b_0-y_0)=0,\\
 \operatorname{Gram}(Pe,Pd,x_0,y_0)\ge\kappa tI_4
\end{gather*}
for an absolute constant $\kappa>0$.
\end{lem}

\begin{proof}
The space $F=\operatorname{span}\{e,d,Re,Rd\}\subset W^\perp$
reduces $R$. Apply Lemma~\ref{lem:pentagon-gram} on $F$, using
$e,d$ as one-column isometries and the inclusion $RF\hookrightarrow F$
for the third isometry. Identify the embedded copy of $F$ in the
dilation with $F$ itself. Place its finite-dimensional orthogonal
complement in $\ker R\cap(W+F)^\perp$, which is infinite dimensional.
Thus the given $R$ acts on the dilation space as the projection
onto $RF$.

For the three coordinate projections $X_0,Y_0,N_0$ put
\[
                  x_0=(I-X_0)a_0,\qquad y_0=(I-Y_0)b_0 .
\]
Equation \eqref{eq:pentagon-gram} gives $Rx_0=Ry_0=0$.
Orthogonality gives the three scalar identities. To see why the
estimate survives dilation, let $z\in\operatorname{span}\{Pe,Pd\}$
and $u,v\in\CC$. The three components of $z+x_0u+y_0v$ are the
respective projections of
\[
           z_1=z+b_0v,\qquad z_2=z+a_0u,\qquad
           z_3=z+a_0u+b_0v .
\]
These vectors lie in $F$, so the lower bounds on the effects give
\[
       \|z+x_0u+y_0v\|^2\ge kt\sum_{\nu=1}^3\|z_\nu\|^2 .
\]
The differences $z_3-z_1,z_3-z_2$ recover $a_0u,b_0v$, and
$z_1+z_2-z_3=z$. Hence the sum on the right is at least
$(\|z\|^2+|u|^2+|v|^2)/7$. Finally
$\operatorname{Gram}(Pe,Pd)=I_2-[Re,Rd]^*[Re,Rd]\ge 0.32I_2$.
This proves the claim with $\kappa=0.32k/7$.
\end{proof}

We shall use $x_0,y_0$ as the components of $a_0,b_0$ in $p,q$,
respectively. We next prescribe components in $W$ for all four vectors.
The Gram bound lets us restore orthogonality by changing just the
parts of $x_0,y_0$ in $W^\perp$.

\begin{lem}[Enlarging both anchors]\label{lem:affine-contact}
In a pentagon \eqref{lines} suppose $A,B,p,X,q,Y$ have finite rank,
$\ker R$ is infinite dimensional and the map
\[
  D:pH\oplus XH\oplus qH\oplus YH\longrightarrow\ker R,\qquad
  D(u,v,w,s)=P(u+v+w+s)
\]
is injective. Let $W$ contain these six ranges and two fixed vectors
$h_A,h_B$. Choose $e,d,t,c,a_0,b_0$ as in
Lemma~\ref{lem:fresh-gram}. For $\delta>0$ put
\[
                 a=a_0+\delta h_A,\qquad b=b_0+\delta h_B .
\]
If $\delta^2/t$ is sufficiently small, the anchors can be enlarged
to $AH+\CC a$ and $BH+\CC b$ by adding one dimension to each of
$pH,XH,qH,YH$, keeping $R$ fixed. The pentagon equations and the
injectivity of $D$ persist. On $W$ the projections change in operator
norm by $O(\delta/\sqrt t)$. The threshold and the implied constant
depend only on the given pentagon and $h_A,h_B$.
If $t=o(\delta)$, then $(a-b)/\delta\to h_A-h_B$ in norm.
\end{lem}

\begin{proof}
We shall adjoin $x,a-x,y,b-y$ to $pH,XH,qH,YH$, respectively.
First impose orthogonality to the required old spaces. The map
$D^*z=(pz,Xz,qz,Yz)$ is onto even on $\ran D$, since $D^*D$
is invertible on the finite-dimensional domain of $D$. Choose
$x_1,y_1\in\ran D\subseteq W\cap\ker R$ with
\[
         D^*x_1=(ph_A,0,0,Yh_A),\qquad
         D^*y_1=(0,Xh_B,qh_B,0) .
\]
Write
\[
          x=\delta x_1+x_f,\qquad y=\delta y_1+y_f,\qquad
          x_f,y_f\in W^\perp\cap\ker R .
\]
Thus $x,y$ lie in $\ker R$ and are perpendicular to $XH,YH$,
respectively. Also $a-x$ is perpendicular to $pH+YH$ and $b-y$
to $qH+XH$. The conditions on the four new vectors reduce to
\begin{equation}\label{eq:affine-contact}
       a^*x=\|x\|^2,\qquad b^*y=\|y\|^2,\qquad
       (a-x)^*(b-y)=0 .
\end{equation}

In the Gram matrix of Lemma~\ref{lem:fresh-gram} replace $x_0,y_0$
by $x_f,y_f$, retaining the block for $Pe,Pd$ and all pairings
with $Pd$. To impose the first two equations, prescribe
\begin{align*}
 (Pe)^*x_f&=(Pe)^*x_0-(\delta^2/c)h_A^*x_1,\\
 (Pe)^*y_f&=(Pe)^*y_0-(\delta^2/c)h_B^*y_1,\\
 \|x_f\|^2&=\|x_0\|^2-\delta^2\|x_1\|^2,\qquad
 \|y_f\|^2=\|y_0\|^2-\delta^2\|y_1\|^2 .
\end{align*}
Indeed these choices keep both $a^*x$ and $\|x\|^2$ equal to
$\|x_0\|^2$, and likewise on the other side. They also change
$a_0^*y_0$ and $x_0^*b_0$ by $-\delta^2 h_B^*y_1$ and
$-\delta^2 x_1^*h_A$, respectively, on replacing $x_0,y_0$
by $x_f,y_f$. Thus the last equation in \eqref{eq:affine-contact}
requires exactly
\[
 x_f^*y_f=x_0^*y_0-\delta^2\bigl(
 h_B^*y_1+x_1^*h_A+(h_A-x_1)^*(h_B-y_1)\bigr).
\]
Use the adjoints in the transposed positions. Every correction
is $O(\delta^2)$, uniformly in the choice of $e,d,t$. The new
Gram matrix is therefore bounded below by $\kappa t I_4/2$ for
$\delta^2/t$ sufficiently small. To realize it, take the columns
of its square root and send the first two isometrically to $Pe,Pd$.
Their Gram matrix is unchanged, and the isometry extends to all four
columns in the infinite-dimensional space $W^\perp\cap\ker R$.

The first two equations of \eqref{eq:affine-contact} give
$p\perp X$ and $q\perp Y$ after enlargement. The third gives
$X\perp Y$.
Both $p,q$ stay in $\ker R$. The two sums contain the enlarged
anchors. All four old ranges have been retained in full, including
the parts of $pH,XH$ orthogonal to $pAH,XAH$, respectively, and
the corresponding parts on the opposite branch. Recompute the
$K$ spaces and the complementary points in \eqref{lines}.

After applying $P$, the $W^\perp$ components of the four added
vectors are
\[
                  x_f,\quad Pa_0-x_f,\quad y_f,\quad Pb_0-y_f .
\]
They are independent, since they recover $x_f,y_f$ and
$Pa_0,Pb_0$, hence also $Pe,Pd$ as $ct\ne0$. This proves the
rank and injectivity assertions because the old image of $D$
lies in $W$. Each displayed vector has norm at least
$\sqrt{\kappa t/2}$ by the Gram bound. The same lower bound holds
before applying $P$. Orthogonalizing each added vector against
its own old range leaves its $W^\perp$ component unchanged and
its $W$ component of norm $O(\delta)$. Its normalized direction
therefore contributes $O(\delta/\sqrt t)$ to the change of
the projection restricted to $W$. For the anchors this bound improves to $O(\delta)$, since
$a_0,b_0$ are unit vectors. Subtraction gives the bounds for all
remaining projections. Finally
$(a-b)/\delta=h_A-h_B+(2t/\delta)d$.
\end{proof}

\section{Verification of the joins}\label{sec:alljoins}

\subsection{The pair of anchors}\label{s:anchors}

For this pair suppose $\mathcal S$ has a solution, so that both
properties in Section~\ref{sec:fixed} are available. Start with a
finite extension in the position of
Lemma~\ref{lem:finite-positions}. At each leaf $r$ the sum $T_i+T_j$
is direct and disjoint from $r$. Thus the map $D$ of
Lemma~\ref{lem:affine-contact} is injective. Fix a test vector $h$
and a strong neighbourhood specified by finitely many probes.
For each $r$ choose a finite-dimensional $r$-invariant space
containing $h$, the probes and all the finite pieces. It suffices
to adjoin their images under $r$ to their span. Denote the sum
of these spaces over the leaves by $F$.

Take $t=\delta^{3/2}$. By the second property of the fixed embedding
in Section~\ref{sec:fixed}, we can choose $\dim F+2$ unit vectors
$\xi$ in distinct summands, each satisfying $\|r\xi\|\le1/3+t/10$
at every leaf. Each $r$ preserves the summands, so every unit vector
in their span satisfies the same bounds. This span contains two orthonormal
vectors $e,d$ perpendicular to $F$. In particular $\|rd\|\le3/4$
at every leaf.

Apply Lemma~\ref{lem:affine-contact} at all leaves with these
$e,d$ and with $h_A=h$, $h_B=0$. The same $a,b$ enlarge the
anchors everywhere. All remaining choices are local, since the
pentagons share only their anchors and the old embedding stays
fixed. There are finitely many leaves, so one sufficiently small
$\delta$ works for all of them. The projections change by
$O(\delta^{1/4})$ on the probes, and the new algebraic sum contains
\[
                      \frac{a-b}{\delta}=h+2\delta^{1/2}d .
\]
This proves density of every test \eqref{disttest} for the anchors.
The two requirements on the scale can now be read off separately.
The ratio $\delta^2/t$ controls positivity of the perturbed Gram
matrix, and $t/\delta$ controls the distance to $h$.

\subsection{A test for one pair at a time}\label{s:subtraction}

We drop the solvability assumption. From here to the end of the
pairwise verification we use only the first property of the fixed
embedding. We can arrange that the two directions used in the
subtraction have the same leading term up to $o(\delta)$.
The main question is then which first-order terms are allowed by
the lines. We answer it at a finite extension in the position of
Lemma~\ref{lem:finite-positions}. The perturbed extension only has
to satisfy the line equations. References to equal points concern
their labels in the diagram, even when some ranges vanish.

\phead{Two choices of coordinates}
At a leaf $r$ with opposite branches $i,j$ we have
\begin{align}
 &T_i\cap T_j=0,\qquad p_i\cap A_i=X_i\cap A_i=0,\qquad
 X_j\cap T_i^\perp=0, \label{trans}\\
 &W=A+B+\sum_i K_i=A+B+\sum_i(p_i+V_i),\qquad
 V_i=X_i\ominus X_i A_i . \label{coords}
\end{align}
Indeed, the first equality in \eqref{trans} follows from directness
in the lemma, the next two from injectivity of the two anchor
projections, and the last from injectivity of $p_i$ on $X_j$.
Both sums in \eqref{coords} are direct, with $p_i,V_i$ separate
summands, since $X_i a=a-p_i a$ for $a\in A_i$ and
$X_i|_{A_i}$ is injective. We shall use the first coordinates to
distinguish branches. Each of $X_i,p_i$ projects injectively to
$K_i$ within $T_i$. Thus one such space from each of distinct
branches gives independent subspaces even modulo $A+B$. Also
\[
                     K_i+X_i=K_i+p_i=T_i ,
\]
since the maps from $X_i$ and $p_i$ to $A_i$ are adjoints of
injective maps in finite dimension and hence surjective.

\phead{Subtraction}
Suppose the points to be tested are $Q,Z$ and their common neighbour
is $R$, with $R=0$ in its absence. Let $U,V$ be linear subspaces. Suppose that for any fixed
$g\in U$, $k\in V$ we can place vectors of the form
\[
                   n+\delta g+o(\delta),\qquad
                   n+\delta k+o(\delta)
\]
in the respective new ranges while approximating the original
projections on any prescribed finite list of vectors. The leading
unit vector $n$ may depend on $\delta$. Then it suffices to prove
\[
                Q^\perp\cap Z^\perp\cap U^\perp\cap V^\perp=R.
\]
Indeed, the initial vector $(I-P_R)h$ in \eqref{disttest} can then
be approximated by one sum $q+z+g-k$ with $q\in Q$, $z\in Z$.
Include $h,q,z$ among the test vectors. Project $q,z$ onto the
new ranges and add the difference of the displayed vectors divided
by $\delta$. This approximates the chosen sum, and the new target
projection on $h$ is close to the initial one. We use only one such
sum for each open test. Often $Z$ stays fixed, $V=0$, and we simply
subtract $P_Zn=n+o(\delta)$.

This argument requires that $g,k$ can be chosen independently.
When a branch must move with its own anchor we will instead specify
the difference directly. In that case the two first-order terms
are constrained by the inclusion of the anchor in $T_i$.

\phead{Choosing $n$}
We will ask for one old point $D$ to take the value one, possibly
with a different leaf taking the value zero, or for at most two
leaves to take the value zero. These scalar patterns exist by
Lemma~\ref{trees}. Use the first property in Section~\ref{sec:fixed}
with error $\delta^3$, requiring $n$ to be perpendicular to a
finite-dimensional space $F$ containing $W$, the test vectors and
the chosen first-order terms. When a direction must belong to
$r^\perp$ exactly, require the scalar value zero at $r$ and include
$rF$ among the orthogonality conditions on $n$. Then $(I-r)n$ is
still perpendicular to $F$ and differs from $n$ by at most $\delta^3$.
For two different leaves we can make the two replacements separately,
starting with the same $n$. The resulting error after subtraction and
division by $\delta$ is at most $2\delta^2$.

To adjoin a vector means to add its span to the given space. Each
enlargement below adds at most one direction to any one $T_i$ or
anchor. After orthogonalization against the original space the
direction has norm tending to one and inner products tending to
zero with all test vectors. This proves the required approximation
for the enlarged spaces and hence, by subtraction, for $K_i$ and
the points of \eqref{large}.

\subsection{A finite point and an old point}\label{sec:oldjoins}

Let $D$ be old. Choose $n$ with scalar value one at $D$, so that
we can subtract $Dn$. Only the test for $p_i$ will also require a
zero at its leaf.

\phead{An anchor}
Take $A$ and index the branches so that $A_i=A$, $A_j=B$ at
each leaf. Moving $A$ affects every branch on its side. The
restriction imposed on the first-order term by the opposite branch
is orthogonality to
\[
                    G_i=(I-p_i)X_jH=u_i X_jH .
\]
Indeed, for $h\perp\sum_iG_i$ adjoin $n+\delta h$ to $A$ and
$n+\delta u_i h$ to each $X_i$ on its side. Their difference is
in $T_i$, so the enlarged $T_i$ contains the enlarged anchor.
The new direction of $X_i$ is perpendicular to $T_i$ and to $X_j$
because $X_j u_i h=X_j(I-p_i)h=0$.

We claim that $(\sum_iG_i)\cap D^\perp=0$. Write a vector in this
intersection as a sum of terms $(I-p_i)x_j$ with $x_j\in X_j$.
The $K_j$ coordinate comes only from $x_j$ and determines it
injectively. By Lemma~\ref{lem:finite-positions} all these terms
vanish except possibly the one at $D$ if $D$ is a leaf. There,
$(I-p_i)x_j\in p_i+p_j$ implies $x_j\in p_j$ by directness of
$T_i+T_j$, so $x_j=0$ as well. Thus
$D+(\sum_iG_i)^\perp=H$, since the second summand has finite
codimension. Subtraction proves the test for $A,D$. The same
argument works for $B,D$.

\phead{The points $X_i$ and $K_i$}
For $h\in T_i^\perp\cap X_j^\perp$ adjoin $n+\delta h$ to $X_i$,
keeping the anchor fixed. This adds the same vector to $K_i$.
For $Q=X_i,K_i$ respectively the obstruction to spanning is
\[
 D^\perp\cap Q^\perp\cap(T_i+X_j)
  =\begin{cases}
      D^\perp\cap(p_i+X_j) & (Q=X_i),\\
      D^\perp\cap(A_i+G_i) & (Q=K_i).
    \end{cases}
\]
Indeed $X_j\perp X_i$, and projecting $X_j$ off $T_i$ gives $G_i$.
For $D\ne r$, $W_r\cap D^\perp=0$ by part~3 of
Lemma~\ref{lem:finite-positions}. For $D=r$ intersect the two sums
with $p_i+p_j$ by part~2. The first gives $p_i$ because
$X_j\cap p_j=0$. In the second, $a+(I-p_i)x_j\in p_i+p_j$ with
$a\in A_i$ forces first $x_j\in p_j$, then $a\in A_i\cap p_i$.
Both are zero. Thus only the pair $X_i,r$ has a common neighbour,
namely $p_i$.

\phead{The point $p_i$}
The pair $p_i,r$ is collinear. Otherwise take the scalar values
$D=1,r=0$ and replace $n$ by $(I-r)n$ for the addition to $p_i$.
The first-order term can be any $h\in r^\perp\cap X_i^\perp$,
since $X_i$ stays fixed. As $X_i$ is finite dimensional, $r+X_i$
is closed. The obstruction is
\[
        D^\perp\cap(r+X_i)=D^\perp\cap r ,
\]
because $X_i\cap(r+D^\perp)=0$. The old embedding gives $r$ if
$D$ is collinear with $r$ and zero otherwise. This is exactly the
prescription in \eqref{lines}.

\subsection{Joins determined by the complementary spaces}

For a point of \eqref{large} paired with an old point or another
point of \eqref{large}, the initial position already suffices. We
compute the intersection of the two orthogonal complements. The
list gives all pairs of distinct noncollinear points with a common
neighbour, up to order and exchange of branches.
\[
\begin{array}{lll}
 \text{pair}&\text{condition}&\text{intersection}\\ \hline
 u_i,D & D=r & p_i\\
 l_i,D & D\text{ collinear with }r & r\\
 u_i,u_k & A_i=A_k & A_i\\
 M_r,u_k & k=i\text{ or }j & X_k\\
 l_i,u_k & k=i & p_i\\
 l_i,l_k & k=j & r
\end{array}
\]
Here $D$ is old and $i,j$ are the branches of $r$.

For $u_i,D$ and $M_r,D$ use $W\cap D^\perp$ and \eqref{coords}.
At $D=r$ we have
\[
 T_i\cap(p_i+p_j)=p_i,\qquad
 (X_i+X_j)\cap(p_i+p_j)=0
\]
by $T_i\cap T_j=0$ and orthogonality within each branch.
At another leaf the two $p$ spaces have independent coordinates
in that leaf's own $K$ summands. For $l_i,D$ with
$D\ne r$ the relation $p_i\cap(r+D^\perp)=0$ leaves $r\cap D^\perp$.
The excluded pair $l_i,r$ lies on a line.

For two $u$ points the intersection $T_i\cap T_k$ consists exactly
of the shared anchor if there is one. For $M_r$ against $u_k$ or
another $M_s$, the separate $K$ coordinates of the $X$ spaces leave
only $X_k$ when $k$ belongs to $r$. Against $u_k$ or $M_s$ the
complement $r+p_i$ of $l_i$ contributes only through $p_i$, since
$W\cap r=0$. This gives $p_i$ for $u_i$ alone. Finally
$(r+p_i)\cap(r+p_j)=r$ by directness in $r^\perp$. At different
leaves $r,s$, part~3 of Lemma~\ref{lem:finite-positions} reduces
the intersection to $r\cap s=0$. The table therefore agrees with
the common neighbours in \eqref{lines}.

\subsection{Two branch points}

For $Q_i\in\{p_i,X_i,K_i\}$ we use the following two ways of
enlarging the branch while fixing its anchor. In each row adjoin
$n+\delta h$ to the indicated space, for any $h\perp N_i$.
\[
\begin{array}{ccll}
 \text{choice}&\text{space enlarged}&N_i&\text{possible }Q_i\\ \hline
 P &p_i&T_i+r&p_i,\ K_i\\
 X &X_i&T_i+X_j&X_i,\ K_i
\end{array}
\]
For $P$ use $(I-r)n$ in place of $n$. Both choices respect the
lines and add the same direction to $K_i$ as to the enlarged space,
since it is perpendicular to $T_i$. The spaces $N_i$ are closed.
On distinct branches we can make both additions simultaneously
provided we avoid two $X$ choices at opposite branches of one leaf.
This is the only case in which the two additions would have to be
orthogonal to one another.

For $Q_i,Q_k$ at distinct branches, subtraction reduces the question
to computing
\begin{equation}\label{directions}
                 Q_i^\perp\cap Q_k^\perp\cap N_i\cap N_k .
\end{equation}
We need just one choice for each pair.

\phead{Different leaves}
Use $X$ for a $K$ point. In $N_i\cap N_k$ all leaf terms vanish.
Indeed the difference of the finite parts belongs to
$(W_r+W_s)\cap(r+s)=0$, and $r\cap s=0$. An opposite $X_j$
has an injective $K_j$ coordinate absent from the other side, so it
also drops out. We are left with $T_i\cap T_k$, either zero or the
shared anchor. By injectivity of the anchor projections, the latter
survives in \eqref{directions} precisely for two $K$ points.

\phead{Opposite branches of one leaf}
For $p_i,p_j$ take $P,P$. Then $N_i\cap N_j=r$, which survives.
The pair $X_i,X_j$ is collinear. For every other pair we can use
$P,X$ in some order, including for $K_i,K_j$. With $P$ at $i$,
\[
                (T_i+r)\cap(T_j+X_i)=X_i
\]
by $W\cap r=0$ and $T_i\cap T_j=0$. Intersecting with $Q_i^\perp$
leaves $X_i$ for $p_i$ and zero for $K_i$, since $X_i\cap A_i=0$.
At $j$ the space $X_i$ is perpendicular to $X_j$ and meets
$K_j^\perp$ trivially. Indeed $X_j+K_j=T_j$ and
$X_i\cap T_j^\perp=0$. Thus the only surviving case for this
ordering is $p_i,X_j$ with common neighbour $X_i$.

\phead{One branch}
The pair $p_i,X_i$ lies on a line. Each of these points spans $T_i$
with $K_i$, giving the prescribed complement of $u_i$.

\subsection{A branch point and a complementary point}

Let $Z$ be a point of \eqref{large} noncollinear with $Q_i$.
Choose the addition at $i$ to keep $Z^\perp$ fixed. For $Z=l_k$
also require scalar value zero at the leaf of $k$. This requires
at most two zeros, even for choice $P$. Since $n\perp W$, in all
cases $P_Zn=n+o(\delta)$. The intersection to compute is now
\[
                      Q_i^\perp\cap N_i\cap Z^\perp .
\]

\phead{The point $u_k$}
All three possible $Q_i$ are collinear with $u_i$, so $k\ne i$.
Use $P$ for $p_i$ and $X$ for $X_i$. For $K_i$ use $P$ when
$k=j$ and $X$ otherwise. At $k=j$ the intersection $N_i\cap T_j$
is zero for $P$ and $X_j$ for $X$. The latter occurs only for
$Q_i=X_i$, perpendicular to $X_j$. At a different leaf, $W\cap r=0$
and the separate $K$ coordinates leave just $T_i\cap T_k$.
A shared anchor survives precisely for $Q_i=K_i$.

\phead{The point $M_s$}
For $s=r$ the two noncollinear cases are $p_i,K_i$. Use $P$ to
leave $X_i+X_j$ fixed. Then $N_i\cap(X_i+X_j)=X_i$, which survives
only for $p_i$. For $s\ne r$ either allowed choice gives zero by
$W\cap r=0$ and the separate $K$ coordinates.

\phead{The point $l_k$}
Write $s$ for the leaf of $k$. For $X_i,K_i$ use $X$. Since
$N_i\subseteq W$, its intersection with $s+p_k$ reduces to its
intersection with $p_k$. This is $p_i$ when $k=i$, and is zero
otherwise, using $X_j\cap p_j=0$ when $k=j$. The space $p_i$
survives only for $X_i$. For $p_i$ we have $k\ne i$ by
noncollinearity. Use $P$. At $k=j$ the intersection
$(T_i+r)\cap(r+p_j)$ is $r$, perpendicular to $p_i$. At a
different leaf it is zero by independence modulo $r+s$ and
$r\cap s=0$. These are exactly the common neighbours prescribed
by \eqref{lines}.

\subsection{One anchor and a new point}

Fix $A$, ordering every pair of branches so that $A_i=A$ and
$A_j=B$. This time we adjoin $n+\delta h$ to $A$. At each branch
$i$ on its side we can choose $P$ or $X$. The condition on $h$ is
\[
               h\in T_i+N_i^\perp=E_i^\perp,\qquad
               E_i=T_i^\perp\cap N_i .
\]
In fact, write $h=w_i+g_i$ with $w_i\in T_i$, $g_i\perp N_i$,
and adjoin $n+\delta g_i$ at $i$. The difference $\delta w_i$
lies in $T_i$, giving exact containment of the new anchor. The
sum defining the allowed space is closed since $T_i$ is finite
dimensional. For the two choices we have
\[
  E_i=\begin{cases}
     (I-P_{T_i})rH\subseteq r+T_i & (P),\\
     G_i=(I-p_i)X_jH & (X).
  \end{cases}
\]
We use $P$ at most once on this side. Whenever $P$ is used at the
specified leaf $r$ on either side, take the same leading vector
$(I-r)n$ throughout, including at the anchor. Thus all required
containments hold exactly. The allowed space for $h$ is
$(\sum_iE_i)^\perp$. The sum is closed, since at most one of the
closed summands is infinite dimensional.

At the leaf $r$ of the point paired with $A$, use $X$ at all other
branches on the $A$ side and write $G_-=\sum_{k\ne i,\ A_k=A}G_k$.
The influence of these other branches is limited by
\begin{equation}\label{gminus}
                       G_-\cap(r+T_i+T_j)=0 .
\end{equation}
Indeed the $r$ term vanishes by $W\cap r=0$, and each term of
$G_-$ has its own injective coordinate at the opposite $K$ space.

\phead{The same side}
For $p_i$ use $P$ and for $X_i$ use $X$. Fix the vector $h_0$
in a single test \eqref{disttest} and put $w=P_{T_i}h_0$. Choose
$g\in N_i^\perp$ with $g+w\perp G_-$. This is possible because
$G_-$ is finite dimensional and disjoint from $N_i$ by
\eqref{gminus}, so $P_{G_-}$ maps $N_i^\perp$ onto $G_-$. In other
words, prescribe $P_{G_-}g=-P_{G_-}w$. Set $h=w+g$ and $g_i=g$.
These are coupled choices. Since we use exactly the same leading
vector on both sides, the difference is $\delta w$. Thus the
new algebraic sum contains this particular $w$. With $h_0$ among
the probes, the new target satisfies
\[
          (I-P_{u_i'})h_0\longrightarrow (I-P_{u_i})h_0=w.
\]
This proves the test with common neighbour $u_i$. The extension
may depend on $h_0$.
Both $K_i$ and $u_i$ are collinear with $A$.

\phead{The opposite side}
For $X_j$ or $K_j$ use $P$ at $i$ and $X$ at $j$. For $p_j$ use
$X$ at $i$ and $P$ at $j$. Since the first-order terms at $j$ fill
$N_j^\perp$, it suffices to show
\[
                         (G_-+E_i)\cap N_j=0 .
\]
By \eqref{gminus} the left side is $E_i\cap N_j$. For the first
choice this is
\[
       T_i^\perp\cap(T_i+r)\cap(T_j+X_i)=T_i^\perp\cap X_i=0 .
\]
For the second it is
\[
       T_i^\perp\cap(T_i+X_j)\cap(T_j+r)=T_i^\perp\cap X_j=0
\]
by \eqref{trans}. The differences therefore span densely in $H$.

\phead{The remaining points}
For $Z=u_j,l_i,l_j$ use $X$ throughout, requiring scalar value zero
at $r$ in the two $l$ cases. These choices fix $Z$ and give
$P_Zn=n+o(\delta)$. By \eqref{gminus} it suffices to intersect
$G_i$ with $Z^\perp$. If $(I-p_i)x_j\in T_j$ for $x_j\in X_j$,
then $p_i x_j\in T_i\cap T_j=0$. Injectivity of $p_i$ on $X_j$
gives $x_j=0$. For $r+p_i$ and $r+p_j$ first drop $r$ by
$W\cap r=0$. Membership of $(I-p_i)x_j$ in $p_i+p_j$ forces
$x_j\in p_j$, again giving zero.

Finally, for $M_r$ use $P$ at $i$ to keep $X_i+X_j$ fixed. By
\eqref{gminus} and the directness of $T_i+T_j$,
\[
 (G_-+E_i)\cap(X_i+X_j)
       =T_i^\perp\cap(T_i+r)\cap(X_i+X_j)
       =T_i^\perp\cap X_i=0 .
\]
The leading vector is perpendicular to $X_i+X_j$, so subtraction
again gives the test. Exchanging $A$ and $B$ exhausts the pairs.

\subsection{The strong embedding theorem}

The estimates of Section~\ref{sec:gram} have been used for just one
pair. We record precisely what the rest of the proof gives without
any assumption on the source.

\begin{prop}\label{p:one-join}
For every $\mathcal S$ there is a weak embedding of $L(G)$ on
$\ell^2(\NN)$ that reflects order and preserves all binary joins and
meets except possibly $A\vee B$ and $A^\perp\wedge B^\perp$. If
$\mathcal S$ has a solution, one can satisfy these two requirements
as well.
\end{prop}
\begin{proof}
Fix the embedding of $O$ in Section~\ref{sec:fixed}, using its first
property in all cases and imposing the second when a solution exists.
Let $\mathcal X$ be the strong closure of the finite extensions of this
one embedding. It is a nonempty complete metric space by
Section~\ref{s:open}. All old pairs retain their joins.

In any nonempty relatively open set of $\mathcal X$ we can start
with a finite extension, then apply Lemma~\ref{lem:finite-positions}
while remaining in that set. Nonvanishing is dense by
Section~\ref{sec:fixed}. For any new noncollinear pair other than
$A,B$, the calculations from Section~\ref{s:subtraction} onwards give
each test \eqref{disttest} in the same open set. They use only the
first property. The extension produced for a test need not be in
general position, since we start afresh for the next test.
Baire's theorem now gives all the retained joins simultaneously.
The anchors are at distance five, so the assertion with one omitted
pair follows from Lemma~\ref{l:joins}.

When the second property is available, Section~\ref{s:anchors} gives
density of every test for $A,B$ in the very same $\mathcal X$.
Include these tests in the countable intersection. Lemma~\ref{l:joins}
then gives a strong embedding.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
From $\mathcal S$ construct $G_0$, $O$ and $G$, and compute the table
of $L(G)$ by Section~\ref{s:join}. No point is marked in the output.
The incidence and lattice assertions follow from the construction
and \eqref{eq:pent-order}. Proposition~\ref{p:separate} gives a
separating family of scalar models. The associated diagonal projections
are unit separated since distinct elements differ on some coordinate.

Theorem~\ref{thm:holder} applies to a strong embedding on any Hilbert
space. Together with Proposition~\ref{p:one-join} it gives
\[
 \begin{aligned}
    \mathcal S\text{ has a solution}
    &\ \Longleftrightarrow\ L(G)\text{ embeds strongly in some }\CL(H)\\
    &\ \Longleftrightarrow\ L(G)\text{ embeds strongly in }\CL(\ell^2(\NN)).
 \end{aligned}
\]
Take $\mathcal S_3$ to consist of the output tables and their isomorphic
copies. The bounded search of Corollary~\ref{c:spectral} still works,
since the passage from $G_0$ to $G$ only adds points. It decides
membership and returns a source list and an isomorphism for any member.
Transporting $A,B$ along this isomorphism selects a pair with the
asserted properties. Canonicity of the choice is unnecessary.
Proposition~\ref{source} gives the upper bound on $\mathcal S_3$ and
the forward construction gives the matching hardness.
\end{proof}

\begin{cor}[The least height]\label{minimum}
Three is the least height at which strong Hilbert embeddability of
finite OMLs is undecidable. Every positive instance on $\mathcal S_3$
requires infinite dimension.
\end{cor}
\begin{proof}
Every lattice of height at most two is modular, since in the
modular law $x\le z$ forces $x=0$, $x=z$ or $z=1$. Apply
Proposition~\ref{p:modular}. For $\mathcal S_3$,
Theorem~\ref{thm:holder} forces a dense proper sum, impossible in
finite dimension.
\end{proof}

\phead{Testing the exceptional join}
The anchors meet in zero in every strong embedding. Yet the following
test for existence asks for a representation in which their intersection
contains a unit vector. Changing representations turns the density
of $A+B$ into a condition on two first moments.

\begin{cor}\label{c:contact}
For a table in $\mathcal S_3$ and the pair $A,B$ selected above, the
following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The table embeds strongly.
\item Some projection model has $\|P_AP_B\|=1$.
\item For each $r\ge2$ there is an order-$r$ moment functional for
\eqref{eq:model} with $m(p_A)=m(p_B)=1$.
\item Some unit-separated weak embedding has
$\ran P_A\cap\ran P_B\ne0$.
\end{enumerate}
\end{cor}
\begin{proof}
Theorem~\ref{thm:holder} gives \textup{(ii)} from \textup{(i)}.
Under \textup{(ii)}, $\|P_BP_A\|=\|P_AP_B\|=1$. Choose unit
vectors $a_n\in A$ with
$\|P_Ba_n\|\to1$. At any fixed order take a convergent subsequence
of the real parts of their vector moments. The limit has both
specified first moments equal to one, giving \textup{(iii)}.

Apply the diagonal limit and cyclic construction of
Proposition~\ref{p:moment} to \textup{(iii)}. Equation~\eqref{eq:split}
gives $\|(1-p_A)1\|_m=\|(1-p_B)1\|_m=0$ in the limit. The cyclic
unit vector belongs to both ranges. Taking the direct sum with the
separating diagonal model gives \textup{(iv)}. Finally, for any
common unit vector take $a=b$ in \eqref{eq:holder}. All $s_i$
kill this vector. Proposition~\ref{kernel} gives a solution, so
Proposition~\ref{p:one-join} gives a strong embedding in a different
representation.
\end{proof}

The limiting cyclic vector sees no difference between $P_A$ and
$P_B$. In \textup{(iv)} it is the diagonal summand that separates
the two projections.

\begin{cor}\label{c:angle}
For each negative instance in $\mathcal S_3$ there is a constant
$\rho<1$ such that $\|P_AP_B\|\le\rho$ in every projection model.
In any weak embedding preserving all binary joins and meets except
possibly $A\vee B$ and $A^\perp\wedge B^\perp$, the algebraic sum
$A+B$ is closed and has infinite codimension.
\end{cor}
\begin{proof}
Some order fails the test in Corollary~\ref{c:contact}\textup{(iii)}.
At that order maximize $m(p_B)$ subject to $m(p_A)=1$ and the
ordinary moment conditions. The feasible set is nonempty by the
scalar models and compact by \eqref{eq:split}. Its maximum is
$\rho^2<1$. Testing on each unit vector of $A$ in any model gives
$\|P_BP_A\|\le\rho$, hence also $\|P_AP_B\|\le\rho$. The lower bound for
$\|u+v\|^2$ in the proof of
Theorem~\ref{thm:holder} makes $A+B$ closed.

Now fix a weak embedding as in the statement and a branch
on the $A$ side. We have
\[
        B\cap(A\oplus K_i)=0,\qquad B\vee K_i=H.
\]
The first identity follows from \eqref{eq:pent-order}, and the second
from $\dist(B,K_i)\ge\dist(B,A)-1=4$ in the diagram, since
$K_i$ is adjacent to $A$. Thus the sum of $A,B,K_i$ is algebraically
direct. If $K_i$ were finite
dimensional, $B+K_i$ would be closed and hence all of $H$, impossible
since $A\ne0$. Projection onto $(A+B)^\perp$ is injective on the
infinite-dimensional $K_i$, proving the claim.
\end{proof}

No computable function of the table size bounds the first failing
order in Corollary~\ref{c:contact}. Such a bound would give a
decision procedure by real quantifier elimination, contrary to
Theorem~\ref{main}. In Section~\ref{sec:signs} we obtain a related
obstruction for the ordinary model problem, without prescribing
either first moment.

\begin{cor}\label{c:horn}
It is undecidable whether a quasi-identity in the bounded ortholattice
language holds in $\CL(H)$ for every complex Hilbert space $H$, even
when the antecedent is the full table of a finite simple OML of
height three and the
conclusion is $0=1$. On antecedents from $\mathcal S_3$ validity is
$\RE$-complete.
\end{cor}
\begin{proof}
Take a variable for every element and assert all operation equations,
including those for the bounds. Failure of the implication in a
nontrivial Hilbert lattice is precisely the existence of a bounded
ortholattice homomorphism into it. On $\mathcal S_3$ any such
homomorphism is injective by Lemma~\ref{l:simple}. Thus validity on
this class is the complement of the problem in Theorem~\ref{main}.
\end{proof}

\section{From binary equations to signed triangles}\label{s:disk}

On $\mathcal S_3$ scalar assignments separate every pair of elements.
To make weak embeddability undecidable we need a different property.
A solution of the projection equations must furnish enough freedom to
distinguish the elements, and the existence of even one model must
recover the input equations. We will also use this second property
to study the limits of finite tests.

Both constructions start with the same way of putting equations on
a graph. Three commuting symmetries of prescribed product $\pm I$
have at most four joint outcomes. We can use the three edges of a
triangle as a line of a height-three diagram if we exclude one of
the outcomes. Alternatively we can take all four outcomes as atoms.
We first arrange the triangles so that both interpretations are
possible.

Let $K$ be a finite simple graph. We shall use the condition
\begin{equation}\label{eq:graph}
  K\text{ contains neither a four-clique nor an induced four-cycle}.
\end{equation}
Write $\Edges$ for its edges and $\Faces$ for \emph{all} its triangles,
which we call faces. For the triangle system we require at least one face
and require every edge to lie in a face. Write $\Edges(F)$ for the three
edges of $F$. A signing $\sigma\colon\Faces\to\{1,-1\}$ assigns to each
face the equation
\[
          \prod_{e\in\Edges(F)} A_e=\sigma_F I
\]
on edge symmetries $A_e$ that commute within the face. We refer to a
face by its vertices or by its edges, as appropriate.

\begin{prop}[Reduction to triangles]\label{p:tri}
For each integer $h\ge5$ one can construct from a binary system $S$ a
signed graph $K_h(S)$ satisfying \eqref{eq:graph}. On each nonzero
Hilbert space its triangle system is solvable if and only if $S$ is.
Every edge lies in two or three faces, and each face has at most one
edge lying in three faces. There are two vertex-disjoint faces.
\end{prop}

\subsection{A disk with prescribed boundary product}

The product of symmetries along a walk is taken in traversal order.
Reversing the walk inverts this product. We shall prescribe a product
along a closed walk by filling it with triangles. Two features of the
filling matter. It must introduce no unlisted triangles, and its
equations must imply the boundary equation even when the boundary
operators fail to commute.

Let $u_0,\ldots,u_{N-1}$ be the vertices of a closed walk of length $N\ge5$, with
indices read modulo $N$. Attach a cycle of $N$ fresh vertices $v_i$,
then a second such cycle $w_i$. For each successive pair of layers
$(a,b)=(u,v),(v,w)$ insert the two triangles
\begin{equation}\label{eq:ring}
   (a_i,a_{i+1},b_i),\qquad (a_{i+1},b_{i+1},b_i)
\end{equation}
for every $i$. Finally cone off the inner cycle by adding a new vertex
$c$ and the triangles $(w_i,w_{i+1},c)$. We call this a disk, referring
to its shape before identifications on the boundary. With $q\ge2$
successive rings the same construction gives $(2q+1)N$ triangles.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
                    line join=round,line cap=round]
\foreach \i in {0,...,7}{
  \coordinate (u\i) at (90-45*\i:2.00);
  \coordinate (v\i) at (90-45*\i-22.5:1.32);
  \coordinate (w\i) at (90-45*\i-45:.66);
}
\fill[black!22] (u0)--(u1)--(v0)--cycle;
\fill[black!9] (u1)--(v1)--(v0)--cycle;
\foreach \i in {0,...,7}{
  \pgfmathtruncatemacro{\j}{mod(\i+1,8)}
  \draw[black!65] (u\i)--(v\i)--(u\j) (v\i)--(v\j)
      (v\i)--(w\i)--(v\j) (w\i)--(w\j) (w\i)--(0,0);
  \draw[thick] (u\i)--(u\j);
}
\draw[thick] (u0)--(v0)--(v1)--(u1)--(v0);
\foreach \i in {0,...,7}{
  \foreach \k in {u,v,w}{\fill (\k\i) circle (1.15pt);}
}
\fill (0,0) circle (1.2pt);
\node[above] at (u0) {$u_0$};
\node[above right] at (u1) {$u_1$};
\begin{scope}[xshift=3.85cm,yshift=-1.05cm]
  \coordinate (a) at (0,2.35);
  \coordinate (b) at (3.4,2.35);
  \coordinate (d) at (1.35,0);
  \coordinate (e) at (4.75,0);
  \fill[black!22] (a)--(b)--(d)--cycle;
  \fill[black!9] (b)--(e)--(d)--cycle;
  \draw[thick] (a)--node[above] {$E_i$} (b)
      --node[right] {$R_{i+1}$} (e)
      --node[below] {$F_i$} (d)
      --node[left] {$R_i$} (a);
  \draw[thick] (d)--node[fill=white,inner sep=1.5pt] {$D_i$} (b);
  \node at (1.49,1.64) {$s_i$};
  \node at (3.28,.70) {$t_i$};
  \node[above left] at (a) {$a_i$};
  \node[above right] at (b) {$a_{i+1}$};
  \node[below left] at (d) {$b_i$};
  \node[below right] at (e) {$b_{i+1}$};
  \foreach \v in {a,b,d,e}{\fill (\v) circle (1.4pt);}
\end{scope}
\end{tikzpicture}
\caption{A disk with two rings. In the shaded pair of triangles the
diagonal $D_i$ occurs twice. Eliminating it leaves a radial factor at
each end of the inner edge $F_i$.}\label{fig:disk}
\end{figure}

\begin{lem}\label{l:shape}
Suppose that the old graph satisfies \eqref{eq:graph}, that $N\ge5$,
that every four consecutive vertices of the walk are distinct and
that vertices two steps apart are nonadjacent. Attaching a disk with
at least two rings preserves \eqref{eq:graph}. The only new triangles
are those of the disk.
\end{lem}
\begin{proof}
Add a single ring $(b_i)$ to a walk $(a_i)$. The old neighbours of
$b_i$ are $a_i,a_{i+1}$, and $b_i,b_{i+1}$ have just one common old
neighbour, $a_{i+1}$. Since the new vertices induce an $N$-cycle,
this gives exactly the triangles in \eqref{eq:ring} and rules out a
new four-clique.

In an induced square no new vertex can have two old neighbours on
the square, since these would be joined by a chord. This excludes
one new vertex and two opposite new vertices. With two consecutive
new vertices $b_i,b_{i+1}$, avoiding chords forces the remaining
vertices to be $a_i,a_{i+2}$, which are nonadjacent. With three new
vertices, the ends of $b_ib_{i+1}b_{i+2}$ would have a common old
neighbour, contrary to the distinctness of $a_i,\ldots,a_{i+3}$.
The ring itself contains no square. Each new ring satisfies the walk
hypotheses for the next step.

The cone adds only the listed triangles and no four-clique. An induced
square through $c$ would require a vertex off the last ring, other
than $c$, adjacent to two nonconsecutive vertices of that ring.
Only vertices of the preceding ring can meet it, and each meets just
two consecutive vertices. Here we use the second ring. A repeated
vertex on the original walk could meet the first ring in several
different places.
\end{proof}

\phead{Transport through a ring}
In Figure~\ref{fig:disk} let $E_i,F_i$ denote the operators on
$a_i a_{i+1},b_i b_{i+1}$ and $R_i,D_i$ those on $a_i b_i,a_{i+1}b_i$.
Writing $s_i,t_i$ for the signs of the triangles in \eqref{eq:ring},
in that order, we obtain
\[
     E_i=s_i R_iD_i,\qquad D_i=t_i F_iR_{i+1}.
\]
In the product of successive $E_i$'s the adjacent copies of $R_{i+1}$
cancel. Thus
\begin{equation}\label{eq:tel}
 E_0\cdots E_{N-1}
  =\left(\prod_i s_it_i\right)R_0(F_0\cdots F_{N-1})R_0 .
\end{equation}
This calculation never interchanges operators from different faces.
At the cone, if the spokes carry $Q_i$ and the signs are $\rho_i$,
the inner edges carry $\rho_iQ_iQ_{i+1}$. Their product in cyclic
order is $(\prod_i\rho_i)I$. Moving outwards by \eqref{eq:tel} gives
the product of all the face signs times $I$ on the boundary.

For the converse we need only the case of commuting boundary
symmetries with this prescribed product. Join two triangles of the
disk in a dual graph when they share an internal edge. This graph
is connected, since successive triangles of each strip are joined,
successive strips meet along a ring, and the innermost strip meets
the cone. Choose a spanning tree and put $I$ on the internal edges
outside the tree. Remove leaves one at a time. The last unknown
edge of a leaf receives the face sign times the two known values.
All assignments stay in the abelian group generated by the boundary
symmetries and $-I$. Each internal edge occurs twice, so multiplying
all face equations shows that the last equation holds as well.

\subsection{Occurrence cycles}

\begin{proof}[Proof of Proposition~\ref{p:tri}]
We first encode $S$ by signed words evaluated on arbitrary unitaries.
Use the positive word $xx$ for each variable and the positive word
$xyxy$ for each unordered pair of distinct variables in a common row.
For every row list its variables in a fixed order and give the word
the sign of the row. The square words make the unitaries symmetries.
For symmetries the condition $UVUV=I$ says that $UV=(UV)^{-1}=VU$.
The row products now have exactly the meaning of \eqref{eq:lcs}.

A variable may occur many times, whereas we want at most three
faces on any edge. Give each \emph{occurrence} its own oriented
$h$-cycle. All cycles have the same base vertex and are otherwise
disjoint. Replace a word by the based walk that traverses the cycles
of its successive letters. If the occurrences of a variable use
cycles $C_1,\ldots,C_t$, add the positive walks
\[
                    C_jC_{j+1}^{-1}\qquad(1\le j<t).
\]
Here the inverse traverses a cycle backwards. Since $t\ge2$, each
cycle occurs in one word and in one or two of the additional walks.

The bouquet has no triangles or squares. No walk reverses immediately,
and successive visits to any repeated vertex are at least $h$ steps
apart, including across the cyclic seam. Thus the walk hypotheses of
Lemma~\ref{l:shape} hold. Attach a two-ring disk to each walk. These
attachments add no edges between old vertices, so the lemma applies
successively. Give one face of each disk the prescribed sign of the
walk and all its other faces sign $+1$.

A boundary edge now lies in two or three faces and an internal edge
in two. No triangle uses two boundary edges. A triangle containing
a boundary edge and any cone triangle of the same disk have disjoint
vertex sets.

In a solution the product around each walk is its prescribed sign
times $I$, by \eqref{eq:tel} and the cone calculation. The additional
walks identify the products around all occurrence cycles of a given
variable. Those products therefore solve the signed word equations
and hence $S$. Conversely, given a solution $(U_x)$ of $S$, place
$U_x$ on one edge of each cycle for $x$ and $I$ on its other edges.
The boundary operators of any one disk commute and have the required
product. The dual tree construction fills the disks independently on
the original Hilbert space.
\end{proof}

We fix all choices in the construction by effective orderings.
The proof gives two further facts. In the solution built from $S$,
the three operators of each face are signed words in the variables
of a single row, or in one variable. Also, one can increase the
number of rings in any disk without changing the equivalence or the
incidence bounds.

\subsection{What can be prescribed on two faces?}

Call distinct faces \emph{adjacent} if they share an edge. A
\emph{bridge} between distinct nonadjacent faces is a face adjacent
to both. The same short-cycle exclusions that control the possible
bridges also allow us to extend certain operator assignments. We
shall use this extension for auxiliary systems with all signs positive,
called \emph{homogeneous} systems.

\begin{lem}\label{l:local}
Suppose $K$ satisfies \eqref{eq:graph}.
\begin{enumerate}
\item Any family of at least two distinct pairwise adjacent faces
shares an edge.
\item Distinct nonadjacent faces $F,G$ have at most one bridge.
If a bridge exists, $F,G$ meet in a vertex $v$. The bridge shares
edges $x$ with $F$ and $y$ with $G$, both incident to $v$.
\item Prescribe a commuting triple of symmetries with product $I$
on each of one or two faces. For adjacent faces require agreement on
their shared edge. In the bridge case require commutation of the
operators on $x,y$. The assignment extends to a homogeneous solution
on $K$ by fixed words in the prescribed operators, allowing the
empty word.
\end{enumerate}
\end{lem}
\begin{proof}
For faces $abc,abd$, a third face adjacent to both and omitting
$ab$ would require the edge $cd$, giving a four-clique. This proves
the first assertion. Two edges of a bridge meet, so nonadjacent
faces admitting a bridge have the form $vab,vcd$. A bridge amounts
to a cross edge between $\{a,b\}$ and $\{c,d\}$. Two cross edges
with a common endpoint give a four-clique with $v$, and two disjoint
cross edges with no others give an induced square.

For the extension, assign symmetries $B_i$ to vertices so that
neighbours commute. The edge values $B_iB_j$ then solve every
homogeneous face equation. To realize a prescribed triple, choose a
base vertex of its face, put $I$ there and put the two prescribed
edge values from the base at the other vertices. Their product is
the prescribed third value.

For adjacent faces take the same endpoint of the common edge as base
in both. Agreement gives a consistent assignment, and the two tips
are nonadjacent. If the faces have just one common vertex, use it
as base. The only possible cross edge then requires precisely the
commutation in the bridge case.

For disjoint faces $F,G$, consider the neighbourhoods in $G$ of
the three vertices of $F$. They are nested by inclusion, since two
incomparable neighbourhoods would give an induced square using one
edge of each face. No two have two common members, by exclusion of
four-cliques. Take a vertex with largest neighbourhood as base in
$F$. The other two neighbourhoods together have size at most one.
Choose that one neighbour as base in $G$ if it exists, and choose
any base there otherwise. Every cross edge now meets a base vertex.
Putting $I$ at unused vertices completes the construction. Each
edge value uses at most two prescribed factors.
\end{proof}

\section{Weak embeddings at height three}\label{sec:three}

A partition of the identity into three projections $P_x,P_y,P_z$
gives three commuting symmetries $U_x=2P_x-I$, $U_y=2P_y-I$,
$U_z=2P_z-I$ with product $I$. What is lost in passing to the
product equation? Of the four possible joint sign patterns,
\[
 (+,-,-),\qquad (-,+,-),\qquad (-,-,+),\qquad (+,+,+),
\]
the first three give partitions. On the last joint eigenspace
all three projections are the identity. The disks of
Section~\ref{s:disk} can impose the product equation. To exclude
the fourth pattern we shall impose further equations on closed
walks in a fixed finite graph.
Throughout this section $S$ denotes a list of triples as in
\eqref{eq:triple}. We use the lattice construction of
Section~\ref{s:join}. Only its orthogonal sums enter the following
equivalence.

\begin{prop}\label{p:heightthree}
From $S$ one can compute a system of points and three-point lines
with connected incidence graph of girth at least ten, and the full
table of its height-three OML $T(S)$. The following are equivalent.
\begin{enumerate}
\item The system $S$ has a solution.
\item The lattice $T(S)$ has a model.
\item The lattice $T(S)$ has a unit-separated weak embedding.
\end{enumerate}
The equivalences persist when the target in each assertion is
required to have some finite positive dimension. The class of
output tables up to isomorphism is decidable.
\end{prop}

\subsection{A graph with no common fixed vector for closed walks}

We shall take the points to be edges of a graph and the lines to
be its triangles. Two properties of an auxiliary graph will serve
different purposes. A bound on the size of a cut will rule out the
unwanted joint eigenspace. Three orders of the vertices will later
allow us to vary the projections without changing the products
around closed walks.

\begin{lem}\label{l:h3core}
There is a finite connected simple graph $G$ with at least one edge
and a partition of its edges into designated triangles such that
\begin{enumerate}
\item the incidence graph of vertices and designated triangles has
girth at least ten, and every triangle node lies on a cycle,
\item every cut of $G$ contains fewer than $3|E(G)|/5$ edges,
\item three linear orders of $V(G)$ select three different middle
vertices on each designated triangle.
\end{enumerate}
\end{lem}
\begin{proof}
The seven lines of the Fano plane provide the orders. Each row of
the table gives an order from first to last and the middle vertex
of each line in that order.
\[
\begin{array}{c|ccccccc}
 &012&034&056&135&146&236&245\\ \hline
 3210645&1&0&6&1&6&2&4\\
 6345021&2&4&5&5&4&3&5\\
 4136025&0&3&0&3&1&6&2
\end{array}
\]
Replace each type $0,\ldots,6$ by $n$ vertices, consecutive in
each order. Independently sample $Dn$ triangles, counting
multiplicity. Each sample chooses a uniform line and an independent
uniform vertex of each of its three types. The middle vertices
retain the property in the table.

Fix a cut of the $7n$ vertices. To compute the expected fraction
of crossing edges in one sample, first choose one independent
uniform representative of every type. The seven lines on these
representatives partition the edges of $K_7$, of which at most
$12$ cross the cut. Averaging over lines and representatives gives
an upper bound of $12/21=4/7$. By Hoeffding's inequality and a
union bound, the probability that some cut has sample mean greater
than $0.59$ is at most
\[
 2^{7n}\exp\bigl(-2(0.59-4/7)^2Dn\bigr).
\]
Fix a positive integer $D$ large enough that this tends to zero.

For $2\le r\le4$ the expected number of incidence cycles of length
$2r$ is at most
\[
 (7n)^r(Dn)^r\left(\frac{1}{7n^2}\right)^r.
\]
Indeed, specify the $r$ vertices and $r$ distinct triangle
occurrences in cyclic order. Each occurrence must contain a
prescribed pair, an event of probability at most $1/(7n^2)$.
The total expectation is bounded independently of $n$. By Markov's
inequality we can therefore arrange the cut bound and at most
$\sqrt n$ short cycles simultaneously. Delete one triangle per
remaining short cycle. No two surviving triangles share an edge,
and the fraction of edges in any cut is at most
\[
 \frac{0.59Dn}{Dn-\sqrt n}<\frac35
\]
for large $n$. Some connected component with edges has the same
strict bound, since cuts on different components can be combined.

If a triangle node lies on no incidence cycle, deleting its three
graph edges separates its vertices into three components. Choose
maximum cuts of the components and reverse their sides independently
to cut two edges of the deleted triangle. Since $2/3>3/5$, some
component with edges must still have maximum cut fraction below
$3/5$. Pass to that component and repeat. Each step removes a
triangle, so the procedure terminates. All properties in the lemma
are finite tests. Enumeration thus suffices to fix $G$ and its
orders once and for all.
\end{proof}

Assign a symmetry $A_{ij}=A_{ji}$ to every edge $ij$ of $G$.
We say that a triangle obeys the \emph{partition rule} if the
positive spectral projections of its three symmetries sum to $I$.
The transport of a walk is the ordered product of its edge
symmetries, written from left to right in traversal order.
Reversing a walk inverts its transport.

\begin{lem}\label{l:h3fixed}
If every designated triangle obeys the partition rule, then for
any root of $G$ the transports of all closed walks based there
have no common nonzero fixed vector.
\end{lem}
\begin{proof}
Suppose they fix a unit vector $\xi$. For a path from the root to
$i$ with transport $U$, put $\xi_i=U^{-1}\xi$. For another path
with transport $V$ we have $UV^{-1}\xi=\xi$, so $\xi_i$ is
well defined. Along an edge, $\xi_j=A_{ij}\xi_i$. On a designated
triangle $ijk$ the partition rule gives
\[
 A_{ij}A_{ik}=A_{jk},\qquad A_{ij}+A_{ik}+A_{jk}=-I .
\]
Taking the real inner product of the second identity applied to
$\xi_i$ with $\xi_i$ shows that the three pairwise real inner
products of $\xi_i,\xi_j,\xi_k$ sum to $-1$.

If $t_1,t_2,t_3\in[-1,1]$ sum to $-1$, then
\[
 \sum_{a=1}^3\arccos t_a\ge 3\arccos(-1/3).
\]
On the boundary the sum of the angles is $2\pi$. At an interior
minimum the multiplier equations give equal absolute values, and
the sum constraint then forces $t_1=t_2=t_3=-1/3$.

Choose a random hyperplane through the origin with uniform unit
normal in the finite-dimensional real span of the $\xi_i$.
The probability of separating two vectors is their angle divided
by $\pi$, by rotation invariance in their plane. The same formula
holds directly for collinear vectors. Thus on each designated
triangle, and hence on $G$, the expected fraction of edges cut is
at least $\arccos(-1/3)/\pi>3/5$. This contradicts
Lemma~\ref{l:h3core}.
\end{proof}

\subsection{Which closed walks to fill}

For each occurrence of a triple $(x,y,z)$ in $S$ take a copy of
$G$ and index its three orders by $x,y,z$. Label an edge by the
order in which it joins the two extremes of its designated
triangle. The three edges of each triangle receive different
labels. Identify the roots of the copies. At the common root attach
one oriented eleven-gon per symbol and one more for a fresh symbol
$Z$. All these graphs are disjoint away from the root.

Write a symbol also for one positive traversal of its polygon.
We will force the following based walks to have identity transport.
\begin{enumerate}
\item Include $x^2$ for each symbol of $S$, $xyxy$ for each
unordered pair of symbols occurring together, and $xyz$ for each
triple.
\item In the vertex--triangle incidence graph of each copy of $G$,
choose a spanning tree rooted at the common root. For every
non-tree edge form its fundamental based loop, using the tree
paths to and from the root. Cancel immediate reversals without
changing the basepoint. Replace each vertex--triangle--vertex step
by its edge in $G$. If the resulting walk $W$ has successive
labels $x_1,\ldots,x_m$, include the walk
\[
                  W x_m\cdots x_1 .
\]
\end{enumerate}
Finally append $Z$ to each listed walk and add $Z$ itself as a
separate walk. This leaves the desired equations unchanged once
the transport of $Z$ is $I$. Every boundary now traverses the
same spare polygon exactly once.

For each resulting boundary of length $N$, attach a disk with
$R=2N^2+5$ fresh rings as in \eqref{eq:ring} and a cone over its
last ring. The number of rings will allow us to prescribe one
local change at any depth. Call the graph before these attachments
the old graph.

\phead{The incidence graph of the output}
The only triangles of the old graph are the designated ones.
An additional triangle would use three distinct designated
triangles and give an incidence six-cycle. An induced square would
likewise give an eight-cycle. A four-clique would require two
designated triangles sharing an edge. Here a simple cycle that
meets a polygon lies entirely in that polygon.

Within $W$ consecutive edges come from different designated
triangles by reduction of the incidence loop. A shortcut over two
steps or a return in three would contradict the description of
the triangles. At a polygon junction, including the cyclic seam,
the length and positive orientation of the polygons imply the
same exclusions, even for consecutive traversals of one polygon.
Thus every four consecutive boundary vertices are distinct and
vertices two steps apart are nonadjacent. Lemma~\ref{l:shape}
applies successively, since no attachment adds an edge between
old vertices.

Take the edges of the enlarged graph as points and its triangles
as lines. Two distinct triangles share at most one edge, excluding
incidence four-cycles. By Lemma~\ref{l:local}(1), three pairwise
adjacent triangles have a common edge, excluding six-cycles.
In an eight-cycle opposite triangles could not be adjacent, by
the same argument. They would then have two bridges, contrary to
Lemma~\ref{l:local}(2).

All triangles of a disk are connected through shared edges, and
all disks meet the polygon $Z$. Every symbol polygon occurs in a
boundary. Every designated triangle also shares an edge with
a disk. Indeed, its incidence node lies on a cycle, and every
nonbridge edge lies on a fundamental cycle of the chosen tree.
For a tree edge this follows by taking a non-tree edge across the
cut it defines. The fundamental based loop retains that cycle
after reduction. Thus every point lies on a line and the incidence
graph is connected. The lattice construction above now gives
$T(S)$.

\phead{Recovering the input projections}
In a model of $T(S)$, put $A_e=2P_e-I$ at each edge. The partition
rule gives symmetry product $I$ on each triangle, so cancellation
on the cone and repeated application of \eqref{eq:tel} give
identity transport on every boundary. In particular $U_Z=I$,
where $U_x$ denotes polygon transport. The first family of walks
makes the $U_x$ involutions commuting within each triple and
having product $I$ there. The second gives
\[
               A(W)=U_{x_1}\cdots U_{x_m}
\]
for the transport of each fundamental walk.

A vector fixed by $U_x,U_y,U_z$ would therefore be fixed by
all these fundamental walks in the corresponding copy of $G$.
To pass from them to arbitrary closed walks, put the values
$I,A_{ij},A_{ik}$ on the three spokes from a triangle node to
$i,j,k$, respectively. A two-spoke path has the value of its
graph edge since $A_{ij}A_{ik}=A_{jk}$. Every based closed walk
in $G$ lifts to the incidence graph, where fundamental loops and
their inverses generate all based walks up to immediate reversals.
Lemma~\ref{l:h3fixed} excludes a common nonzero fixed vector.
This removes the $(+,+,+)$ eigenspace. The projections
$(I+U_x)/2$ solve $S$ on the original space.

\subsection{Extending a solution across the disks}

Conversely, start with a solution of $S$ and put $U_x=2P_x-I$.
We need extensions to the graph with enough freedom to distinguish
its edges. First we describe choices on the old graph that leave
each boundary product equal to $I$.

Put $U_x$ on one edge of its polygon and $I$ on all the others.
Use $I$ throughout $Z$. On each polygon we may multiply the edge
values by arbitrary scalar signs of product one. In each copy of
$G$ initially give an edge labelled $x$ the value $U_x$. Each
designated triangle obeys the partition rule, and the two families
of closed walks have identity transport by the triple relations
and cancellation, respectively.

On a nonzero joint eigenspace of the three symmetries in one copy
of $G$, the unique positive symbol selects one of its orders.
In each triangle the edge joining the extremes is precisely the
positive edge. Split the order at any cut position, allowing both
exterior positions, and reverse the signs on the crossing edges.
A split triangle has two crossing edges, the positive one and a
negative one. It still has one positive edge. Every closed walk
crosses the cut an even number of times, so its transport is
unchanged. We can choose cuts independently on the joint eigenspaces
and in the different copies. All operators on any one boundary
commute, since each belongs to the algebra of the same triple,
of a single symbol, or of scalars alone.

\phead{The two triangles of a strip}
Work on one nonzero joint eigenspace of the boundary operators.
Their signs have product one, so we may assign vertex signs
$u_i\in\{1,-1\}$ successively around the abstract boundary,
with edge signs $u_i u_{i+1}$. Repeated visits to an old vertex
need not give the same sign. Only the edge products are prescribed
on the old graph. Assign signs to the new vertices and use products
at the endpoints for new edge signs. A triangle obeys the partition
rule precisely when its three vertices do not all have the same sign.

On a ring of length $N$, put $d_i=1$ if $u_i\ne u_{i+1}$ and
$d_i=0$ otherwise, with indices modulo $N$. Call these positions
transitions and vacancies, respectively. For bits $t_i\le d_i$,
put
\begin{equation}\label{eq:h3move}
 v_i=(-1)^{1+t_i}u_i,\qquad d'_i=d_i-t_i+t_{i+1}.
\end{equation}
Suppose $d'_i\le1$ for all $i$. In the triangle
$(u_i,u_{i+1},v_i)$ the indicators of positive signs on its three
edges, in the order $u_iu_{i+1},u_iv_i,u_{i+1}v_i$, are
\[
                   1-d_i,\qquad t_i,\qquad d_i-t_i .
\]
In the other triangle $(u_{i+1},v_{i+1},v_i)$ the two
nonhorizontal edges have indicators $t_{i+1}$ and $d_i-t_i$.
Their sum is $d'_i$. Thus $v_i,v_{i+1}$ differ exactly when
$d'_i=1$, and both triangles have one positive edge. In terms of
positions the strip moves each selected transition one place to
the left, with no collisions.

\phead{Closing the disk}
The number $s=\sum_i d_i$ is even and is preserved by each move.
In at most $N^2$ strips we can put the transitions in a single run
starting at any prescribed cyclic position. Read the list from that
position and sort it by adjacent moves $01\mapsto10$, one per
strip. An idle strip with all $t_i=0$ preserves the list. On the
last ring all equal-neighbour pairs now have the same vertex sign,
since crossing the run reverses the sign an even number of times.
Give the cone vertex the opposite sign, or either sign if the
ring alternates. Every cone triangle then obeys the rule.
Taking the direct sum over the boundary eigenspaces fills the disk.
Different disks can be filled independently, since they share
only old data. No simultaneous diagonalization across disks is
needed.

\subsection{Separating the edge projections}

For each edge $e$ we shall realize both $P_e=0$ and $P_e=I$ in
different models. For distinct edges $e,f$ we seek witnesses to
the two equalities
\begin{equation}\label{eq:h3sep}
       \|P_e-P_f\|=1,\qquad \|P_e+P_f-I\|=1 .
\end{equation}
The first separates two atoms and the second an atom and the coatom
of the other edge. It suffices to obtain opposite signs on a
nonzero common eigenspace for the first test and equal signs for
the second. The witnesses may be different. In particular, if
$P_e$ can take both scalar values with $P_f$ fixed, both tests
follow since at least one of $P_f,I-P_f$ has norm one.

\phead{Old edges}
Fix a nonzero joint eigenspace in a copy of $G$. The cut positions
reversing a given edge form a nonempty interval delimited by its
endpoints, omitting both exterior cuts. Different edges have
different intervals. A cut in their symmetric difference changes
their relative sign from that at an exterior cut. This gives both
tests in \eqref{eq:h3sep}. By choosing cuts separately on all
eigenspaces, we can make any given edge scalar with either sign.
On a polygon we can prescribe scalar signs on one or two edges
by placing the symbol elsewhere and correcting the product with a
spare sign. Choices on distinct polygons and in different copies
of $G$ are independent. This treats all old edges.

\phead{Changing one vertex}
Number the fresh rings of a disk $1,\ldots,R$ from outside in.
Call the vertices on rings $1,\ldots,R-1$ interior. For a given
vertex at position $i$ on ring $k$ in this range, we will obtain
two fillings that differ only in the sign of that vertex.
Choose the old edge at boundary position $i$ scalar negative
and an edge elsewhere scalar positive. The latter can always
be taken on $Z$, even if the specified position itself is on $Z$.
Every boundary eigenspace now has a transition at $i$ and a
vacancy somewhere.

Suppose first that we have retained these two properties up to
ring $k-1$. Move the block of consecutive transitions immediately
preceding $i$ one place to the left, into the nearest preceding
vacancy. This block may be empty. In one filling move the
transition at $i$ with the block and then use an idle strip.
In the other wait at $i$ and move just that transition in the
second strip (Figure~\ref{fig:move}). The first move leaves room
for the second. On ring $k$ only $v_i$ differs. On ring $k+1$
even the vertex signs agree, since applying \eqref{eq:h3move}
twice gives the multiplier $(-1)^{t_j^{(1)}+t_j^{(2)}}$ at
position $j$ and each position was selected equally often in
both fillings.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.1cm,y=1.1cm,>=stealth,every node/.style={font=\small}]
\newcommand{\bitrow}[4]{%
  \begin{scope}[shift={(#1,#2)}]
  \draw[black!65] (0,0) rectangle (2.52,.48);
  \foreach \k in {1,...,5}{\draw[black!45] (.42*\k,0)--(.42*\k,.48);}
  \foreach \k in {#3}{\fill (.42*\k+.21,.24) circle (.078);}
  \draw[thick] (.42*#4+.21,.24) circle (.098);
  \end{scope}}
\bitrow{0}{0}{1,2,5}{3}
\bitrow{4.28}{.84}{0,1,5}{2}
\bitrow{4.28}{-.84}{0,1,5}{3}
\bitrow{8.56}{0}{0,1,5}{2}
\draw[->] (2.58,.31)--(4.21,1.05);
\draw[->] (2.58,.17)--(4.21,-.57);
\draw[->] (6.87,1.05)--(8.50,.31);
\draw[->] (6.87,-.57)--(8.50,.17);
\node[above] at (1.47,.52) {$i$};
\node[above] at (5.54,1.33) {Move at $i$};
\node[below] at (5.54,-.85) {Wait at $i$};
\node[below] at (1.26,-.08) {Ring $k-1$};
\node[below] at (9.82,-.08) {Ring $k+1$};
\end{tikzpicture}
\caption{Circles mark transitions. The open circle moves in the
first strip along the upper path and in the second strip along
the lower path. Only the sign at position $i$ of ring $k$
depends on the path.}\label{fig:move}
\end{figure}

If $k\le N^2+1$, use idle strips up to ring $k-1$ and sort the
run after the two moves. There are at least $N^2$ strips left
because $R=2N^2+5$. If $k>N^2+1$, first sort to a run ending at
$i$, then wait until ring $k-1$. The two moves translate this
entire run by one position, so all remaining strips may be idle.
In both cases we can finish with identical signs beyond ring $k$.
The change reverses exactly the edges incident with the chosen
vertex. Choosing between the two fillings separately on each
joint eigenspace makes any one of those edges scalar with either
sign while fixing every edge away from the vertex.

\phead{The last ring and the cone}
Call the last-ring edges and the cone spokes the cap edges.
Fix the old assignments except on $Z$, where we use $2,4,6$ or
$8$ negative signs. Each boundary now has at least two transitions
and at least three vacancies on every eigenspace. For a run of
$s=2l$ transitions beginning at position $j$, the negative
horizontal edges are precisely those at positions
$j,\ldots,j+s-1$. The positive spokes occur at positions
\[
                  j+1,\ j+3,\ \ldots,\ j+2l-1,
\]
since these are the vertices with sign opposite to that on the
constant part of the ring. Translating the run separately on each
eigenspace makes any one cap edge scalar with either sign. Once
$Z$ is fixed, this translation leaves the old graph and all other
disks unchanged. We can therefore vary a cap edge while fixing any
old edge or any cap edge of a different disk. This gives both tests
for all such pairs.

For two cap edges on the same disk, first fix one nonzero joint
eigenspace for the boundary operators off $Z$. Since $Z$ occurs
exactly once, its four choices give four different totals $s$ on
this eigenspace. Choose one with $s\notin\{N/2,2N/3\}$.
As $j$ varies, a given horizontal edge is positive on an interval
of $N-s$ starts. A given spoke is positive on $l$ starts spaced
by two with one longer cyclic gap. Each pattern has $N$ different
translates, also for $l=1$. The two sizes differ since $s\ne2N/3$.
No two patterns are complementary, since
\[
                2(N-s)\ne N,\qquad 2l<N,\qquad N-s+l<N .
\]
Hence the two signs agree for some start and differ for another,
as required in \eqref{eq:h3sep}.

\phead{The remaining pairs}
If the sets of interior endpoints differ, change one vertex in
their symmetric difference. This switches one projection between
$0$ and $I$ with the other fixed. If the sets coincide and are
nonempty, distinct edges have exactly one common interior
endpoint and no other interior endpoint. By \eqref{eq:ring} they
are the two sides of a triangle facing either the old boundary
or the last ring. The sum of their positive indicators equals
the transition bit on the horizontal edge. We have already
realized either value of this bit. When it is zero the two
sides are both negative, and when it is one their signs differ.

\begin{proof}[Conclusion of the proof of Proposition~\ref{p:heightthree}]
Take the orthogonal direct sum of the finitely many witnesses.
The two scalar choices separate each atom and coatom from the
bounds. Equation~\eqref{eq:h3sep} handles distinct edges, and
$P_e-(I-P_e)=2P_e-I$ is a symmetry. As differences of projections
have norm at most one, the resulting weak embedding is unit
separated. All witnesses act on the space of the given solution,
so finite dimensionality survives this finite sum. The converse
was proved by recovering the polygon transports.

Fix the orders, roots, trees and enumerations in the construction
effectively. Each symbol contributes a polygon and each occurrence
of a triple contributes a copy of $G$. Both counts are bounded by
the output table size. We can therefore enumerate all possible
inputs within those bounds using consecutively numbered symbols,
construct their tables and test for isomorphism. This decides
membership in the image up to isomorphism.
\end{proof}

\subsection{Unrestricted and finite-dimensional targets}

\begin{proof}[Proof of Theorem~\ref{t:three}]
Let $\mathcal D_3$ consist of the outputs of
Proposition~\ref{p:heightthree} and their isomorphic copies.
In unrestricted dimension the three predicates on $\mathcal D_3$
are equivalent by that proposition, since a unit-separated weak
embedding is a weak embedding and every weak embedding is a model.
Proposition~\ref{source} gives hardness. The model test in
Proposition~\ref{p:moment} gives the matching upper bound there
and its gap test gives the $\Sigma^0_2$ upper bound for weak
embeddability on general finite OMPs.

In finite dimension the same equivalences and the second half
of Proposition~\ref{source} give $\RE$-hardness for all three
predicates on $\mathcal D_3$.
For a fixed positive dimension use the real and imaginary parts
of matrix entries as real variables. The model relations are
polynomial equations and injectivity imposes finitely many
disequalities. For unit separation require, for each pair, a
unit vector on which the difference of its projections has norm
one. Such vectors exist whenever the norm is one in finite
dimension. Quantifier elimination over the reals decides each
fixed dimension. Enumerating dimensions gives the $\RE$ upper
bounds.
\end{proof}

\section{The four outcomes of a face}\label{s:lattice}

For the weak embedding theorem the fourth joint outcome on each
triangle had to disappear. We now give it the same status as the
other three. This changes both the height and the possible joins.
The individual edges now describe sums of two atoms.

Fix a signed graph $K$ as in Section~\ref{s:disk}, satisfying
\eqref{eq:graph} with every edge in a face and at least one face.
We can list the outcomes before knowing whether the triangle
system has a solution. Give each face $F$ its four labels
\[
  p=(F,\alpha),\qquad
  \alpha\colon\Edges(F)\to\{1,-1\},\qquad
  \prod_{e\in\Edges(F)}\alpha_e=\sigma_F .
\]
Write $F(p)=F$, $p_e=\alpha_e$ and let $\Atoms$ be the set of labels.
Declare $p\perp q$ when their signs disagree on some shared edge.
In particular, the four labels of a face are pairwise orthogonal.

For $D\subseteq\Atoms$ let $D\pol$ be the set of labels orthogonal
to every member of $D$, and write $p\pol$ for $\{p\}\pol$. Since
orthogonality is symmetric, $D\subseteq D\dbl$ and
$D^{\#\#\#}=D\pol$. Thus double polarity is a closure operator.
Take as $L(K)$ the closed sets $D=D\dbl$, ordered by inclusion,
with operations
\begin{equation}\label{eq:tables}
 0=\varnothing,\quad 1=\Atoms,\quad D^\perp=D\pol,\quad
 D\wedge E=D\cap E,\quad D\vee E=(D\cup E)\dbl .
\end{equation}
Irreflexivity gives $D\cap D\pol=\varnothing$, so these operations
form an ortholattice. To decide orthomodularity we shall compute
the common orthogonal neighbours of two labels.

\begin{lem}[The five levels]\label{l:levels}
The lattice $L(K)$ is orthomodular of height four. Between its
bounds the elements are exactly the following.
\begin{enumerate}
\item The atoms are singletons, denoted also by their labels.
\item The middle elements are the signed edge sets
\[
 X_e^s=\{p\in\Atoms:e\in\Edges(F(p)),\ p_e=s\},\qquad s=\pm1,
\]
and the \emph{mixed pairs} $\{p,q\}$ on distinct faces sharing an
edge $e$ with $p_e=-q_e$.
\item The coatoms are the sets $p\pol$.
\end{enumerate}
The labels of a face form a partition of unity. On any face through
$e$ the two labels with $e$-sign $s$ have join $X_e^s$.
\end{lem}

\begin{proof}
The three labels other than $p$ on its face exhibit both signs of
each edge. No outside label can be orthogonal to all three, since
it shares at most one edge with this face. Hence $\{p\}\dbl=\{p\}$.
This gives all atoms and, by polarity, all coatoms. The four labels
of the face have no common orthogonal neighbour, so their join is $1$.

\phead{Two labels with an edge in common}
Distinct labels of the same face agree on a unique edge $e$, with
sign $s$ say. The other two labels have the opposite $e$-sign,
and any common orthogonal neighbour outside the face must use this
edge of agreement. Thus the common neighbourhood is $X_e^{-s}$.
As each label of $X_e^{-s}$ is orthogonal to all of $X_e^s$, we
also have $(X_e^s)\pol=X_e^{-s}$.

Now take labels $p,q$ on distinct faces through $e$. A common
orthogonal neighbour in a third face must use $e$ by
Lemma~\ref{l:local}(1). If $p_e=q_e=s$, the common neighbourhood
is again $X_e^{-s}$. If $p_e=-q_e$, no third face contributes.
On each of the original faces there is just one common neighbour,
the other label with the same $e$-sign as the label on that face.
Call these partners $p',q'$. Hence
\[
               \{p,q\}\pol=\{p',q'\},\qquad
               \{p',q'\}\pol=\{p,q\}.
\]
This proves that mixed pairs are closed.

\phead{Two labels without a common edge}
A common orthogonal neighbour must lie on a bridge. If there is no
bridge, $p\vee q=1$. Otherwise Lemma~\ref{l:local}(2) gives a unique
bridge, with shared edges $x,y$ on the sides of $p,q$ respectively.
Its unique label $r$ satisfying
\begin{equation}\label{eq:bridge}
                        r_x=-p_x,\qquad r_y=-q_y
\end{equation}
is the only common orthogonal neighbour. The two specified signs
determine the third by parity. Thus $p\vee q=r^\perp$.

\phead{Exhaustion}
Every closed set has the form $D\pol$. For $|D|\ge2$, the preceding
calculation places $D\pol$ inside a middle element, a singleton or
the empty set. Any two distinct members of a signed edge set already
have that set as join, and a mixed pair has only two members. Thus a
proper closed subset of a middle element has at most one member.
A pair of labels from one face determines its signed edge uniquely,
and no mixed pair lies in a signed edge set. A coatom contains three
labels of one face, which no middle element does. This proves the
list and the separation of its levels. The successive joins of the
four labels of a face, starting with $0$, give four strict steps.

\phead{Orthomodularity}
If an atom $p$ lies below a middle element $m$, it has just one
orthogonal partner $q$ in $m$. For a signed edge this is the
same-sign partner on its own face, and for a mixed pair it is the
other member. Hence
\[
                    m\wedge p^\perp=q,\qquad p\vee q=m .
\]
For $m\le q^\perp$ take the partner $r$ of $q$ in $m^\perp$.
Then $q^\perp\wedge m^\perp=r$ and $r^\perp\wedge m^\perp=q$,
whence $m\vee r=q^\perp$. Finally, for $p\le q^\perp$ with both
$p,q$ atoms, their join $m=p\vee q$ is a middle element. Taking
complements in $m\wedge p^\perp=q$ gives
\[
                 q^\perp=p\vee(p^\perp\wedge q^\perp).
\]
This covers every strict comparison away from the bounds.
\end{proof}

\begin{cor}[Size and local bounds]\label{c:size}
Let $d_e$ count the faces containing $e$. The cardinality of $L(K)$ is
\begin{equation}\label{eq:count}
         2+8|\Faces|+2|\Edges|+8\sum_{e\in\Edges}\binom{d_e}{2}.
\end{equation}
For $K_h(S)$ the lattice is nonmodular, each atom has at most eleven
orthogonal neighbours among the atoms, and the whole table is
computable in time polynomial in $h$ and the explicit length of $S$.
\end{cor}
\begin{proof}
Each pair of faces through $e$ contributes eight mixed pairs, four
for either choice of sign on the first face. The remaining terms
count bounds, atoms and coatoms, and signed edges. A label on $F$
has $3+2\sum_{e\in\Edges(F)}(d_e-1)$ orthogonal neighbours. For
$K_h(S)$ this is at most $3+2(2+1+1)=11$ by Proposition~\ref{p:tri}.

Take atoms $p,q$ on vertex-disjoint faces. They have no bridge,
so $p\vee q=1$. For any middle element $m$ above $p$ we have
$q\not\le m$ and hence
\[
          p\vee(q\wedge m)=p<m=(p\vee q)\wedge m .
\]
This violates modularity. The number of letter occurrences in the
construction is polynomial in the input length, and the number of
triangles is linear in the total boundary length. Lemma~\ref{l:levels}
lists all elements without enumerating arbitrary subsets of $\Atoms$.
Equation~\eqref{eq:tables} then computes each operation by finite set
operations in polynomial time.
\end{proof}

\subsection{Orthogonal decompositions and states}

Two faces through $e$ give two ways of decomposing $X_e^s$. We may
use one face for $X_e^+$ and a different face for $X_e^-$. This
freedom accounts for all orthogonal decompositions in the lattice.

\begin{lem}\label{l:partitions}
Every pairwise orthogonal set of atoms extends to a partition of
unity consisting of the two positive labels on some edge $e$ from
one incident face and the two negative labels from a possibly equal
incident face. Every element is a sum of a subset of such a partition,
with its complement the sum of the remaining atoms.

Let the atoms have weights in an abelian group. If every face has
the same total $u$ and the sum of the two weights with $e$-sign $s$
is independent of the incident face for each $e,s$, the weights
extend uniquely to an orthogonally additive function with value $u$
on $1$.
\end{lem}
\begin{proof}
One face gives its own partition. When several faces occur, they
are pairwise adjacent and so have a common edge $e$ by
Lemma~\ref{l:local}(1). Labels with the same $e$-sign must then
come from one face. Completing each side gives the asserted
partition, since $X_e^+$ and $X_e^-$ are complements.

For any subset of this partition the weight sum depends only on
its join. For two atoms the join is a signed edge or their mixed
pair, so this follows from the marginal condition or the pair
itself. Three atoms have join the complement of the omitted atom.
Indeed, two on one side force their common orthogonal neighbours
into the opposite side, where the third has just its partner
orthogonal to it. The triple weight is therefore $u$ minus the
omitted weight. The other subset sizes are immediate. All elements
occur among these joins by Lemma~\ref{l:levels}. For two orthogonal
elements, combine their atomic decompositions. The resulting
orthogonal set extends to one partition, proving additivity.
The decompositions also give uniqueness.
\end{proof}

\begin{prop}[States]\label{p:states}
For every signing, $L(K)$ has an injective rational state and a
finite strongly order-determining family of rational states.
\end{prop}
\begin{proof}
A state is a nonnegative orthogonally additive function with value
one on $1$. By Lemma~\ref{l:partitions} it suffices to give probability
weights on each face with consistent edge marginals. For example,
uniform weights $1/4$ give a strictly positive state.

To detect the order, fix an atom $p$ and put unit mass at $p$ on
its face. On a different face sharing $e$ with $F(p)$, put mass
$1/2$ on each label with $e$-sign $p_e$. Use uniform weights on
all other faces. The edges of $F(p)$ have deterministic signs.
All other edges are balanced, since on a face any two signs determine
a unique label. The resulting state $\mu_p$ is positive precisely
on the atoms nonorthogonal to $p$.

If $D\not\le E$, take $p\in D\setminus E$. As $E=E\dbl$, there is
$q\in E\pol$ nonorthogonal to $p$. By monotonicity of states,
\[
             \mu_p(D)=1,\qquad \mu_p(E)\le1-\mu_p(q)<1 .
\]
This is strong order determination.

Enumerate the atoms as $p_1,\ldots,p_M$. Normalize
$\sum_{j=1}^M8^{-j}\mu_{p_j}$ to have value one on $1$.
For two distinct elements the first distinguishing state has
absolute difference at least $1/4$, since all its values are
multiples of $1/4$. Relative to its coefficient, the remaining tail
contributes at most $\sum_{k\ge1}8^{-k}=1/7$. The normalized state
is therefore injective, and its values have bit length $O(M)$.
\end{proof}

\begin{prop}[Simplicity]\label{p:simple}
The lattice $L(K_h(S))$ is simple. Every bounded ortholattice
homomorphism from it to a nontrivial ortholattice is injective.
\end{prop}
\begin{proof}
Choose a label on each of two vertex-disjoint faces, available by
Proposition~\ref{p:tri}. The two atoms are nonorthogonal and have
no common orthogonal neighbour, since a triangle cannot share an
edge with each of two disjoint triangles. Their join is $1$.
Apply Lemma~\ref{l:simple}.
\end{proof}

\subsection{From projections to symmetries and back}

\begin{prop}[Recovery of the system]\label{p:recover}
Every map of $L(K)$ into a nonzero Hilbert lattice preserving the
bounds, orthogonality and finite orthogonal sums gives a solution
of the signed triangle system on the same Hilbert space.
\end{prop}
\begin{proof}
Let $E_e^s$ be the orthogonal projection onto the image of $X_e^s$.
The two projections $E_e^+,E_e^-$ are complementary, so their
difference $A_e=E_e^+-E_e^-$ is a symmetry. On a face the four
atom images decompose the space orthogonally, allowing zero
summands. For each edge $e$ of the face, $E_e^s$ is the sum of
the two atom projections with sign $s$. Thus all three symmetries
are diagonal in this decomposition, with product $\sigma_F I$
on every summand.
\end{proof}

Conversely, for a solution $A$ on $H$ put
\[
 E_e^s(A)=\tfrac12(I+sA_e),\qquad
 P_p(A)=\prod_{e\in\Edges(F(p))}E_e^{p_e}(A),\qquad
 M_p(A)=\ran P_p(A).
\]
Within a face these projections are obtained by joint spectral
decomposition. The four forbidden sign patterns have zero
projection by the face equation, so the four labelled projections
sum to $I$. Some may still be zero. Orthogonal labels have
orthogonal ranges because they specify opposite signs on a shared
edge. We write $U\vee W=\overline{U+W}$ for closed subspaces.

\begin{prop}[Extension and coefficients]\label{p:affine}
Every solution gives a unique model with the prescribed atom
projections. There are integral vectors
$c(D)\in\mathbb Z^{\{0\}\cup\Edges}$, distinct for distinct lattice
elements, such that
\begin{equation}\label{eq:affine}
                     4P_D=c_0(D)I+\sum_{e\in\Edges}c_e(D)A_e .
\end{equation}
They satisfy $c(D^\perp)=c(1)-c(D)$ and
$c(D\oplus E)=c(D)+c(E)$ whenever $D\perp E$.
\end{prop}
\begin{proof}
The two projections with $e$-sign $s$ on any incident face sum to
$E_e^s$. Lemma~\ref{l:partitions} extends the atom projections
uniquely by addition. Each resulting operator is a sum of mutually
orthogonal projections. For orthogonal elements their atomic
decompositions together are orthogonal, so the extension satisfies
\eqref{eq:model}.

To express a single atom linearly, sum its three specified edge
projections. Its own projection occurs three times and every other
projection on the face occurs once. Hence
\[
              \sum_{e\in\Edges(F(p))} E_e^{p_e}=I+2P_p .
\]
Write $\alpha_p$ for the vector of its edge signs extended by
zeros. Substitution gives $c(p)=(1,\alpha_p)$. These vectors
themselves satisfy Lemma~\ref{l:partitions}. Their total on a face
is $(4,0)$, and the sum for sign $s$ on $e$ is
$(2,2s\mathbf e_e)$, where $\mathbf e_e$ is the coordinate vector.
Thus their extension has both stated additivity properties,
independently of whether a solution exists. Its values are
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Element $D$ & $c_0(D)$ & $(c_e(D))_{e\in\Edges}$\\
\midrule
$0,\ 1$ & $0,\ 4$ & $0$\\
$p,\ p^\perp$ & $1,\ 3$ & $\alpha_p,\ -\alpha_p$\\
$X_e^s$ & $2$ & $2s\mathbf e_e$\\
Mixed pair $\{p,q\}$ & $2$ & $\alpha_p+\alpha_q$\\
\bottomrule
\end{tabular}
\end{center}
Adding the atom identities proves \eqref{eq:affine} for every
element. This argument used only linear partition identities, so
the same formula holds for any state $\mu$ with $P_D,I,A_e$
replaced by $\mu(D),1,2\mu(X_e^+)-1$, respectively. Distinct
elements have distinct vectors by Proposition~\ref{p:states}.
\end{proof}

\section{Approximating two faces at a time}\label{s:prepare}
For the pair of anchors in Section~\ref{sec:gram} we were free to
complete a Gram matrix separately at every leaf. Here one edge may
belong to several triangles and the edge operators have to satisfy
all their product equations simultaneously.

The condition $M_p\vee M_q=H$ asks us to approximate an arbitrary
vector by a sum of two vectors, one from each of two prescribed
subspaces. We will do this by tensoring the given solution with a
finite system. The size of this system matters. On a $d$-dimensional
space with orthonormal basis $(v_i)$, the tensor
\[
              \Omega=\sum_{i=1}^d v_i\otimes\bar v_i
\]
is fixed by $U\otimes\overline U$ for every unitary $U$. Its norm is
$\sqrt d$, so an operator error of size $\delta$ may cost
$\delta\sqrt d$ on this vector. In infinite dimension the sum itself
does not converge.

Only the operators on the two faces of $p$ and $q$ enter this
approximation. We will arrange that they can be replaced, to
accuracy $O(\delta)$, by operators for which any one vector
generates a space of dimension $O(\delta^{-1})$. The resulting
error on $\Omega$ tends to zero.

\begin{defn}\label{d:pair}
A solution $A$ has the \emph{two-face approximation property} if,
for the set $D$ of edges of any one or two faces, there is a
constant $c$ with the following property. For $0<\delta<1$ there
are symmetries $\widehat A_e$ $(e\in D)$ in a unital
$*$-algebra $\mathcal B$ on the same Hilbert space such that
\[
   \max_{e\in D}\|\widehat A_e-A_e\|\le c\delta,
   \qquad \dim_{\CC}\mathcal B\le c/\delta .
\]
Every noncommutative $*$-polynomial vanishing on $(A_e)_{e\in D}$
must vanish on $(\widehat A_e)_{e\in D}$.
\end{defn}

No extension of the replacements to the remaining faces is required.
The property passes to unitary copies and direct sums of identical
copies, since the algebra can act diagonally. It also passes to
$(A_e\otimes B_e)_e$ for fixed finite-dimensional symmetries $B_e$
whenever this tuple is a solution. In a matrix basis for the second
factor, each entry of a polynomial in the tensor products is a
polynomial in the original tuple. The dimension bound increases by
at most the dimension of the matrix algebra.

\subsection{Two symmetries}

The operators on a single face commute, but operators on different
faces need not. The simplest noncommuting case already gives the
estimate we need.

\begin{lem}\label{l:dihedral}
Let $U,V$ be symmetries on $H$ and $0<\delta<1$. For a fixed finite tuple of
matrices in $M_k(B(H))$ whose entries are $*$-polynomials
in $U,V$, one can replace $V$ by a symmetry $V_\delta$ with
$\|V_\delta-V\|\le\delta$ so that the resulting matrices generate
a unital $*$-algebra of dimension $O(\delta^{-1})$. The tuple
changes by $O(\delta)$ in norm and retains all its
$*$-polynomial identities.
\end{lem}
\begin{proof}
Write $W=UV$. Then $UWU=W^*$, so each of the eigenspaces for
$1$ and $-1$ reduces $U$, and on them $V=U$ and $V=-U$,
respectively. Keep these parts unchanged. On their orthogonal
complement, $U$ interchanges the spectral subspaces of $W$ for the
open upper and lower semicircles. Identify the lower subspace with
the upper one by $U$. In these coordinates
\[
 W=\begin{pmatrix}T&0\\0&T^*\end{pmatrix},
 \qquad U=\begin{pmatrix}0&I\\ I&0\end{pmatrix},
 \qquad V=UW.
\]

Partition the upper semicircle into $O(\delta^{-1})$ Borel arcs of
diameter at most $\delta$. On each nonzero spectral subspace take
a point of the spectrum of the restriction of $T$ and replace
$T$ there by that scalar. The point lies in the closure of the arc
and in the spectrum of $T$. The resulting $W_\delta$ still satisfies
$UW_\delta U=W_\delta^*$, and $V_\delta=UW_\delta$ is a symmetry
within $\delta$ of $V$. Telescoping the fixed words gives the norm
estimate for the tuple.

The choice of spectral points ensures exact identities. On the
semicircle part each entry of any polynomial in the original
matrices is, after the same block decomposition, a continuous
function of $T$ by functional calculus. If the entry vanishes,
that function vanishes on the spectrum of $T$ and hence at every
chosen point. Finally, each arc contributes at most a copy of
$M_{2k}(\CC)$, regardless of the multiplicity of its spectral
subspace. On the two eigenspaces one may further split according
to the sign of $U$, giving at most four copies of $M_k(\CC)$.
\end{proof}

\subsection{Moving a row to its own summand}

A pair of rows of the initial system may involve many more than
two symmetries. We separate the rows by letting each act on its
own copy of the original Hilbert space. The equations relating
these copies will each involve at most one original symmetry.

Let $S$ have rows $(R_r,b_r)$ for $1\le r\le m$. Introduce
$B_i$ for the variables, $Z_0,\ldots,Z_m$ for signs, $S_r$ for
the exchanges of copies, and $B_{ir}$ for $i\in R_r$. The
requirements defining $S^\dagger$ are
\begin{align}
 Z_0Z_1\cdots Z_m&=-I, & B_iZ_0&=Z_0B_i, \notag\\
 S_r Z_0 S_r&=Z_r, & S_r B_i S_r&=B_{ir},\label{eq:conj}\\
 \left(\prod_{i\in R_r}B_{ir}\right)Z_r^{b_r}&=I.\notag
\end{align}
The first product is a commuting row, called the sign row.
The last products are commuting rows, called the main rows,
with $Z_r$ omitted if $b_r=0$. For each conjugacy $aba=c$ in
\eqref{eq:conj} we also require $bc=cb$.

To see why these requirements suffice, suppose first that they
hold. If $Z_0=I$, all its conjugates are $I$, contradicting the
sign row. Thus $\ker(Z_0+I)$ is nonzero, and it reduces every
$B_i$. Conjugating the $r$th main row by $S_r$ gives pairwise
commutation of the $B_i$ for $i\in R_r$ and
\[
                     \prod_{i\in R_r}B_i=Z_0^{b_r}.
\]
Restriction to that kernel solves $S$.

Conversely, given a solution $(X_i)$ of $S$ on $H$, take the
orthogonal sum of copies $H_0,\ldots,H_m$ of $H$. Let $B_i$ act
as $X_i$ on $H_0$ and as the identity elsewhere. Let $Z_s$ be
$-I$ on $H_s$ and $I$ elsewhere. Let $S_r$ interchange $H_0$
and $H_r$ and fix the other summands pointwise. The indicated
conjugate $B_{ir}$ now acts as $X_i$ on $H_r$ alone, with the
identity on all other summands. The main row holds there by the
original equation and elsewhere trivially. The extra commutations
hold because the two conjugate operators have disjoint supports
after subtraction of the identity.

\phead{Expressing the conjugacies by rows}
To make $S^\dagger$ a binary linear system, express each required
commutation by a positive triple with a fresh product letter.
For $aba=c$ with $bc=cb$, use Slofstra's six positive rows
\cite[preprint, proof of Proposition~4.2, equation~(4.1)]{Slo}, with fresh
letters for each conjugacy.
\[
 \begin{array}{ccc}
 (a,y_1,y_2), & (b,y_2,y_3), & (y_3,y_4,y_5),\\
 (a,y_5,y_6), & (c,y_6,y_7), & (y_1,y_4,y_7).
 \end{array}
\]
Eliminating the auxiliary letters gives
\[
 aba=(y_1y_2)(y_2y_3)(y_5y_6)=y_1y_4y_6=y_7y_6=c .
\]
For the converse, double the space and replace each old letter
by two diagonal copies of itself. Write
\[
 D(u,v)=\begin{pmatrix}u&0\\0&v\end{pmatrix},
 \qquad T(u,v)=\begin{pmatrix}0&u\\v&0\end{pmatrix}.
\]
Take the seven symmetries
\begin{align*}
 (y_1,y_2,y_3,y_4)&=(T(a,a),T(I,I),T(b,b),T(ba,ab)),\\
 (y_5,y_6,y_7)&=(D(bab,a),D(bc,I),D(b,c)).
\end{align*}
Using $ac=ba$ and $bc=cb$ gives
\[
 \begin{aligned}
 y_1y_2&=D(a,a), & y_2y_3&=D(b,b), & y_3y_4&=y_5,\\
 y_5y_6&=D(a,a), & y_6y_7&=D(c,c), & y_1y_4&=y_7 .
 \end{aligned}
\]
Each product on the left is self-adjoint, so the factors commute.
One doubling suffices for all conjugacies. This finishes the
construction of $S^\dagger$. The sign row is its only negative
row, and both directions preserve solvability in some finite
dimension.

\begin{lem}\label{l:round}
If $S$ is solvable, then for every $h\ge5$ the system
$K_h(S^\dagger)$ has a separable solution with the two-face
approximation property.
\end{lem}
\begin{proof}
First restrict the solution of $S$ to the closed span of the
images of one nonzero vector under all words in the $X_i$.
This space is separable and reducing. Carry out the construction
above and consider two rows of $S^\dagger$ on the doubled sum.

Each main row is the identity off its own doubled summand.
Within that summand its entries commute. Two main rows therefore
generate a finite-dimensional algebra. To treat the other rows,
regard the operators as matrices over $H$, with indices for the
summands and the doubling. The sign row has only scalar entries.
A commutation row for $B_i,Z_0$ uses $X_i$ on the zeroth summand
alone. Every row for a conjugacy, including the row imposing
$bc=cb$, acts on the summands $0,r$ with entries involving at
most one $X_i$, necessarily with $i\in R_r$ if present. On
the remaining summands its matrix entries are scalar multiples
of $I$. This follows directly from the seven matrices above.

Consequently a main row on $H_r$ and any other row still
generate a finite-dimensional algebra. If the other row acts
by scalar matrices on the doubled $H_r$ and leaves it invariant,
split off this summand. On the complement there is only one
commuting row to consider. Otherwise all the original symmetries
appearing in the two rows belong to $R_r$. They commute and
generate a finite-dimensional algebra, as do matrices of fixed
size over it. For two rows neither of which is a main row,
the entries involve at most two original symmetries, so
Lemma~\ref{l:dihedral} applies, taking a missing symmetry to be $I$.

In the extension over the disks in Proposition~\ref{p:tri}, the
three operators on any face are signed words from one row or
from one letter. In the latter case choose any row containing
that letter. The two selected faces thus use at most two rows.
Passing to fixed words preserves the norm estimate and all the
identities, including commutation of the two edges of a bridge
that lie in the chosen faces.
\end{proof}

\section{Realizing the lattice joins}\label{s:inflate}

For two nonorthogonal labels on distinct faces,
Lemma~\ref{l:levels} computes their join by finding their
common orthogonal neighbours. The orthogonal complement of the
span of these neighbours bounds the closed sum in any solution. We now make every one of
these bounds an equality in the same solution.

\begin{thm}\label{t:dense}
Let $K$ be a signed graph as in Section~\ref{s:disk}, with all
triangles used as faces. Suppose that its triangle system has
a nonzero separable solution with the two-face approximation
property. Then it has a solution on $\HH=\ell^2(\NN)$ satisfying
\begin{equation}\label{eq:normpair}
         \|P_pP_q\|=1\qquad(p\not\perp q),
\end{equation}
in particular $M_p\ne0$ for every label $p$. For $p\not\perp q$
on distinct faces $F,G$, the same solution satisfies
\begin{equation}\label{eq:joins}
 M_p\vee M_q=
 \begin{cases}
 \ran E_x^{p_x} & \text{if }F,G\text{ share an edge }x,\\
 M_r^\perp & \text{if }F,G\text{ are nonadjacent with a bridge},\\
 \HH & \text{if }F,G\text{ are nonadjacent without a bridge}.
 \end{cases}
\end{equation}
In the first case $p_x=q_x$. In the second, $r$ is the label
on the bridge specified by \eqref{eq:bridge}.
\end{thm}

\begin{proof}
In the bridge case let $x,y$ be the edges common to the bridge
and $F,G$, respectively. The two edge operators commute, and
the two prescribed signs determine the third. Thus
\begin{equation}\label{eq:bridge-target}
 P_r=E_x^{-p_x}E_y^{-q_y},\qquad
 M_r^\perp=\ran E_x^{p_x}\vee\ran E_y^{q_y}.
\end{equation}
In each case of \eqref{eq:joins} the inclusion from left to right
follows at once.

It suffices for the reverse inclusion to approximate a single
vector in one of the sectors on the right of \eqref{eq:joins}
or \eqref{eq:bridge-target}, or an arbitrary vector when the
target is $\HH$. We will perturb an exact solution so that two
almost equal tensors, one for each face, have a difference
pointing approximately along this vector. Before taking the
difference, the same construction gives a unit vector almost
fixed by both projections, which accounts for \eqref{eq:normpair}.
The Baire category theorem will give all these approximations
at once.

\phead{The space of exact solutions}
Fix the given solution $A^0$. On $\HH$ take all
unitary copies of countably infinite direct sums of identical
copies of
\[
                 (A^0_e\otimes B_e)_{e\in\Edges},
\]
where $B$ ranges over finite-dimensional homogeneous solutions,
including the scalar solution $B_e=1$. Denote this family by
$\mathcal Y$ and its strong operator closure by $\mathcal X$.
Each member of $\mathcal Y$ has the two-face approximation
property. Tensoring such a member with another finite-dimensional
homogeneous solution again gives a member of $\mathcal Y$ under
any unitary identification with $\HH$.
By Section~\ref{s:open}, $\mathcal X$ is a nonempty complete
metric space of exact solutions. In particular, strong limits
preserve every product equation.

For density it suffices to work in an arbitrary neighbourhood of
$A\in\mathcal Y$ given by finitely many test vectors. We record
how the tensor product can be taken inside that neighbourhood.
Let $B$ act on a finite-dimensional auxiliary space $K_0$ with
unit vector $e_0$. Choose a unitary
$J\colon\HH\to\HH\otimes K_0$ satisfying
\[
                      J\xi=\xi\otimes e_0
\]
on the span of the test vectors, any one additional vector $h$
of interest, and their images under every $A_e$. Such a unitary exists because the prescribed
isometry has finite-dimensional domain and image, with separable
infinite-dimensional orthogonal complements. For each test vector $\xi$,
\begin{equation}\label{eq:tensor-test}
 \|(A_e\otimes B_e)J\xi-JA_e\xi\|
        =\|\xi\|\,\|(B_e-I)e_0\|.
\end{equation}
Only the action of the auxiliary operators on $e_0$ matters
for these tests.

\phead{Keeping each label nonzero}
For fixed $p$ the condition $P_p\ne0$ is open by strong
continuity. For density choose a nonzero joint eigenvector on
$F(p)$, with signs $\lambda_e$. The scalars $p_e\lambda_e$
have product $1$ there. Extend them to a homogeneous solution by
Lemma~\ref{l:local}(3) and take its direct sum with a trivial
one-dimensional solution. Use the trivial summand for $e_0$ in
\eqref{eq:tensor-test}. On the other summand the chosen
eigenvector now has the prescribed label $p$.

\phead{One test for a closed sum}
Fix $p,q$ as in \eqref{eq:joins}. Let $C$ be the projection onto
the sector in the first case, either sector projection in
\eqref{eq:bridge-target} in the second, or $I$ in the third.
For each $h$ in a countable dense subset of the unit sphere and
each positive integer $j$, require
\begin{equation}\label{eq:dist}
                   \dist(Ch,M_p+M_q)<1/j .
\end{equation}
The condition is open. If $P_p\xi+P_q\eta$ witnesses the strict
inequality, keep $\xi,\eta$ fixed and use strong continuity of
$C,P_p,P_q$.

Work at $A\in\mathcal Y$ as above. If $Ch=0$ there is nothing
to prove. Otherwise, whenever $C$ is a sector projection,
interchange the roles of the two faces if necessary so that
$C=E_z^{q_z}$ with $z$ on $G=F(q)$. Set $F=F(p)$.

\phead{Choosing the finite space}
Take replacements $\widehat A_e$ on $F\cup G$ as in
Definition~\ref{d:pair}, leaving $\delta$ to be chosen. The
space $V=\mathcal B h$ contains $h$ and reduces all the
replacements, since $\mathcal B$ is a finite-dimensional unital
$*$-algebra. Write
\[
 d=\dim V\le c/\delta,\qquad
 \max_{e\in F\cup G}\|\widehat A_e-A_e\|\le c\delta .
\]
For the corresponding projection $\widehat C$ we have
$\|\widehat C-C\|\le c\delta/2$. Thus for sufficiently small
$\delta$ we may take
\[
 v=\frac{\widehat C h}{\|\widehat C h\|}\in V,
 \qquad K_0=\CC e_0\oplus\overline V ,
\]
where $\overline V$ is the conjugate Hilbert space. In particular
$v=h$ if $C=I$. On the two faces prescribe
\begin{align*}
 B_e^F&=1\oplus p_e\overline{\widehat A_e|_V}
                   &&(e\in F),\\
 B_e^G&=1\oplus q_e\overline{\widehat A_e|_V}
                   &&(e\in G).
\end{align*}
The face products are $I$ because the label signs cancel the
signs of the faces. For an orthonormal basis $v_1=v,v_2,\ldots,v_d$
of $V$ put
\[
                  \Omega=\sum_{i=1}^d v_i\otimes\bar v_i .
\]
For every unitary $U$ of $V$, $(U\otimes\overline U)\Omega=\Omega$
by orthonormality. Thus $\Omega$ has label $p$ for
$\widehat A_e\otimes B_e^F$ on $F$ and label $q$ for
$\widehat A_e\otimes B_e^G$ on $G$.

\phead{Moving just one tensor}
Rotate the second triple by conjugating it with the unitary
$R_\theta$ that acts as a real rotation on the plane spanned by
$\bar v,e_0$, with
\[
 R_\theta\bar v=\cos\theta\,\bar v+\sin\theta\,e_0 ,
\]
and as the identity on its orthogonal complement. Keep the first
triple fixed. For a sector test, $\widehat A_z v=q_z v$, so
$B_z^G$ fixes the plane pointwise and is unchanged by conjugation.
For adjacent faces this is the shared edge, on which the triples
therefore still agree. For a bridge it is the edge on the $G$
side. Its commutation with the edge on the $F$ side was preserved
by the replacements and survives the rotation. For $C=I$
there is no compatibility condition.

Lemma~\ref{l:local}(3) now extends the triples to a homogeneous
solution $B(\theta)$ by fixed words. At $\theta=0$ every letter
fixes $e_0$. Conjugating a symmetry by $R_\theta$ changes it by
at most $2|\theta|$ in norm. Telescoping the extension words
gives a constant $c_1$ independent of $\delta$ such that
\[
                    \|(B_e(\theta)-I)e_0\|\le c_1|\theta|
                    \quad(e\in\Edges).
\]
Use the \emph{original} solution in the first factor of
$A'_e=A_e\otimes B_e(\theta)$. This is an exact solution and
lies, after transport by $J$, in the prescribed neighbourhood
for all sufficiently small $|\theta|$ by \eqref{eq:tensor-test}.
Moreover $C'Jh=JCh=Ch\otimes e_0$ exactly, since the sector
edge, when present, still fixes $e_0$ in the auxiliary factor.

\phead{The error in the difference}
The tensor for the second triple is now
$\Omega'=(I\otimes R_\theta)\Omega$. Only the first summand
has moved. For $0<\theta<\pi/2$ this gives
\[
 \frac{\Omega'-\Omega}{\sin\theta}
       =v\otimes e_0-\tan(\theta/2)\,v\otimes\bar v .
\]
For the replacements, $\Omega$ still has label $p$ and
$\Omega'$ has label $q$ because we conjugated the second triple.
To obtain vectors in the actual two ranges, apply the projections
$P'_p,P'_q$ of $A'$. Each of the three factors of a face
projection differs from its replacement by at most $c\delta/2$.
Since both tensors have norm $\sqrt d$, telescoping yields
\[
 \|(I-P'_p)\Omega\|+\|(I-P'_q)\Omega'\|
        \le 3c\delta\sqrt d\le 3c^{3/2}\sqrt\delta .
\]
Consequently the vector
\[
        \frac{\|\widehat C h\|}{\sin\theta}
                     (P'_q\Omega'-P'_p\Omega)\in M'_p+M'_q
\]
is within
\begin{equation}\label{eq:error}
    \frac{c\delta}{2}+\tan(\theta/2)
       +\frac{3c^{3/2}\sqrt\delta}{\sin\theta}
\end{equation}
of $C'Jh$. The first term bounds $\|(\widehat C-C)h\|$, and
in the other two we used $\|\widehat C h\|\le1$.

Choose $\theta$ first, small enough to stay in the neighbourhood
and to make the middle term less than $1/(2j)$. With this angle
fixed, choose $\delta$ so that $\widehat C h\ne0$ and the other
two terms sum to less than $1/(2j)$. The auxiliary space and
$J$ may depend on $\delta$. The neighbourhood estimate is
uniform in both choices. Transport back by $J$ to obtain
\eqref{eq:dist}, proving density.

\phead{The norm of a product}
For distinct nonorthogonal labels, require also
$\|P_pP_q\|>1-1/j$ for each positive integer $j$. This condition
is open, since a strict lower bound can be witnessed on a single
unit vector. For density repeat the construction at $\theta=0$.
No sector vector is needed. Start with any unit vector $h$,
take $V=\mathcal B h$, and use any orthonormal basis of $V$.
The unrotated triples satisfy the required compatibility, and
\eqref{eq:tensor-test} gives zero error on all test vectors.
For $w=\Omega/\sqrt d$ the same telescoping calculation gives
\[
 \|w-P'_pP'_q w\|
   \le \|(I-P'_p)w\|+\|(I-P'_q)w\|
   \le 3c\delta .
\]
Choosing $3c\delta<1/j$ proves density.

By the Baire category theorem some member of $\mathcal X$
satisfies all the nonvanishing conditions, the product norm
tests and the countably many tests \eqref{eq:dist}. This proves
\eqref{eq:normpair} since projections are contractions.
Continuity in $h$ puts the range of every $C$ in the corresponding
closed sum. For a bridge, take the join of the two sectors in
\eqref{eq:bridge-target}. This proves \eqref{eq:joins}.
\end{proof}

\subsection{From pairs of labels to the full table}\label{s:span}

Fix the solution in Theorem~\ref{t:dense}. For a set of labels
$D\subseteq\Atoms$, write
\[
       \Span(D)=\clsp\bigcup_{p\in D}M_p,\qquad
       \Span(\varnothing)=0 .
\]
To compute $\Span(D)^\perp$ we will need a consequence of
\eqref{eq:joins} involving the complement of just one label.

\begin{lem}\label{l:reflect}
If $p\not\perp q$, then $M_p\vee M_q^\perp=\HH$.
\end{lem}
\begin{proof}
The case $p=q$ is immediate. Otherwise the faces are distinct.
The three labels other than $q$ on $F(q)$ give subspaces of
$M_q^\perp$.

If the faces share an edge $x$, let $s=p_x=q_x$. The partner
$q'$ of $q$ with sign $s$ satisfies
$M_p\vee M_{q'}=\ran E_x^s$ by \eqref{eq:joins}. The opposite
sector lies in $M_q^\perp$. For nonadjacent faces without a
bridge, any $q'\ne q$ on $F(q)$ already gives
$M_p\vee M_{q'}=\HH$.

In the bridge case choose two labels $q',q''$ other than $q$
on its face with opposite signs on the edge shared with the
bridge. The joins with $M_p$ are $M_{r'}^\perp$ and
$M_{r''}^\perp$ for distinct labels of the bridge by
\eqref{eq:bridge} and \eqref{eq:joins}. These complements span
$\HH$ because $M_{r'}\perp M_{r''}$.
\end{proof}

\begin{lem}[Polarity]\label{l:polar}
For every $D\subseteq\Atoms$,
\begin{equation}\label{eq:polar}
                     \Span(D\pol)=\Span(D)^\perp .
\end{equation}
\end{lem}
\begin{proof}
The inclusion from left to right follows from the edge signs.
For $D$ empty or supported on a single face, the omitted labels
in a face partition give the reverse inclusion.

Suppose $D$ contains labels $p,q$ on distinct nonadjacent faces.
Without a bridge they already span $\HH$ after closure. With a
bridge their sole common orthogonal neighbour is the label $r$
of \eqref{eq:bridge}, and their closed sum is $M_r^\perp$. If
every member of $D$ is orthogonal to $r$, then $D\pol=\{r\}$
and $\Span(D)=M_r^\perp$. Otherwise some $a\in D$ satisfies
$a\not\perp r$, and Lemma~\ref{l:reflect} gives
$M_a\vee M_r^\perp=\HH$. Then $\Span(D)=\HH$ and
$D\pol=\varnothing$.

It remains to consider at least two faces, all pairwise
adjacent. By Lemma~\ref{l:local}(1) they share an edge $x$.
Split $D$ into $D_s$ according to the sign $s$ on $x$ and
compute the relative complement of $\Span(D_s)$ in
$\ran E_x^s$. If $D_s$ is empty, the two labels of sign $s$ on
any face through $x$ span that sector. If $D_s=\{p\}$, the
partner of $p$ of sign $s$ on its own face gives the relative
complement. In both cases the labels just used belong to
$D\pol$, since they are also orthogonal to every label of
$D_{-s}$. If $D_s$ contains at least two labels, any two
distinct ones already span the sector after closure, by a face
partition or \eqref{eq:joins}. Adding the two relative
complements proves \eqref{eq:polar}.
\end{proof}

\begin{prop}[Full embedding]\label{p:emb}
The map $D\mapsto\Span(D)$ is a bounded ortholattice embedding
of $L(K)$ into $\CL(\HH)$. The projections $P_D$ onto these
subspaces satisfy
\[
                  \|P_D(I-P_E)\|=1\qquad(D\not\le E).
\]
In particular the embedding is unit separated.
\end{prop}
\begin{proof}
The model of Proposition~\ref{p:affine} satisfies $\ran P_D=\Span(D)$.
Indeed, it preserves order, and $D$ is an orthogonal sum of some
of the atoms it contains. Applying \eqref{eq:polar} twice gives
$\Span(D\dbl)=\Span(D)$ for every $D$. For closed $D,E$ this
gives
\[
   \Span(D\vee E)=\Span((D\cup E)\dbl)
                  =\Span(D)\vee\Span(E).
\]
Orthocomplements are preserved by \eqref{eq:polar}, meets by
De Morgan duality, and the bounds by the empty set and a face
partition.

Finally, if $p\in D\setminus E$, the equality $E=E\dbl$ gives
a label $q\in E\pol$ with $p\not\perp q$. Since $M_p\subseteq
\Span(D)$ and $M_q\subseteq\Span(E)^\perp$, \eqref{eq:normpair}
yields
\[
 1=\|P_pP_q\|
  =\|P_pP_D(I-P_E)P_q\|
  \le\|P_D(I-P_E)\|\le1 .
\]
This proves order reflection. For distinct $D,E$ at least one
inclusion fails. In that order, use
$P_D(I-P_E)=(P_D-P_E)(I-P_E)$ and $-I\le P_D-P_E\le I$
to obtain $\|P_D-P_E\|=1$.
\end{proof}

\subsection{Undecidability for full tables}\label{sec:full}

We can now see exactly where closure enters the example of a join equal to $1$.
In the embedding of Proposition~\ref{p:emb}, let $p,q$ be distinct nonorthogonal
atoms. Their ranges meet in zero, yet $\|P_pP_q\|=1$. Thus there are unit
vectors $u_j\in M_q$ with $\|u_j-P_pu_j\|\to0$. The algebraic sum $M_p+M_q$
cannot be closed. Otherwise addition from $M_p\oplus M_q$ onto this sum would be
a bounded bijection of Hilbert spaces, with bounded inverse, whereas
$(-P_pu_j,u_j)$ stays away from zero and is sent to a sequence tending to zero.
In particular, for atoms on vertex-disjoint faces the sum is dense and proper.

\begin{proof}[Proof of Theorem~\ref{t:main}]
For a normalized system $S$ and $h\ge5$ put
\[
                         L_h(S)=L(K_h(S^\dagger)).
\]
A model on this table gives a solution on the triangles by
Proposition~\ref{p:recover}, hence a solution of $S^\dagger$ by
Proposition~\ref{p:tri}. Restriction to the negative eigenspace of $Z_0$ in
\eqref{eq:conj} recovers a solution of $S$. Conversely, a solution of $S$ gives
a separable solution with the two-face approximation property by
Lemma~\ref{l:round}. Theorem~\ref{t:dense} and Proposition~\ref{p:emb} give a
strong embedding satisfying \eqref{eq:directed}. Every strong embedding is a
weak embedding and hence a model.

Let $\mathcal D_4$ consist of the tables $L_5(S)$ and their isomorphic copies.
Lemma~\ref{l:levels}, Corollary~\ref{c:size} and Propositions~\ref{p:states}
and~\ref{p:simple} give the asserted lattice and state properties. To recognize
this class, observe that each original variable supplies its own $B_i$ and each
row its own $S_r$ in \eqref{eq:conj}. Each of these letters contributes a
distinct square word and hence a disk. Both input counts are therefore bounded
by the size of the output table. With the effective choices fixed above, we can
enumerate all normalized inputs within these bounds and compare the resulting
tables up to isomorphism. This also works given just the order and
orthocomplement of the output, and it transfers the computed states to any copy.

Lemma~\ref{l:source} gives the lower bound by the map $S\mapsto L_5(S)$. The
upper bound follows from the model test in Proposition~\ref{p:moment}.
\end{proof}

\begin{example}\label{ex:two}
One can see both answers without the preliminary change $S\mapsto S^\dagger$.
Use the rows $x=I$ and $x=\eta I$ for $\eta=\pm1$. At $h=5$ the square word, two
row words and three equality walks give disks of boundary lengths
$10,5,5,10,10,10$. They have $250$ faces in all. The two interior occurrence
cycles account for ten edges of degree three. The other $360$ edges have degree
two. In either case \eqref{eq:count} gives $5862$ elements. For $\eta=1$ a
scalar solution already satisfies the approximation hypothesis of
Theorem~\ref{t:dense}. For $\eta=-1$ even a model would give contradictory
values for $x$.
\end{example}

The same argument as in Corollary~\ref{c:horn} applies on
$\mathcal D_4$ by Proposition~\ref{p:simple}. Here even a model
of the orthogonal sums suffices to refute the corresponding
quasi-identity, by Theorem~\ref{t:main}.

\section{Vertex signs and finite tests}\label{sec:signs}

The preceding embedding realizes all joins. For the finite tests we return to
the weaker equations \eqref{eq:model}. Their advantage is that each face outcome
is a linear expression in the edge symmetries. A change of signs at the vertices
makes the first three moments of these expressions independent of the choice of
solution.

\subsection{What survives averaging}

Give each vertex $i$ an independent uniform sign $\epsilon_i$. For $e=ij$ put
$\chi_e=\epsilon_i\epsilon_j$. Replacing $A_e$ by $\chi_e A_e$ preserves every
face equation since each vertex occurs twice. On the labels this change
multiplies the sign on $e$ by $\chi_e$. It preserves orthogonality in both
directions and hence induces an automorphism of $L(K)$ by \eqref{eq:tables}.
Write $P_D^\epsilon$ for the projection obtained by this change in a model.

\begin{lem}\label{l:gap}
For any model and any two elements $D,E$ we have
\begin{align}
 \mathbb E_\epsilon P_D^\epsilon P_E^\epsilon
      &=\tfrac1{16}\langle c(D),c(E)\rangle I,\label{eq:joint}\\
 \mathbb E_\epsilon (P_D^\epsilon-P_E^\epsilon)^2
      &=\tfrac1{16}\|c(D)-c(E)\|_2^2 I.\label{eq:gapexact}
\end{align}
For $D\ne E$ the coefficient in \eqref{eq:gapexact} is at least $1/4$. A finite
direct sum of the changed models gives an order-reflecting weak embedding.
Averaging an order-$r$ functional, $r\ge2$, over the same changes gives the
scalar versions of both identities and preserves traciality when present. No
order-$r$ functional can have squared gap greater than $1/4$.
\end{lem}
\begin{proof}
Since the graph is simple, the constant and the characters $\chi_e$ are
orthonormal. Expand \eqref{eq:affine} for the two factors. Only the constant
term and the products with the same edge twice survive. Since $A_e^2=I$, this
gives \eqref{eq:joint}, and subtraction gives \eqref{eq:gapexact}. The first
moment is $c_0(D)I/4$.

For the lower bound put $b=c(D)-c(E)$. This is a nonzero integral vector. If
some entry has magnitude at least two we are done. Otherwise reduce modulo two.
Each atom contributes one constant coordinate and a triangle boundary, and every
element is a sum of orthogonal atoms. The odd edge coordinates thus form a graph
of even degrees, with edge count congruent to $b_0$ modulo two. This graph
cannot be empty, since then the constant coordinate would vanish as well. It has
at least three edges, and the number of odd coordinates including the constant
is even. Thus $\|b\|_2^2\ge4$.

For atoms $p,q$ the scalar in \eqref{eq:joint} is
$(1+\alpha_p\cdot\alpha_q)/16$. It is positive precisely when $p\not\perp q$.
Indeed, distinct labels of one face disagree twice, and labels of distinct faces
share at most one edge. If $D\not\le E$, take $p\in D$ and $q\in E\pol$ with
$p\not\perp q$. Their projections have nonzero product for some choice of signs.
Hence the direct sum over all choices cannot send $D$ below $E$.

For a truncated functional use $2p_{X_e^+}-1$ for $A_e$. The proof of
\eqref{eq:affine} used only linear partition relations, so substitution in a
product of two factors is valid under the functional. Idempotence gives the
square identity for each formal symmetry. This proves the same formulas, with
$1$ in place of $I$. Finally the four squared distances from $p_0$ to the
letters of the atoms of any face sum under the functional to one. At least one
is at most $1/4$.
\end{proof}

There is one more way for a product of at most three edge characters to be
constant. Three distinct edges can form a triangle. To record its contribution,
put
\[
             C_D=c_0(D)+\sum_{e\in\Edges}c_e(D)t_e
\]
in formal noncommuting letters $t_e$. Define a linear functional $\Lambda$
through degree three by
\begin{equation}\label{eq:lambda}
\begin{gathered}
 \Lambda(1)=1,\qquad \Lambda(t_e)=0,\qquad
 \Lambda(t_et_f)=\mathbf 1_{e=f},\\
 \Lambda(t_et_ft_g)=
 \begin{cases}
 \sigma_F & \{e,f,g\}=\Edges(F)\text{ for some }F,\\
 0 & \text{otherwise}.
 \end{cases}
\end{gathered}
\end{equation}
Here and below a product involving all three edges of a face may be in any
order. A character product has nonzero average exactly when every vertex has
even total degree, counting multiplicities. Since all triangles are faces, the
surviving edge products of length three are prescribed by the equations. It
follows that for any model
\begin{equation}\label{eq:low}
 \mathbb E_\epsilon P_{D_1}^\epsilon\cdots P_{D_k}^\epsilon
   =4^{-k}\Lambda(C_{D_1}\cdots C_{D_k})I
                          \qquad(1\le k\le3).
\end{equation}
The right side is computable from the signed graph even in the absence of a model.

\begin{prop}[A rational trace]\label{p:grid}
If $L(K)$ has a model, it has a single tracial moment functional on all words
with squared gap $1/4$, values in $4^{-k}\mathbb Z$ at length $k$, and the
scalar values in \eqref{eq:low} through degree three.
\end{prop}
\begin{proof}
By Proposition~\ref{p:recover} the solution group $\Gamma$ of the triangle
equations has $J\ne1$. In its left regular representation $\lambda$ the central
projection $Q=(I-\lambda(J))/2$ has group trace $1/2$. Put $H=\ell^2(\Gamma)$
and $u_g=\lambda(g)|_{QH}$. The group trace takes the coefficient of the
identity. Thus the normalized trace in the corner has values
\[
       \tau_-(u_g)=\mathbf 1_{g=1}-\mathbf 1_{g=J}.
\]
The compressed generators solve the signed equations. By \eqref{eq:affine}, each
product of $k$ table projections is a linear combination of compressed group
elements with coefficients in $4^{-k}\mathbb Z$. Average the resulting trace
over the vertex signs. Each monomial in the expansion is multiplied by a
character whose average is zero or one. Thus no extra denominator occurs.
Equations \eqref{eq:gapexact} and \eqref{eq:low} give the remaining assertions.
\end{proof}

\subsection{Boolean representations on a fraction of the table}

The comparison in \eqref{eq:low} has a local version. To realize the first two
moments on a set of elements, we need scalar signs on the faces used to
decompose them. For the third moments we must also account for triangles
assembled from edges of different decompositions.

In $S^\dagger$ only the sign row is negative. In $K_5(S^\dagger)$ replace the
two rings in the disk of its row word by $q\ge2$ rings, with the same boundary
and one negative face. Denote the new table by $L^{(q)}(S)$. Let $F_-$ be the
number of faces in this disk, so $F_-=(2q+1)N$ for its boundary length $N$. As
observed after Proposition~\ref{p:tri}, the incidence bounds and the solution
correspondence persist. The new internal edge values are still signed words in
that row. Thus the two-face approximation, the embedding argument and the
simplicity proof apply unchanged.

\begin{lem}\label{l:localboolean}
Let $\mathcal U\subseteq L^{(q)}(S)$. If $2|\mathcal U|<F_-$, there is a local
Boolean representation of $\mathcal U$ with joint probabilities given by
\eqref{eq:low} through degree two. If $10|\mathcal U|<3F_-$, one can also
prescribe the probabilities of degree three by that formula.
\end{lem}
\begin{proof}
\phead{Where a contradiction can occur}
Any collection of face equations omitting at least one face of the negative disk
can be solved by scalar edge signs. Indeed, in the binary face-edge incidence
matrix a row dependence selects faces using each edge an even number of times.
Across every internal edge of a disk, either both incident faces are selected or
neither is. The dual graph inside each disk is connected. Thus a dependence
involving the unique negative face would use the whole negative disk. There is
no such dependence in the collection. The consistency criterion over $\mathbb
F_2$ proves the assertion.

\phead{Choosing the equations}
For each $D\in\mathcal U$ use Lemma~\ref{l:partitions} to partition unity into
lists $I_D,J_D$ of atoms with sums $D,D^\perp$, respectively. Use one face for a
bound, an atom, a coatom or a signed edge, and two faces sharing an edge for a
mixed pair. Select all these faces. There are at most $2|\mathcal U|$, so the
first hypothesis leaves out a face of the negative disk.

For the second assertion let $T$ be the union of the edge sets of the selected
faces. A single decomposition uses at most five edges, whence $|T|\le5|\mathcal
U|$. Enlarge the selection to all faces with three edges in $T$. Each edge
belongs to at most two faces \emph{within the negative disk}, including at its
boundary. The enlarged selection therefore contains at most $2|T|/3$ faces of
this disk. Under the second hypothesis it too leaves out a face.

\phead{Events}
Choose scalar signs $a_e$ solving the selected equations. On the finite uniform
space of all vertex signs, a listed label $p$ matches at $\epsilon$ when
$p_e=\chi_e a_e$ on its three edges. Exactly one label matches on each selected
face. In a partition using two faces, the sign on their common edge chooses the
side and the signs on that face specify one label. Thus exactly one label
matches in each partition.

Let $B_D$ be the event that this label belongs to $I_D$. Summing the atom
identities on the selected faces gives
\[
 \mathbf 1_{B_D}(\epsilon)
      =\tfrac14\left(c_0(D)+\sum_e c_e(D)\chi_e a_e\right).
\]
The coefficient identities in Proposition~\ref{p:affine} give all visible
bounds, complements and orthogonal sums, even when the value of a sum uses a
different partition. Character orthogonality gives \eqref{eq:low} for $k\le2$.
In the enlarged selection every triangle contributing to a third moment uses
edges in $T$, so its signs have product $\sigma_F$ as required by
\eqref{eq:lambda}.

If $D\le E$, all atoms in $I_D$ are orthogonal to all atoms in $J_E$. Opposite
signs preclude a simultaneous match, so $B_D\subseteq B_E$. If $D\not\le E$,
some pair of atoms from these lists is nonorthogonal, since otherwise taking
their joins would give $D\le E$. Their probability of matching simultaneously is
positive by the two-factor calculation in Lemma~\ref{l:gap}, which needs only
their two face equations. This disproves inclusion. Using $I_E$ in place of
$J_E$ proves preservation and reflection of orthogonality, even when the
complement of $E$ is absent from $\mathcal U$.
\end{proof}

\pagebreak
\begin{proof}[Proof of Theorem~\ref{t:cutoff}]
Let $F$ be the total number of faces and let $d_3$ count the edges incident to
three faces. Counting incidences gives
\[
  2|\Edges|+d_3=3F,\qquad
  \sum_e\binom{d_e}{2}=|\Edges|+2d_3.
\]
By \eqref{eq:count} the size of the table is
\[
                  n=2+23F+11d_3 .
\]
For fixed $S$, both $F-F_-$ and $d_3$ are independent of $q$. Thus
$F_-/n\to1/23$. Choose a rational $\gamma$ with
\[
                 \max\{2\beta,10\alpha/3\}<\gamma<1/23 .
\]
For each $S$ increase $q$ from two until $\gamma n<F_-$. This is an effective
procedure with the chosen rational constant. Every output has the local
representations in Lemma~\ref{l:localboolean} for the two stated fractions of
the table.

On each output test for a tracial functional at order $r=\max\{2,f(n)\}$ with
the prescribed grid, gap and values \eqref{eq:low} through degree three. This is
a finite test. All moments lie in $[-1,1]$ by \eqref{eq:split} and
Cauchy--Schwarz, so one may enumerate the finitely many allowed values and check
the equations and principal minors over the rationals. If $S$ has a solution the
test succeeds by Proposition~\ref{p:grid}.

Suppose that the tables passing the test but having no model had bounded size.
There would be only finitely many isomorphism types of such exceptions. A
program containing this finite list could reject the exceptions and otherwise
use the finite test to decide solvability of $S$. This contradicts
Lemma~\ref{l:source}. We obtain arbitrarily large negative instances passing the
test. Their local representations agree with the same functional by
\eqref{eq:low}, and Lemma~\ref{l:gap} proves optimality of the gap.
\end{proof}

Given a program for $f$, a rational $\gamma$ as above and a size threshold, one
can find such an example effectively. Enumerate the systems, retain large enough
outputs passing the finite test and search in parallel for derivations of $J=1$
in the corresponding input groups. Theorem~\ref{t:cutoff} guarantees
termination. The two fractions come from counting faces and edges. We do not
assert their optimality.

\pagebreak
\subsection{Why agreement stops at degree three}

For two events $A,B$, the products of their indicators in the orders $ABAB$ and
$AB$ are equal. The difference between the corresponding tracial moments of
projections measures a commutator. This gives an obstruction even if the Boolean
model is chosen separately for each pair.

\begin{prop}\label{p:fourth}
Let $m$ be a tracial moment functional of order $r\ge\max\{2,n/2\}$ on an
$n$-element OMP. Suppose that
\[
           m(p_ap_bp_ap_b)=m(p_ap_b)\qquad\text{for all }a,b.
\]
Then the OMP has a model on a one-dimensional space.
\end{prop}
\begin{proof}
Traciality and idempotence give
\[
 \|p_ap_b-p_bp_a\|_m^2
   =2m(p_ap_b)-2m(p_ap_bp_ap_b)=0 .
\]
Equation~\eqref{eq:split} gives contractivity of left multiplication by a letter
or its complement. Traciality gives the same identity for right multiplication.
Hence the commutator remains null after multiplication on either side by any
such factors, provided the total degree stays at most $r$. We may therefore
interchange adjacent factors modulo null vectors in products of length at most
$r$, including products with complements.

A single product will now select a scalar value for every letter.
The involution on the table has no fixed point, since $a=a^\perp$ would imply
$a=1=0$. Omit the pair $\{0,1\}$ and choose one representative $a_i$ from each
remaining complementary pair. There are $k=(n-2)/2$ representatives. Put
$q_i(1)=p_{a_i}$ and $q_i(0)=1-p_{a_i}$. Repeated use of \eqref{eq:split} gives
\[
   \sum_{\omega\in\{0,1\}^k}
        \|q_1(\omega_1)\cdots q_k(\omega_k)\|_m^2=1 .
\]
Choose a product $W$ of positive seminorm, using $W=1$ if $k=0$. Move $p_{a_i}$
next to its own factor in $p_{a_i}W$. Idempotence then gives
\[
                   \|(p_{a_i}-\omega_i)W\|_m=0 .
\]
Indeed, the product has degree $k+1=n/2\le r$, and any multiple of a relation
within degree $r$ is null since its squared seminorm uses only relation
multiples within degree $2r$.

Extend the assignment by $\omega(a_i)=\omega_i$, $\omega(a_i^\perp)=1-\omega_i$,
$\omega(0)=0$ and $\omega(1)=1$. Applying the complement and bound relations to
$W$ gives $[p_aW]=\omega(a)[W]$ in the Gram quotient for every $a$. For $a\perp
b$ the linear sum relation now gives
\[
            \big(\omega(a\oplus b)-\omega(a)-\omega(b)\big)[W]=0.
\]
Since $[W]\ne0$, the scalar assignment is additive. Two orthogonal elements
cannot both have value one, as their sum also has value in $\{0,1\}$. This
proves all of \eqref{eq:model}.
\end{proof}

Taking $f(n)\ge n/2$ in Theorem~\ref{t:cutoff} now distinguishes the two degrees
on the same tables. Agreement through degree three holds on a positive fraction
of the table at a time, whereas agreement through degree four fails on at least
one pair.

\clearpage
\section{The role of the target dimension}\label{sec:scope}

The following bounds are for general finite inputs. In the right column one may
choose a different positive dimension for each instance.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Requirement & Unrestricted dimension & Finite dimension\\
\midrule
Model of an OMP & $\coRE$-complete & $\RE$-complete\\
Weak embedding of an OMP & $\coRE$-hard, in $\Sigma^0_2$ & $\RE$-complete\\
Unit-separated weak embedding & $\coRE$-complete & $\RE$-complete\\
Strong embedding of an OML & $\coRE$-hard, in $\Sigma^1_1$ & Decidable (Prop.~\ref{p:modular})\\
\bottomrule
\end{tabular}
\end{center}
For the first three rows the lower bounds already hold on $\mathcal D_3$. The
upper bounds come from Proposition~\ref{p:moment} and the matrix tests of
Section~\ref{sec:three}. For the last row, Theorem~\ref{main}
supplies the lower bound already on $\mathcal S_3$. The decay
condition \eqref{eq:decay} gives the upper bound. The exact
complexities of weak and strong embeddability on general finite
inputs in unrestricted dimension remain undetermined by these
arguments.

One fixed target, $\ell^2(\NN)$, suffices for that entire column. Start with a
model on any nonzero Hilbert space. For injectivity choose a vector witnessing
each required distinction. For unit separation choose a sequence approaching the
norm for each pair. Include a nonzero vector in all cases. The closed span of
the images of these vectors under all words in the projections is a nonzero
separable reducing subspace. Each range splits along this space and its
orthogonal complement. Intersections and closed sums split in the same way, so
restriction preserves a strong embedding. Taking countably many copies gives the
claimed target. Realification preserves all these operations and norms.
Complexification does as well, by separating real and imaginary parts. The
decision results therefore hold over either field.

The three predicates $\wmod$, $\wemb$ and $\semb$ behave differently
on the three decidable families. The last column records the completeness
results proved here in unrestricted dimension. The middle column applies
even to negative instances.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Family & Property of every input & $\coRE$-complete predicates\\
\midrule
$\mathcal S_3$ & Finite separating family of scalar models & $\semb$\\
$\mathcal D_3$ & Connected incidence graph of girth at least ten & $\wmod,\ \wemb$\\
$\mathcal D_4$ & Strongly order-determining rational states & $\wmod,\ \wemb,\ \semb$\\
\bottomrule
\end{tabular}
\end{center}

In the array of Section~\ref{sec:intro}, a row and a column fail to
span the space. Example~\ref{ex:array} recovers all the joins by
changing the decompositions. The two families $\mathcal S_3$ and
$\mathcal D_4$ isolate different reasons why this repair can be hard.
On $\mathcal D_4$ a solution of the projection equations suffices
to realize all the joins. For this fixed two-ring construction,
Proposition~\ref{p:moment} detects every failure at a finite order.
A computable bound in the table size would decide the problem by
testing up to that order, contradicting Theorem~\ref{t:main}.
Theorem~\ref{t:cutoff} varies the number of rings to obtain the
additional agreement with local Boolean representations.

On $\mathcal S_3$ a separating representation by finite sets supplies
compatible moments of all orders with a positive gap. In a different
weak embedding we can always preserve every binary join except
possibly $A\vee B$. What remains is to make $A+B$ dense. On a
negative instance its orthogonal complement is infinite dimensional.
On a positive instance we can prescribe the direction in which two
almost coincident vectors separate. This is how the ranges can meet
in zero and still have dense sum.

\clearpage
\phantomsection

\end{document}